\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,array}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Certified lower bounds on the optimal-decoding threshold of the surface code},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\PML}{P_{\mathrm{ML}}}
\newcommand{\PMW}{P_{\mathrm{MW}}}

\newcommand{\eps}{\varepsilon}
\newcommand{\Ctop}{C_{\mathrm{top}}}
\newcommand{\bad}{\mathrm{bad}}
\newcommand{\Gbot}{G_{\mathrm{bot}}}
\newcommand{\Gtop}{G_{\mathrm{top}}}
\newcommand{\Sbot}{S_{\mathrm{bot}}}
\newcommand{\Stop}{S_{\mathrm{top}}}
\newcommand{\Ut}{\tilde U_0}
\newcommand{\Tt}{\tilde T}

\begin{document}

\title[Lower bounds on the surface-code threshold]{Certified lower bounds on the optimal-decoding threshold of the surface code}
\author{Tejasvi Singh Tomar}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}
\date{December 2026}

\begin{abstract}
Under independent bit flips, rigorous lower bounds on the surface-code threshold stayed below $0.04$, while numerical estimates put the optimal threshold near $0.109$. Counting failure paths, we prove without sampling that every minimum-weight decoder has threshold at least $0.0465$ on the planar and rotated codes and $0.046$ on the toric code. Optimal decoding does at least as well as an auxiliary decoder that corrects each block from a window around it, and for this auxiliary decoder we give statistical certificates. A deterministic lemma shows that the auxiliary decoder fails only if a family of bad-block clusters, or a chain of families, joins the two rough boundaries. A pre-registered Monte Carlo experiment bounds the bad-block probabilities, and, with the independence of distant blocks, the lemma turns these bounds into an explicit bound on the auxiliary decoder's failure probability. The confidence of this experiment rests on three conditions: a binomial model of the counts of bad blocks, and two tested properties of the decoding program, namely that its output on each block depends only on the syndrome in the block's window and that it commutes with translations by whole blocks. Under these three conditions, the experiment certifies the bound at $p=0.105$ with confidence $1-10^{-9}$. So, under these conditions and with this confidence, the optimal threshold of the planar code under independent bit flips is at least 0.105. A certificate of the same kind gives at least $0.02$ under phenomenological noise. Apart from three parts argued on paper, all these results are proved in Lean~4, the statistical ones with their three conditions as hypotheses. The three parts are the identification of the planar, toric and phenomenological codes with their decoding graphs; the symmetry between the two error sectors of square codes; and the effect of rounding the samplers' flip probabilities.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The surface code \cite{Kit03,DKLP02} stores a logical qubit reliably as long as the physical error rate stays below a threshold. In the simplest setting, code capacity, each qubit suffers a bit flip independently with probability $p$ and the syndrome is measured without error. Decoding one error sector is then a problem on a planar graph. For optimal decoding, which picks the most likely logical class given the syndrome, this problem is the random-bond Ising model on the Nishimori line \cite{Nis81,DKLP02}, and the optimal threshold is believed to be the Nishimori point, estimated numerically as $0.10917(3)$ \cite{PPV09}. Minimum-weight matching, the standard efficient decoder, has a threshold near $0.1031$ in simulations \cite{WHP03}.

Rigorous lower bounds are much smaller. Dennis, Kitaev, Landahl and Preskill \cite{DKLP02} showed that minimum-weight decoding, and hence optimal decoding, succeeds with probability tending to one for $p$ below a constant, which their argument puts at $0.0373$. For the toric code, a decoding failure produces a homologically nontrivial cycle on which at least half of the edges are errors, and the expected number of such cycles decays for these $p$. The value $0.0373$ uses a numerical estimate of the connective constant $\mu$ of self-avoiding walks on the square lattice; with the proven bound $\mu\le2.6586513$ \cite{Tom26b}, which improves the bound $2.662343$ of \cite{Cou22}, the same argument gives $0.0367$.
To our knowledge, no larger rigorous code-capacity threshold has been published for either decoder. Other rigorous bounds, from a recent method for general local noise channels \cite{KM26} and from the bounds for low-density parity-check codes of \cite{DKP15} (see also \cite{KP13}), are lower. Table~\ref{tab:prior} collects these values, together with those for measurement errors at the same rate as qubit errors.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
& bit flips & bit flips and measurement errors \\
\midrule
numerical estimate, optimal decoding & $0.10917(3)$ \cite{PPV09} & about $0.033$ \cite{OAIM04} \\
numerical estimate, matching & $0.1031$ \cite{WHP03} & $0.0293(2)$ \cite{WHP03} \\
earlier rigorous bound, minimum weight (hence optimal) & $0.0367$ \cite{DKLP02,Tom26b} & $0.0112$ \cite{DKLP02,PT00} \\
earlier rigorous bounds, other methods & $0.034$ \cite{KM26}; about $0.029$ for the toric code \cite{DKP15} & \\
this paper, minimum weight (hence optimal) & $0.0465$ (Theorems~\ref{thm:planar}--\ref{thm:toric}) & $0.016$ (Theorem~\ref{thm:phenom}) \\
this paper, optimal, statistical & $0.105$ (Theorem~\ref{thm:ml}) & $0.02$ (Theorem~\ref{thm:d1}) \\
\bottomrule
\end{tabular}
\caption{Thresholds of the surface code under independent noise. The earlier rigorous bounds in the third row are those of the argument of \cite{DKLP02} with the proven bounds $2.6586513$ \cite{Tom26b} and $4.739$ \cite{PT00} on the connective constants of self-avoiding walks on the square and the cubic lattice; with numerical estimates of these constants, the authors of \cite{DKLP02} report $0.0373$ and $0.0114$. The value $0.0465$ is for the planar and rotated codes; for the toric code we prove $0.046$. The statistical results hold under the conditions and with the confidence of Section~\ref{sec:conf}.}
\label{tab:prior}
\end{table}

On the side of statistical mechanics, Horiguchi and Morita extended the Peierls argument to the $\pm J$ model on the square lattice and showed that a ferromagnetic phase exists when the fraction of antiferromagnetic bonds is below $1-0.97394\approx0.026$ \cite{HM82}. Rigorous results on phase transitions along the Nishimori line in finite dimensions remain scarce \cite{OO26}; for continuous spins in three dimensions see \cite{GS22}. Numerically, the phase boundary of the square-lattice model is reentrant below the Nishimori point \cite{AH04,PPV09}, so the matching threshold lies below the optimal one. Reentrance has been proved, with computer assistance, for a decorated square lattice with independent $\pm J$ couplings \cite{Pei26}.

Thresholds proved for renormalization-group and cellular-automaton decoders are many orders of magnitude smaller \cite{BH11,KuP19}. Under circuit-level noise, the path argument gives $1.7\times10^{-4}$ for the circuit model of \cite{DKLP02}, matching thresholds of $7.4\times10^{-4}$ \cite{Fow12} and $2\times10^{-3}$ \cite{Tom26} have been proved, each for its own circuit and noise model, and the union-find and greedy decoders are known to have finite thresholds \cite{YLY26}.

Critical points have been certified statistically in percolation. The method of Balister, Bollob\'as and Walters \cite{BBW05} turns Monte Carlo estimates into confidence intervals with exactly computed error probabilities, and it gives intervals of width at most $5\times10^{-4}$ at confidence $99.9999\%$ for the site and bond percolation thresholds of the eleven Archimedean lattices \cite{RW07}. We are not aware of a comparable certificate for an error-correction threshold.

\subsection{Results}
Without sampling, every minimum-weight decoder, and hence maximum-likelihood decoding, has threshold at least $0.0465$ on the planar and rotated codes and at least $0.046$ on the toric code (Theorems~\ref{thm:planar}--\ref{thm:toric}). Under phenomenological noise, in which data qubits and syndrome bits fail independently with the same probability, every minimum-weight decoder of the planar code has threshold at least $0.016$ (Theorem~\ref{thm:phenom}). With sampling, and with the confidence defined in Section~\ref{sec:conf}, which rests on registered Monte Carlo experiments, a binomial model of their counts and two tested properties of the decoding programs, maximum-likelihood decoding of the planar code has threshold at least $0.105$ under independent bit flips (Theorem~\ref{thm:ml}) and at least $0.02$ under phenomenological noise (Theorem~\ref{thm:d1}). The bounds of these two theorems become useful only at distances of order $10^{5}$ to $10^{6}$. Table~\ref{tab:prior} compares these thresholds with earlier ones, and Section~\ref{sec:results} states all results with their constants.

\subsection{Methods}\label{sec:intro-methods}
The argument of \cite{DKLP02} bounds the failure probability by the probability of an increasing event, one that is preserved when errors are added: the presence of a long path on which at least half of the edges are errors. Every argument that applies a union bound to paths, clusters or other sets that the error must contain does the same, and for matching, Monte Carlo estimates suggest that no such argument reaches $p=0.093$ (Section~\ref{sec:disc-mono}). The sampling-free bounds stay in this class of arguments and push it further by exact counting; the statistical certificates leave it.

For the sampling-free bounds (Section~\ref{sec:count}) we fix a failing minimum-weight correction $C^\ast$ that minimizes a linear tie-break functional. Its symmetric difference with the error contains a path between the rough boundaries whose edges are labelled as errors or corrections. Exchanging a short stretch of the path for a geodesic, or its correction edges for a shortest pairing of their odd-degree checks, gives another failing correction (Figure~\ref{fig:path}); since $C^\ast$ has least weight and, among failing minimizers, least functional, many labelled stretches cannot occur. The remaining labelled walks are counted by a transfer matrix with finite memory, and an integer potential that satisfies every row of the matrix certifies that their growth rate is below one for label weights that bound the probability of each walk (Section~\ref{cnt:count}). The labelled paths, the two exchanges and the count with finite memory and an integer potential come from \cite[Section~6]{Tom26}, where they were developed for circuit-level noise. There the stretches have at most four edges, and the functional excludes only one kind of stretch, two correction edges that turn a corner. Here the stretches have up to ten edges, and the functional is applied to both exchanges whenever they leave the weight unchanged.

For the certificate of Theorem~\ref{thm:ml} we bound optimal decoding by an auxiliary decoder. It divides the code into square blocks (Figure~\ref{fig:blocks}). For each block it computes a minimum-weight correction on a window around the block, with edge weights given by the marginals of the window posterior, and keeps the edges that the block owns. A block is bad if the combined first-stage correction leaves a defect in it or a residual path from it to $\ell_\infty$ distance $L$; adding errors can remove both, so this event is not increasing. A deterministic lemma (Section~\ref{sec:cert-lemma}) shows that the decoder fails only if a family of bad-block clusters, or a chain of families, joins the two rough boundaries. With the independence of distant blocks, the lemma gives an explicit bound on the failure probability once blocks are bad with small enough probability, with a larger allowance for the blocks next to the smooth sides than for the others (Section~\ref{sec:cert-lemma} and Appendix~\ref{s1:sec:typed}). Under the two tested properties of the program (Section~\ref{sec:conf}), whether a block is bad depends only on the errors near it, and blocks in equivalent positions are bad with the same probability, so only one number per kind of block has to be bounded. Monte Carlo sampling bounds these numbers with exact binomial confidence bounds, in the manner of the percolation certificates mentioned above. Optimal decoding does at least as well as the auxiliary decoder, and the failure probability of optimal decoding is non-decreasing in $p$ and in the width and non-increasing in the distance (Section~\ref{sec:reduction}), so the bound at a single value of $p$, for codes made of whole blocks, gives a threshold.

Sections~\ref{sec:phenom} and~\ref{sec:cert-meas} carry both methods over to phenomenological noise, on its three-dimensional decoding graph. All theorems of Section~\ref{sec:setting} are proved in Lean~4 \cite{dMU21} with Mathlib \cite{mathlib20} (Section~\ref{sec:lean}), with the conditions of Theorems~\ref{thm:ml} and~\ref{thm:d1} taken as hypotheses; Section~\ref{sec:lean-trust} lists what the formal proofs do not cover.

\subsection{Organization}
Section~\ref{sec:setting} defines the codes and decoders, states the main results, explains the confidence statement and reduces Theorem~\ref{thm:ml} to a bound for the auxiliary decoder. Section~\ref{sec:count} proves the sampling-free bounds for bit flips and Section~\ref{sec:phenom} the sampling-free bound for measurement errors. Section~\ref{sec:cert} describes the auxiliary decoder, proves the deterministic bound and reports the certificates. Section~\ref{sec:lean} describes the formal proofs, and Section~\ref{sec:discussion} discusses the limits of these methods. Appendix~\ref{app:proof} proves Theorem~\ref{thm:cert} in full for a single level and describes how the proof changes for the type-dependent levels of the certificates, a case whose complete proof is the Lean development. Two supplements accompany the paper (see Code and data): the records of the experiments and of the formal checks, and the proof of a criterion for a threshold of optimal decoding in terms of quantities of a single finite window, which Section~\ref{sec:disc-stat} states informally.
\section{Setting and main results}\label{sec:setting}

\subsection{Decoding graphs}\label{sec:graphs}
All results concern one error sector of a surface code under independent errors, so they are statements about a decoding graph. A \emph{decoding graph} $G$ has a set $V$ of checks, in some cases two boundary vertices $b_1,b_2$ that carry no parity constraint, and a finite set of edges, the error locations; an edge between a check and a boundary vertex is a \emph{half-edge}. Under independent noise of strength $p$, the error $E$ contains each edge independently with probability $p$. The syndrome $\partial E\subseteq V$ is the set of checks of odd degree in $E$. A \emph{correction} is a set $C$ of edges with $\partial C=\partial E$. If $G$ has boundary vertices, $C$ \emph{fails} when $|C\cap\delta(b_1)|$ and $|E\cap\delta(b_1)|$ have different parity, where $\delta(b_1)$ is the set of half-edges at $b_1$; in particular, $E\oplus C$ then contains a path from $b_1$ to $b_2$. For the toric code, $C$ fails when $E\oplus C$ is homologically nontrivial.

We use the following graphs; the rotated code and the toric code are written in coordinates in Section~\ref{sec:count}.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item The \emph{planar code} $\mathcal P_{d,w}$ of distance $d\ge2$ and width $w\ge1$: checks $(x,y)$ with $0\le x\le w-1$ and $0\le y\le d-2$, an edge between any two checks at Euclidean distance $1$, and a half-edge from each check $(x,0)$ to $b_1$ and from each check $(x,d-2)$ to $b_2$. The bottom and top sides are rough and the left and right sides smooth. For $w=d$ this is one error sector of the unrotated planar code of distance $d$; under independent $X$ and $Z$ errors the other sector is the same graph rotated by a right angle, so for square codes the statements below apply to it by symmetry.
\item The \emph{rotated code} $\mathcal R_d$ of odd distance $d$: the checks are the $X$ checks of the rotated surface code with $d^2$ qubits, and the errors are $Z$ errors. Each qubit is an edge between the two $X$ checks that contain it; a qubit that lies in only one $X$ check is a half-edge to $b_1$ or to $b_2$, according to the rough side on which it lies.
\item The \emph{toric code} $\mathcal T_m$ of side $m$: checks $\mathbb Z_m^2$, each joined to its right and upper neighbour.
\item The \emph{phenomenological graph} $\mathcal Q_{d,w,T}$ of the planar code with $T\ge0$ noisy rounds of syndrome measurement and a final perfect round: vertices $(t,x,y)$ with $0\le t\le T$, $0\le x\le w-1$ and $0\le y\le d-2$, an edge between any two vertices at distance $1$ (space-like edges are data errors, time-like edges are errors of syndrome bits), and half-edges from $(t,x,0)$ to $b_1$ and from $(t,x,d-2)$ to $b_2$. Every edge has the same probability $p$, so data qubits and syndrome bits fail at the same rate.
\end{enumerate}

\subsection{Decoders}\label{sec:decoders}
A \emph{decoder} maps each syndrome to a logical class, possibly at random; it fails on $E$ when it outputs a class other than that of $E$. The \emph{maximum-likelihood} (ML) decoder outputs a class of largest posterior probability given the syndrome; it minimizes the failure probability among all decoders, randomized ones included. We write $\PML(G,p)$ for its failure probability. A \emph{minimum-weight decoder} outputs a correction of least size $|C|$. Our counting bounds concern
\[
\PMW(G,p)=\Pr\bigl(\text{some correction of least size fails}\bigr),
\]
so they hold for every rule of breaking ties. Every minimum-weight decoder with a fixed tie rule is a decoder, so $\PML(G,p)\le\PMW(G,p)$. A decoder has threshold at least $p_\ast$ on a family of codes if its failure probability tends to zero as $d\to\infty$ for every $p<p_\ast$, along codes whose width $w$, and for the phenomenological graph also the number $T$ of rounds, are at most polynomial in $d$. All our bounds give exponential decay in $d$ for every $p\le p_\ast$ along such codes.

\subsection{Results}\label{sec:results}
For $0<p\le p_\ast<\tfrac12$ put
\[
\rho(p_\ast,p)=\sqrt{\frac{p(1-p)}{p_\ast(1-p_\ast)}}\ \le 1 .
\]
Theorems~\ref{thm:planar}--\ref{thm:phenom} are proved outright. Theorems~\ref{thm:ml} and~\ref{thm:d1} are statistical: they hold with the confidence defined in Section~\ref{sec:conf}. Table~\ref{tab:results} in Section~\ref{sec:lean} lists the Lean theorems.

\begin{theorem}[planar code]\label{thm:planar}
Let $0<p\le0.0465$, $d\ge11$ and $w\ge1$, and put $\lambda=0.998\,\rho(0.0465,p)$. Then
\[
\PML(\mathcal P_{d,w},p)\le\PMW(\mathcal P_{d,w},p)\le w\cdot398.91\cdot\frac{\lambda^{d-11}}{1-\lambda}.
\]\end{theorem}

\begin{theorem}[rotated code]\label{thm:rotated}
Let $0<p\le0.0465$, let $d\ge11$ be odd, and put $\lambda=0.998\,\rho(0.0465,p)$. Then
\[
\PML(\mathcal R_d,p)\le\PMW(\mathcal R_d,p)\le 2d\cdot366{,}183{,}771.98\cdot\frac{\lambda^{d-11}}{1-\lambda}.
\]
\end{theorem}

\begin{theorem}[toric code]\label{thm:toric}
Let $0<p\le0.046$ and $m\ge1201$, and put $\lambda=0.997\,\rho(0.046,p)$. Then
\[
\PML(\mathcal T_m,p)\le\PMW(\mathcal T_m,p)\le m^2\cdot428{,}572{,}391.6\cdot\frac{\lambda^{m-10}}{1-\lambda}.
\]
For $0<p\le0.045$ and $m\ge769$ also $\PMW(\mathcal T_m,p)\le m^2\cdot383{,}157{,}811\cdot\lambda'^{\,m-8}/(1-\lambda')$ with $\lambda'=0.996\,\rho(0.045,p)$.
\end{theorem}

\begin{theorem}[measurement errors]\label{thm:phenom}
Let $0<p\le0.016$, $d\ge9$, $w\ge1$ and $T\ge0$, and put $\lambda=0.998\,\rho(0.016,p)$. Then
\[
\PML(\mathcal Q_{d,w,T},p)\le\PMW(\mathcal Q_{d,w,T},p)\le (T+1)\,w\cdot1.2827\cdot\frac{\lambda^{d-9}}{1-\lambda}.
\]\end{theorem}

In each of Theorems~\ref{thm:planar}--\ref{thm:phenom}, $\lambda<1$ for every $p$ in the stated range, so the failure probability decays exponentially in the distance; in Theorem~\ref{thm:phenom} the bound grows linearly in the number $T+1$ of rounds, so the failure probability per round decays exponentially in $d$. The thresholds of minimum-weight decoding and of ML decoding are therefore at least $0.0465$ for the planar and the rotated code, at least $0.046$ for the toric code, and at least $0.016$ for the planar code under phenomenological noise.

\begin{theorem}[optimal decoding at $p=0.105$]\label{thm:ml}
Let $L=650$ and $R=\tfrac32L-1=974$ be the block side and the window radius of the registered program. For $w\ge1$ and $d\ge 41L+1$ put $n_x=\max(6,\lceil w/L\rceil)$ and $n_y=\lfloor (d-1)/L\rfloor$. With confidence $1-10^{-9}$, under the conditions \textup{(V6)}, \textup{(Hcov)} and \textup{(Bin)} of Section~\ref{sec:conf}, the following holds: for every $p\in[0,0.105]$, every $w\ge1$ and every $d\ge41L+1$,
\begin{equation}\label{eq:ml}
\PML(\mathcal P_{d,w},p)\le 59\,n_x\,e^{-0.10\,(n_y-40)}+1.34\times10^{5}\,n_x\,e^{-0.015\,(n_y-40)} .
\end{equation}
In particular, under these conditions and with this confidence, if $w\ge1$ is a function of $d$ that grows subexponentially, that is, $w\,e^{-cd}\to0$ as $d\to\infty$ for every $c>0$, then for every $p\in[0,0.105]$ the probability $\PML(\mathcal P_{d,w},p)$ tends to $0$ and is at most $e^{-(d-1)/130000}$ for all large $d$. So, under these conditions and with this confidence, the optimal threshold of the planar code under independent bit flips is at least 0.105.
\end{theorem}

For $n_x=n_y=n$, as for $w=d-1=nL$, the right side of \eqref{eq:ml} is below $0.1$ from $n=1467$ and below $10^{-3}$ from $n=1787$, that is, from distance $953{,}551$ and $1{,}161{,}551$. For square codes, $w=d$, we have $n_x=n_y+1$, and the bound falls below $0.1$ and below $10^{-3}$ at the same values of $n_y$, $1467$ and $1787$. The constants of \eqref{eq:ml} are those of the Lean proof, and by Remark~\ref{rem:sharper} the observed counts do not lower them. The theorem concerns optimal, maximum-likelihood decoding of the planar code under independent bit flips. It says nothing about minimum-weight matching or about circuit-level noise, and $L$ and $R$ are the sizes of the blocks and windows of the auxiliary decoder, not code distances.

\begin{theorem}[optimal decoding with measurement errors at $p=0.02$]\label{thm:d1}
Let $L=35$ be the block side of the registered program of Section~\ref{sec:cert-meas}. For $w\ge1$, $T\ge0$ and $d\ge5L+1$ put $n_x=\max(5,\lceil w/L\rceil)$, $n_t=\max(5,\lceil (T+1)/L\rceil)$ and $n_y=\lfloor (d-1)/L\rfloor$. With confidence $1-10^{-9}$, under the conditions \textup{(V6)}, \textup{(Hcov)} and \textup{(Bin)} for this program (Section~\ref{sec:conf}), the following holds: for every $p\in[0,0.02]$, every $w\ge1$, every $T\ge0$ and every $d\ge5L+1$,
\begin{equation}\label{eq:d1}
\PML(\mathcal Q_{d,w,T},p)\le 804\,n_tn_x\,e^{-0.1008\,(n_y-47)}+5.11\times10^{6}\,n_tn_x\,e^{-0.007\,(n_y-47)} .
\end{equation}
In particular, under these conditions and with this confidence, if $w\ge1$ and $T$ are functions of $d$ that grow subexponentially, that is, $w\,e^{-cd}\to0$ and $T\,e^{-cd}\to0$ as $d\to\infty$ for every $c>0$, then for every $p\in[0,0.02]$ the probability $\PML(\mathcal Q_{d,w,T},p)$ tends to $0$ and is at most $e^{-(d-1)/28000}$ for all large $d$. Hence the optimal threshold of the planar code under phenomenological noise is at least $0.02$.
\end{theorem}

For $n_t=n_x=n_y=n$, as for $T+1=w=d-1=nL$, the right side of \eqref{eq:d1} is below $0.1$ from $n=5018$ and below $10^{-3}$ from $n=5713$, that is, from distance $175{,}631$ and $199{,}956$. As for Theorem~\ref{thm:ml}, these constants come from the Lean proof; they are not optimized.

\subsection{The confidence statement}\label{sec:conf}
Theorem~\ref{thm:ml} rests on a fixed program, the first stage of the auxiliary decoder of Section~\ref{sec:cert}, and on a random experiment that was registered before it ran. The bound \eqref{eq:ml} is a deterministic statement $S$. The Lean proof derives $S$ from (V6), (Hcov) and the hypothesis that seven unknown numbers $\varepsilon_t$ satisfy $\varepsilon_{\mathrm{bulk}}\le3.62\times10^{-4}$ and $\varepsilon_t\le4.8\times3.62\times10^{-4}=1.7376\times10^{-3}$ for the six edge types $t\in\{L0,L1,L2,R2,R1,R0\}$, where $\varepsilon_t$ is the probability that a reference block of type $t$ is bad under independent bit flips at $p=0.105$ (Section~\ref{sec:cert-exp}). The edge types are those of the block columns next to the smooth sides, where windows are clipped, and they are allowed the larger level. The experiment is sequential. The samples of each type are drawn in a fixed order, and each type is examined at three looks: after its first $75{,}040$, $112{,}560$ and $150{,}080$ samples for the bulk type, and after $12{,}560$, $18{,}840$ and $25{,}120$ samples for each edge type. A type is accepted at the first look $j$ at which at most $c_j$ of its first $n_j$ samples are bad, where $(c_1,c_2,c_3)=(1,7,15)$ for the bulk type and $(0,4,9)$ for each edge type, and its sampling stops there. The experiment accepts if every type is accepted at one of its looks.

\begin{definition}\label{def:conf}
A statement $S$ holds \emph{with confidence $1-\delta$} for a registered experiment if the experiment accepted and
$\Pr(\text{the experiment accepts and } S \text{ is false})\le\delta$,
where the probability is over the randomness of the experiment.
\end{definition}

The conditions are the following.
\begin{enumerate}[label=(\textup{\arabic*}),leftmargin=2em]
\item[(V6)] The first stage of the decoder reads only the syndrome: for every code size and every block, its output on the block depends on the error only through the syndrome in the window of the block.
\item[(Hcov)] The first stage commutes with translations: if a code is embedded in a larger one at an offset by whole blocks, with the sides that a block touches aligned, then the larger code's output on the image of a block is the image of the smaller code's output on the block, for every syndrome.
\item[(Bin)] For each type $t$ and each look $j$, the number of bad samples among the first $n_j$ samples of type $t$ has the binomial law with parameters $n_j$ and $\varepsilon_t$.
\end{enumerate}
Conditions (V6) and (Hcov) are properties of the registered program. The validations V2, V4 and V6 of Section~\ref{sec:cert-exp} tested them and found no mismatch. Table~\ref{tab:conditions} lists, for both certificates, what supports each condition and when it was tested. Validations are finite tests, so (V6) and (Hcov) remain validated hypotheses about the registered program, not proved facts. Condition (Bin) treats the pseudo-random numbers as independent uniform draws; it holds if the bad indicators of the samples of each type, in their fixed order, are independent and each equal to $1$ with probability $\varepsilon_t$. In this experiment one sample next to a smooth side serves the three edge types of that side at once, and some samples also carry bulk blocks; the order of each type's samples is fixed when the samples are dealt, from decisions already taken, and never by the order in which they finish, so a stopping-time argument gives (Bin) for every type (Section~\ref{sec:cert-exp}). The rounding of the flip probability is handled on paper, outside the formal proof. The sampler compares a uniform number in binary arithmetic with the floating-point number nearest to $0.105$, so its flip probability exceeds $0.105$ by less than $10^{-16}$. A sample uses fewer than $3.3\times10^{7}$ edges, so each $\varepsilon_t$ changes by less than $3.1\times10^{-9}$. This change is far inside the margins of the acceptance rule. Each threshold $c_j$ is the largest count whose exact one-sided Clopper--Pearson upper bound~\cite{CP34} for $\varepsilon_t$ at level $10^{-9}/3$, from $n_j$ samples, is at most the level of the type. These bounds are at most $3.6044\times10^{-4}$ for the bulk type and $1.73591\times10^{-3}$ for the edge types, rounded up, so they lie at least $1.5\times10^{-6}$ below the levels. So a type passes a given look with probability at most $10^{-9}/3$ whenever its bad probability is at least its bound there, and at the flip probability of the sampler a type whose $\varepsilon_t$ exceeds its level is bad with probability above the level minus $3.1\times10^{-9}$, which exceeds each of its bounds. Condition (Bin) also identifies the blocks sampled by the experiment with the reference blocks (Section~\ref{sec:cert-exp}); each sampled block lies in a patch of the code that contains all edges on which its bad event depends. Only the marginal law of each count at each look enters.

The experiment accepted (Table~\ref{tab:cert-counts}). Under (V6), (Hcov) and (Bin), if $S$ is false, then some type $t^\ast$, determined by the unknown numbers $\varepsilon_t$, has $\varepsilon_{t^\ast}$ above its level, and the experiment can accept only if $t^\ast$ is accepted at one of its three looks; by the previous paragraph this has probability at most $3\cdot10^{-9}/3=10^{-9}$. This is the confidence $1-10^{-9}$ of Theorem~\ref{thm:ml}. The level $10^{-9}$ is not divided among the seven types: the experiment accepts only if every type is accepted, that is, it rejects the union of the seven hypotheses that $\varepsilon_t$ exceeds its level only if it rejects each of them, and such an intersection--union test has the level of its component tests~\cite{Ber82}. The exact sums of the three binomial tail probabilities at the levels are $4.14\times10^{-10}$ for the bulk type and $8.62\times10^{-10}$ for each edge type. The confidence $1-10^{-9}$ is that of a single experiment: no other experiment was registered for this statement, every look was taken by an automated step that applied the registered rule, and a run halted and abandoned would have counted as a failed attempt (Section~\ref{sec:cert-exp}). Section~\ref{sec:cert-exp} also lists every certificate experiment registered for this paper or its earlier versions, with a bound for all of them together.

\begin{remark}[the observed levels]\label{rem:sharper}
For each type, $\hat\varepsilon_t$ is the exact one-sided Clopper--Pearson upper bound for $\varepsilon_t$ at level $10^{-9}/3$ at the look that accepted the type, plus $3.1\times10^{-9}$ for the rounding of the flip probability, with the sum rounded up on a grid of $10^{-8}$: $2.9068\times10^{-4}$ for the bulk type, $1.47747\times10^{-3}$ for $L0$, $L2$ and $R0$, $1.33054\times10^{-3}$ for $L1$, and $1.73591\times10^{-3}$ for $R1$ and $R2$. Each of these bounds holds alone with confidence $1-10^{-9}$, and all seven together with confidence $1-7\times10^{-9}$, by the union bound over the types. For the bound of Section~\ref{sec:cert}, with the edge levels $4.8$ times the bulk level, one number suffices: $\hat\varepsilon_b=3.6165\times10^{-4}$, the larger of $\hat\varepsilon_{\mathrm{bulk}}$ and the largest edge value divided by $4.8$, rounded up. With confidence $1-10^{-9}$ we have $\varepsilon_{\mathrm{bulk}}\le\hat\varepsilon_b$ and $\varepsilon_t\le4.8\,\hat\varepsilon_b$ for every edge type. Indeed, if the larger of $\varepsilon_{\mathrm{bulk}}$ and the largest $\varepsilon_t/4.8$ exceeded $\hat\varepsilon_b$, the type that attains this maximum would have $\varepsilon_t$ above its own bound $\hat\varepsilon_t$. This type is fixed by the unknown $\varepsilon_t$, and a fixed type has $\varepsilon_t$ above $\hat\varepsilon_t$ with probability at most $3\cdot10^{-9}/3$, one $10^{-9}/3$ for each of its three looks. These confidence statements are argued here, not in Lean; Lean checks the Clopper--Pearson inequalities behind each $\hat\varepsilon_t$ and behind $\hat\varepsilon_b$ (Section~\ref{sec:lean-ml}). At $p=0.105$ the observed counts give no sharper constants in \eqref{eq:ml}. The value $\hat\varepsilon_b$ is only $0.1\%$ below $3.62\times10^{-4}$, and evaluating the bound of Section~\ref{sec:cert} at $\hat\varepsilon_b$ in place of $3.62\times10^{-4}$ lowers its two constants from $58.51$ and $133{,}701$ to $58.47$ and $133{,}317$. These round up to $59$ and $1.34\times10^{5}$, the constants of \eqref{eq:ml}, so the values of $n$ given after Theorem~\ref{thm:ml} are unchanged. This evaluation is numerical, and Lean does not check it.
\end{remark}

Theorem~\ref{thm:d1} rests in the same way on a second registered experiment, with the program of Section~\ref{sec:cert-meas}. Its blocks are cubes of side $L=35$ in the coordinates $(t,x,y)$ of $\mathcal Q_{d,w,T}$, and its window radius is $R=34$. For this program, (V6) and (Hcov) are the statements above, with translations by whole blocks in each of the three directions. Condition (Bin) says that for each of the $25$ block types $t$ the number of bad samples has the binomial law with parameters $n=3\times10^{6}$ and $\varepsilon_t$, where $\varepsilon_t$ is the probability that the reference block of type $t$ is bad at $p=0.02$; as above, it also identifies the sampled blocks with the reference blocks. The experiment accepts if no type has more than $14$ bad samples. Under (V6), (Hcov) and (Bin), if some $\varepsilon_t>1.85\times10^{-5}$ then the probability of acceptance is at most $10^{-9}$, and otherwise \eqref{eq:d1} holds. The experiment accepted (Table~\ref{tab:cert-meas}), which gives the confidence $1-10^{-9}$ of Theorem~\ref{thm:d1}. Its validations of (V6) and (Hcov) at the registered radius ran only after the analysis (Table~\ref{tab:conditions}). The flip probability of its sampler exceeds $0.02$ by less than $1.8\times10^{-17}$, which changes each $\varepsilon_t$ by less than $3\times10^{-10}$. A type passes with probability at most $4\times10^{-11}$ whenever its bad probability is at least the Clopper--Pearson bound at $k=14$, and this bound lies more than $10^{-7}$ below $1.85\times10^{-5}$. So this rounding does not affect the confidence either.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.11\textwidth}p{0.41\textwidth}p{0.41\textwidth}@{}}
\toprule
condition & certificate at $p=0.105$ ($L=650$, $R=974$) & certificate at $p=0.02$ ($L=35$, $R=34$) \\
\midrule
(V6) & V6 at $(L,R)=(8,11)$, $(16,23)$ and $(24,35)$, also on the frames next to the smooth sides, and at the registered $(650,974)$, all before the registration & V6 at $(9,4)$ before the registration; at $R=L-1$ only after the analysis, at $(9,8)$ and $(35,34)$ \\
(Hcov) & the window-local design (Section~\ref{sec:cert-decoder}); V2 at $(8,11)$, $(16,23)$ and $(24,35)$ and V4 at $(24,35)$, both also on the frames next to the smooth sides, before the registration; the frame checks of Section~\ref{sec:cert-exp} & V2 and V4 at $(9,4)$ before the registration; at $R=L-1$ only after the analysis, at $(9,8)$ and $(35,34)$ \\
(Bin) & fixed looks, fresh seeds, the order of each type's samples fixed when they are dealt; samples identified with the reference blocks by construction and by V4 & fixed $n$, fresh seeds, every sample counted; samples identified with the reference blocks by construction and by V4 \\
the program & V1, also at the registered geometry, V3 and V5, before the registration; the gates of the run's implementation at the registered geometry (Section~\ref{sec:cert-exp}) & V1 at the registered geometry, V3 at $(9,4)$ \\
\bottomrule
\end{tabular}
\caption{The conditions of the two certificates and the validations that support them (Section~\ref{sec:cert-exp}); pairs $(L,R)$ give the block side and the window radius. No validation had a mismatch. Sections~R.2 and~R.3 of the records supplement give every run with its number of comparisons.}
\label{tab:conditions}
\end{table}

\subsection{From the auxiliary decoder to optimal decoding}\label{sec:reduction}
In Section~\ref{sec:cert} we bound the failure probability of an auxiliary decoder at $p=0.105$ on codes made of whole blocks, $\mathcal P_{n_yL+1,\,n_xL}$ with $n_x\ge6$ and $n_y\ge41$, by the right side of \eqref{eq:ml}, under the same conditions and with the same confidence. The first stage of this decoder is the registered program; its later stages are minimum-weight corrections with edge weights in $[0.98,1.02]$. The Lean proof of Theorem~\ref{thm:ml} takes unit weights there, so it has no hypothesis on them; this is allowed because only $\PML$ is bounded, the experiment measures only the first stage, and every such auxiliary decoder bounds $\PML$. Theorem~\ref{thm:ml} follows from this bound, the optimality of ML decoding and the next two lemmas, which hold for every code size.

\begin{lemma}[monotonicity in $p$]\label{lem:monoq}
For $0\le p\le p'\le\tfrac12$, $\PML(\mathcal P_{d,w},p)\le\PML(\mathcal P_{d,w},p')$.
\end{lemma}

\begin{proof}
If $p=\tfrac12$ there is nothing to prove. Otherwise let $N$ contain each edge independently with probability $r=(p'-p)/(1-2p)\in[0,\tfrac12]$, independently of $E$. Then $E'=E\oplus N$ contains each edge independently with probability $p(1-r)+(1-p)r=p'$. Consider the randomized decoder that, given $\partial E$, draws $N$, applies the ML decoder for $p'$ to the syndrome $\partial E\oplus\partial N=\partial E'$, and adds the class of $N$ to its output. Since the class of $E'$ is the class of $E$ plus the class of $N$, this decoder fails exactly when the ML decoder for $p'$ fails on $E'$. Its failure probability is therefore $\PML(\mathcal P_{d,w},p')$, and the ML decoder for $p$ does at least as well.
\end{proof}

\begin{proposition}[monotonicity in the size]\label{prop:monosize}
For fixed $p\in[0,1]$, $\PML(\mathcal P_{d,w},p)$ is non-increasing in $d$ and non-decreasing in $w$.
\end{proposition}

\begin{proof}
From $d$ to $d+1$: the checks of $\mathcal P_{d,w}$ are the checks of $\mathcal P_{d+1,w}$ in rows $0,\dots,d-2$. Read the vertical edges of $\mathcal P_{d+1,w}$ between rows $d-2$ and $d-1$ as the half-edges of $\mathcal P_{d,w}$ at its top side. The restriction of an error of $\mathcal P_{d+1,w}$ to these edges and to the edges below them is an independent error of $\mathcal P_{d,w}$, with the same class, since the class is the parity at $b_1$, and its syndrome is the syndrome of the large code in rows $0,\dots,d-2$. Any decoder of $\mathcal P_{d,w}$ therefore gives a decoder of $\mathcal P_{d+1,w}$ with the same failure probability, and ML decoding of $\mathcal P_{d+1,w}$ does at least as well.

From $w$ to $w+1$: a decoder of $\mathcal P_{d,w}$ draws an independent error $N$ on the edges of $\mathcal P_{d,w+1}$ that are not edges of $\mathcal P_{d,w}$, that is, the vertical edges and half-edges of column $w$ and the horizontal edges between columns $w-1$ and $w$. From $\partial E$ and $N$ it computes the syndrome of $E\cup N$ in $\mathcal P_{d,w+1}$, applies ML decoding of $\mathcal P_{d,w+1}$ and adds the class of $N$, the parity of its half-edges at $b_1$. It fails exactly when ML decoding of $\mathcal P_{d,w+1}$ fails on $E\cup N$, an independent error of $\mathcal P_{d,w+1}$. Hence $\PML(\mathcal P_{d,w},p)\le\PML(\mathcal P_{d,w+1},p)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ml}]
Let $0\le p\le0.105$, $w\ge1$ and $d\ge41L+1$, and let $n_x,n_y$ be as in the theorem, so that $n_x\ge6$, $n_y\ge41$, $w\le n_xL$ and $d\ge n_yL+1$. Lemma~\ref{lem:monoq} and Proposition~\ref{prop:monosize} give
\[
\PML(\mathcal P_{d,w},p)\le\PML(\mathcal P_{d,w},0.105)\le\PML(\mathcal P_{n_yL+1,\,n_xL},0.105).
\]
The last probability is at most the failure probability of the auxiliary decoder on $\mathcal P_{n_yL+1,\,n_xL}$ at $p=0.105$, and by Section~\ref{sec:cert} this is at most the right side of \eqref{eq:ml}. For the last statement, $n_y\ge(d-1)/L-1$ and $0.015/L\ge1/65000$ give $e^{-0.10(n_y-40)}\le e^{-0.015(n_y-40)}\le e^{0.615-(d-1)/65000}$, so the right side of \eqref{eq:ml} is at most $1.35\times10^{5}\,e^{0.615}\,n_x\,e^{-(d-1)/65000}$. If $w$ grows subexponentially in $d$, so does $n_x\le\max(6,w/L+1)$, and this is at most $e^{-(d-1)/130000}$ for all large $d$.
\end{proof}

\section{Sampling-free bounds}\label{sec:count}

In this section we prove Theorems~\ref{thm:planar}, \ref{thm:rotated} and~\ref{thm:toric} by the scheme outlined in
Section~\ref{sec:intro-methods}. Two features are specific to this section: the smooth sides of the rotated code, which are not
parallel to the lattice axes, and the seam of the tie-break on the torus.

\subsection{Coordinates}\label{cnt:coord}
All three decoding graphs consist of points of $\mathbb Z^2$, or of $\mathbb Z_m^2$, joined by unit steps, together
with half-edges. We write $|u-v|$ for the $\ell^1$ distance, and a lattice path between $u$ and $v$ with $|u-v|$
steps is a \emph{geodesic}. Each half-edge is regarded as the unit step from its check to an \emph{outer point}, a
lattice point outside the graph, as follows.

\emph{Planar code.} For the check $(x',y')$ of $\mathcal P_{d,w}$ in Section~\ref{sec:graphs} we write
$(x,y)=(y',x')$. The checks are then the points of the box $B=[0,d-2]\times[0,w-1]$, each check $(0,y)$ has a
half-edge to $b_1$ with outer point $(-1,y)$, and each check $(d-2,y)$ has a half-edge to $b_2$ with outer point
$(d-1,y)$. These are the coordinates of the Lean statements, which write $n_x=d-1$ and $n_y=w$.

\emph{Rotated code.} The $d^2$ data qubits of $\mathcal R_d$ sit at the points $(a,b)$ with $0\le a,b\le d-1$. For
$0\le i,j\le d-2$ the plaquette with corners $(i,j)$, $(i+1,j)$, $(i,j+1)$, $(i+1,j+1)$ carries an $X$ check when
$i+j$ is even. The weight-two $X$ checks act on the qubits $(i,0),(i+1,0)$ for odd $i$ and on $(i,d-1),(i+1,d-1)$ for
even $i$, $0\le i\le d-2$; we place them at the positions $(i,-1)$ and $(i,d-1)$. The $X$ check at position $(i,j)$
gets the lattice coordinates $(x,y)=\bigl((i+j)/2,(i-j)/2\bigr)$, so that $x+y=i$ and $x-y=j$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item the checks are exactly the lattice points of $R_d=\{(x,y)\in\mathbb Z^2: 0\le x+y\le d-2,\ -1\le x-y\le d-1\}$;
\item two checks share a qubit if and only if they are lattice neighbours, and then they share exactly one;
\item the qubits that lie in only one $X$ check are the half-edges. At each check $z$ they correspond one-to-one to the
  unit steps $e$ for which $z+e$ lies beyond one of the \emph{rough lines} $x+y=-1$ and $x+y=d-1$ and inside the
  \emph{smooth range} $-1\le x-y\le d-1$; the outer point of the half-edge is $z+e$. The half-edges across $x+y=-1$
  are the qubits of the column $a=0$ and join $b_1$; those across $x+y=d-1$ are the qubits of the column $a=d-1$ and
  join $b_2$. There are $d$ of each.
\end{enumerate}
These facts follow from the definitions. We also checked them by explicit construction for $d\le21$, and the Lean
development identifies the failure probability of the rotated code with that of this graph
(Section~\ref{sec:lean-count}). A check can have two half-edges to the same boundary vertex; they are different
edges. We call the lines $x-y=-1$ and $x-y=d-1$ the bottom and the top \emph{smooth sides}, and
$h(z)=(d-1)-(x-y)$ the \emph{height} of a point $z=(x,y)$ below the top side.

\emph{Toric code.} We write the checks of $\mathcal T_m$ as $(x,y)$ with $x,y\in\{0,\dots,m-1\}$; each check is
joined to $(x\pm1,y)$ and $(x,y\pm1)$, modulo $m$.

\subsection{Tie-break, failure paths and exclusion rules}\label{cnt:rules}
For the planar and the rotated code let $\phi(x,y)=x+9y$. For the toric code let $\phi(x,y)=x$, the representative in
$\{0,\dots,m-1\}$; this is a function on $\mathbb Z_m^2$, which jumps across the \emph{seam} between the columns $m-1$
and $0$. For a set $S$ of edges let $\Phi(S)$ be the sum of $\phi(u)+\phi(v)$ over the edges $\{u,v\}$ of $S$, where a
half-edge contributes its check and its outer point.

Suppose that some correction of least size fails, and let $C^\ast$ be one with the least value of $\Phi$ among the
failing corrections of least size. The set $E\oplus C^\ast$ has even degree at every check. For the planar and the
rotated code it has odd degree at $b_1$ and at $b_2$, so it contains a simple path $\gamma$ from $b_1$ to $b_2$. Its
first and last edges are half-edges, and its \emph{interior} $\gamma'$, the path without them, joins a check on the
side of $b_1$ to a check on the side of $b_2$. So $\gamma'$ has at least $d-2$ edges: in $\mathcal P_{d,w}$ the
coordinate $x$ runs from $0$ to $d-2$, and in $\mathcal R_d$ every step changes $x+y$ by $\pm1$, from $0$ to $d-2$.
For the toric code $E\oplus C^\ast$ is not null-homologous, so it contains a simple cycle $\gamma$ that is not
null-homologous, and $\gamma$ has at least $m$ edges; we put $\gamma'=\gamma$. In all cases $C^\ast\oplus\gamma$ is a
correction, so $|\gamma\cap E|\ge|\gamma\cap C^\ast|$ because $C^\ast$ has least size. We label the edges of $\gamma$ in
$E$ by $\mathsf E$ and those in $C^\ast$ by $\mathsf C$; every edge of $\gamma$ gets exactly one label.

A \emph{window} is a sub-path $\sigma$ of $\gamma'$ between two checks $u\ne v$. We write $n_E$ and $n_C$ for the
numbers of its labels, $\sigma_E$ and $\sigma_C$ for its sets of $\mathsf E$- and $\mathsf C$-edges, and $T_\sigma$
for the set of checks of odd degree in $\sigma_C$. An \emph{alternative} to a set $S$ of edges is a set $A$ of edges of
the graph with the same checks of odd degree as $S$, such that $A$ has an even number of half-edges at $b_1$ (planar
and rotated code), respectively such that $|S|+|A|<m$ (toric code).

\begin{lemma}\label{cnt:lem-rules}
Let $\sigma$ be a window from $u$ to $v$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $n_C-n_E\le|A|$ for every alternative $A$ to $\sigma$;
\item if $n_C-n_E=|A|$ for an alternative $A$ to $\sigma$, then $\Phi(\sigma_C)\le\Phi(\sigma_E)+\Phi(A)$;
\item $n_C\le|A|$ for every alternative $A$ to $\sigma_C$;
\item if $n_C=|A|$ for an alternative $A$ to $\sigma_C$, then $\Phi(\sigma_C)\le\Phi(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For an alternative $A$ to $\sigma$ put $C'=C^\ast\oplus\sigma\oplus A$. It is a correction, since $\sigma\oplus A$ has
even degree at every check, and $|C'|=|C^\ast|-n_C+n_E+|A|-2k$, where $k$ is the number of edges of $A$ in
$(C^\ast\setminus\sigma_C)\cup\sigma_E$. It fails, because $C'\oplus C^\ast=\sigma\oplus A$ has an even number of
half-edges at $b_1$, respectively has fewer than $m$ edges and is therefore null-homologous. Since $C^\ast$ has least
size, (i) follows. In the case of (ii), $k=0$, so $C'$ is a failing correction of least size; it is the disjoint union
of $C^\ast\setminus\sigma_C$, $\sigma_E$ and $A$, so $\Phi(C')=\Phi(C^\ast)-\Phi(\sigma_C)+\Phi(\sigma_E)+\Phi(A)$, and
the choice of $C^\ast$ gives (ii). Parts (iii) and (iv) follow in the same way from $C''=C^\ast\oplus\sigma_C\oplus A$,
with $|C''|=|C^\ast|-n_C+|A|-2k''$, where $k''$ is the number of edges of $A$ in $C^\ast\setminus\sigma_C$.
\end{proof}

The certificates apply Lemma~\ref{cnt:lem-rules} with explicit alternatives (Figure~\ref{fig:path}): in (i) and (ii) a geodesic from $u$ to $v$,
and in (iii) and (iv) the union of geodesics that join the pairs of a perfect matching of $T_\sigma$ of least total
length $c(T_\sigma)$. If these geodesics overlap, the edges used an odd number of times form an alternative with fewer
than $c(T_\sigma)$ edges; so when $n_C=c(T_\sigma)$, (iii) forces them to be disjoint, and (iv) applies to their union.
In (ii) and (iv) the strongest test uses geodesics of least $\Phi$.
For $\phi=x+9y$ the least $\Phi$ among all lattice geodesics from $u$ to $v$ is attained by the \emph{canonical
geodesic}, which takes its steps in increasing order of their $\phi$-increments, that is, in the order $-y,-x,+x,+y$:
exchanging two consecutive steps whose increments are in the wrong order lowers $\Phi$. Two consecutive
$\mathsf C$-edges that turn a corner form a window with $n_C=2=|u-v|$, so by (ii) they turn from the smaller to the
larger $\phi$-increment whenever the other corner is available. We say that a window \emph{fails a test} if (i)--(iv)
are violated for one of these edge sets. By Lemma~\ref{cnt:lem-rules}, no window of $\gamma'$ fails a test, as long as
every edge set used in a test is an alternative. Whether it is depends on the graph.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.75]
\tikzset{E/.style={very thick}, C/.style={very thick,dash pattern=on 4pt off 2.5pt}, A/.style={very thick,dotted,red!70!black}}
\foreach \x in {0,...,7} \foreach \y in {0,...,4} \fill[black!45] (\x,\y) circle (0.06);
\draw[black!40] (-1,-0.5) -- (-1,4.5);
\draw[black!40] (8,-0.5) -- (8,4.5);
\node[below] at (-1,-0.5) {$b_1$};
\node[below] at (8,-0.5) {$b_2$};
\draw[E] (-1,2) -- (0,2);
\draw[C] (0,2) -- (1,2);
\draw[E] (1,2) -- (1,3) -- (2,3);
\draw[C] (2,3) -- (3,3);
\draw[E] (3,3) -- (3,2) -- (4,2);
\draw[C] (4,2) -- (4,1);
\draw[E] (4,1) -- (6,1);
\draw[C] (6,1) -- (6,2);
\draw[E] (6,2) -- (8,2);
\draw[A] (4,2) -- (6,2);
\node[above left] at (4,2) {$u$};
\node[above right] at (6,2) {$v$};
\node[above] at (5,2) {$A$};
\node[below] at (5,1) {$\sigma$};
\draw[E] (0,5.3) -- (0.8,5.3); \node[right] at (0.8,5.3) {$\mathsf E$};
\draw[C] (2.5,5.3) -- (3.3,5.3); \node[right] at (3.3,5.3) {$\mathsf C$};
\draw[A] (5,5.3) -- (5.8,5.3); \node[right] at (5.8,5.3) {geodesic};
\end{tikzpicture}
\caption{An example of a labelled failure path in the planar code $\mathcal P_{9,5}$, drawn in the coordinates of Section~\ref{cnt:coord}. These exchange the two axes of Section~\ref{sec:graphs}, so the rough sides are on the left and the right, and the half-edges join the checks of the columns $x=0$ and $x=7$ to $b_1$ and $b_2$. Let $C^\ast$ be a failing correction of least size that minimizes the tie-break $\Phi$. Then $E\oplus C^\ast$ contains a path $\gamma$ from $b_1$ to $b_2$, whose edges in $E$ are labelled $\mathsf E$ (solid) and whose edges in $C^\ast$ are labelled $\mathsf C$ (dashed). The window $\sigma$ of $\gamma$ from $u$ to $v$ consists of the four edges through $(4,1)$, $(5,1)$ and $(6,1)$. Replacing $\sigma$ by the geodesic $A$ (dotted) gives another failing correction, $C^\ast\oplus\sigma\oplus A$. Since $C^\ast$ has least size, every window satisfies $n_C-n_E\le|u-v|$, here $2-2\le2$. Windows that violate this inequality, or that attain it and lose the tie-break, cannot occur (Lemma~\ref{cnt:lem-rules}), and the count of Section~\ref{cnt:count} includes only labelled paths without them.}
\label{fig:path}
\end{figure}

\subsection{The tests in each graph}\label{cnt:regions}

\emph{Planar code.} Every lattice geodesic between two points of the box $B$ stays in $B$. So every geodesic between
checks of a window is an alternative (it has no half-edge), and the tests use all lattice geodesics, with no condition
on the position of the window.

\emph{Rotated code.} Two lemmas make the tests valid in $R_d$. The first handles the rough sides.

\begin{lemma}\label{cnt:lem-rough}
Let $P$ be a set of unit steps forming paths between checks of $R_d$, all of whose points lie in the smooth range
$-1\le x-y\le d-1$. Then $\mathcal R_d$ contains a set $A$ of edges with the same checks of odd degree as $P$ and an
even number of half-edges at $b_1$ and at $b_2$, such that $|A|\le|P|$, and $\Phi(A)=\Phi(P)$ if $|A|=|P|$.
\end{lemma}

\begin{proof}
A point of $P$ outside $R_d$ lies beyond a rough line. A maximal stretch of a path of $P$ outside $R_d$ leaves $R_d$ by
a step from a check $z$ to a point $t$ and returns by a step from a point $t'$ to a check $z'$; it stays beyond one
rough line, since every step changes $x+y$ by $\pm1$. The steps $z\to t$ and $t'\to z'$ cross this line and end in the
smooth range, so by (c) they are half-edges of $z$ and of $z'$ to the same boundary vertex, with outer points $t$ and
$t'$. Replace each such stretch by these two half-edges, and let $A$ be the set of edges used an odd number of times.
A stretch has at least two steps, and exactly two when $t=t'$; then the two half-edges have the same value of $\Phi$
as the two steps they replace. So $|A|\le|P|$, with equality only if every stretch has two steps and no edge is used
twice, in which case $\Phi(A)=\Phi(P)$. Half-edges are added in pairs at one boundary vertex.
\end{proof}

The second handles the smooth sides. Write $\xi=x-y$.

\begin{lemma}[band lemma]\label{cnt:lem-band}
Let $a,b\in\mathbb Z^2$, let $c\ge\max(\xi(a),\xi(b))$, and let $P$ be a geodesic from $a$ to $b$ of least $\Phi$
among the geodesics all of whose points satisfy $\xi\le c$. Then every point of $P$ satisfies
$\xi\ge\min\bigl(\xi(a),\xi(b),c-1\bigr)$. Without the constraint $\xi\le c$, every point of the canonical geodesic
satisfies $\xi\ge\min(\xi(a),\xi(b))$.
\end{lemma}

\begin{proof}
A geodesic uses one horizontal and one vertical direction. If its profile $\xi$ is not monotone, the two directions
are $+x,+y$ or $-x,-y$. In both cases one of them, $s_1$, raises $\xi$ by $1$ and has the smaller $\phi$-increment
($+x$ against $+y$, and $-y$ against $-x$), while the other, $s_2$, lowers $\xi$ by $1$. Exchanging two consecutive
steps $s_2,s_1$ into $s_1,s_2$ lowers $\Phi$ by $2(\phi(s_2)-\phi(s_1))>0$ and raises the point between them by $2$ in
$\xi$. Suppose that the least value $l$ of $\xi$ on $P$ is below $\min(\xi(a),\xi(b),c-1)$. At the first point of $P$
with $\xi=l$, the path arrives by a step $s_2$ and leaves by a step $s_1$, from a point at level $l+1\le c-1$; the
exchange keeps the path at $\xi\le c$ and lowers $\Phi$, a contradiction. Without the constraint the same exchange
applies at every level, and the canonical geodesic is the unique geodesic of least $\Phi$.
\end{proof}

For a window $\sigma$ let $\xi_\sigma$ be the least value of $\xi$ on its points. The points of $\sigma$ lie in
$R_d$, so $\xi_\sigma\ge-1$, and since consecutive points differ by $1$ in $\xi$ and all satisfy $\xi\le d-1$, also
$\xi_\sigma\le d-2$. The tests for $\mathcal R_d$ use, for each pair of checks of the window, a geodesic of least
$\Phi$ among those whose points have height $h\ge0$, that is, $\xi\le c=d-1$; in (iii) and (iv) these are taken over
the pairs of a least-length matching. By Lemma~\ref{cnt:lem-band} and $\xi_\sigma\le d-2$, every such geodesic stays at
$\xi\ge\xi_\sigma\ge-1$, inside the smooth range. Lemma~\ref{cnt:lem-rough} turns it, or the union of the matching
geodesics, into an edge set $A$ of $\mathcal R_d$ with no more edges. If $A$ has fewer edges, the window violates (i)
or (iii) for the alternative $A$; otherwise $\Phi(A)$ equals the $\Phi$ of the geodesics. In both cases a window that
fails a test violates Lemma~\ref{cnt:lem-rules}. This holds for every $d$.

The tests of a window depend on its position only through the ceiling $\xi\le d-1$. A geodesic between two points
$a,b$ of a window rises at most $|a-b|\le M$ above $\max(\xi(a),\xi(b))$, where $M$ bounds the number of edges of the
windows we test. So if all points of a window have height at least $M$, the ceiling does not bind, and the tests are
those of the planar code (all lattice geodesics).

\emph{Toric code.} The windows we test have at most $M$ edges, and every alternative used has at most $M$ edges, with
$2M<m$. So $|\sigma|+|A|<m$ for these edge sets, and the tests use all lattice geodesics on the torus, compared by the
true $\Phi$. Measure the position of a point by its \emph{offset} $o$ from the seam, the representative of its column
in $\{-\lfloor m/2\rfloor,\dots,\lceil m/2\rceil-1\}$, so that $\phi=o$ for $o\ge0$ and $\phi=m+o$ for $o<0$. A window
and its alternatives lie in the range of offsets spanned by the window. If this range does not contain both $-1$ and
$0$, the window lies on one side of the seam, $\phi$ is affine there, and the tests are those of the planar code with
$\phi(x,y)=x$, whose canonical order is $-x$, then the vertical steps, then $+x$.

\begin{lemma}\label{cnt:lem-seam}
For a window of at most $M$ edges, the outcome of every test is the same for all $m>4M^2$.
\end{lemma}

\begin{proof}
For $m>2M$ the window and its alternatives do not wrap around the torus, and their points have offsets within $M$ of
the offset of the first point of the window. Only (ii) and (iv), and the choice of a geodesic or matching of least
$\Phi$, compare values of $\Phi$, and each comparison is between two edge sets with the same number of edges, at most
$2M$ in total, hence at most $4M$ endpoints. Each side equals $mN+Q$, where $N$ counts its endpoints at negative offsets
and $Q$ is the sum of the offsets of its endpoints. The difference is $m\,\Delta N+\Delta Q$; $\Delta N$ does not
depend on $m$, and $\Delta Q$ does not change if all offsets are shifted by the same amount, so measuring them from the
first point of the window gives $|\Delta Q|\le4M\cdot M<m$. Hence the sign of the difference is the lexicographic sign
of $(\Delta N,\Delta Q)$, which does not depend on $m$.
\end{proof}

The certificates evaluate the tests with a fixed large value in place of $m$, and the Lean statements require
$m\ge L_0=4M(h_0+M)+1$ with $h_0=K+M+1$ (that is, $L_0=1201$ for $M=10$ and $L_0=769$ for $M=8$), which is larger than
$4M^2$.

\subsection{Counting}\label{cnt:count}
For a fixed labelled path, the event that it occurs as $\gamma$ with these labels has probability at most
$p^{n_E}(1-p)^{n_C}$, where $n_E$ and $n_C$ now count the labels of the whole path: its $\mathsf E$-edges lie in $E$,
and its $\mathsf C$-edges lie in $C^\ast$ and therefore not in $E$. Because $n_E\ge n_C$ on $\gamma$, this is at most
$\omega_E^{n_E}\omega_C^{n_C}$ with $\omega_E=pX$ and $\omega_C=(1-p)/X$, for every $X\ge1$.

Fix $M\ge3$ and $K=M-1$. A \emph{state} is a walk of $K$ unit steps through $K+1$ distinct points, with a label on
each step, none of whose windows fails a test. A \emph{successor} of a state appends one labelled step to a point
outside the walk, such that no window of at most $M$ edges that ends with the new step fails a test; the oldest step is
then dropped, and $\omega(s\to s')$ is the weight of the new label. If a positive potential $H$ on the states satisfies
\begin{equation}\label{cnt:row}
  \sum_{s'\ \text{successor of}\ s}\omega(s\to s')\,H(s')\le\lambda\,H(s)\qquad\text{for every state }s,
\end{equation}
then by induction on $n$ the labelled continuations of $n$ steps of a state $s$ weigh at most
$\lambda^{n}H(s)/\min H$. Every labelled simple path none of whose windows of at most $M$ edges fails a test is such a
continuation of its first $K$ steps, because each of its windows of at most $M$ edges ends at some step and lies in the
$M$-step suffix there.

\emph{Planar code.} The tests do not depend on the position of the window, so the states are translation classes of
labelled walks in $\mathbb Z^2$. A state whose points lie in $B$ has no successor inside $B$ that it lacks in
$\mathbb Z^2$, so the rows \eqref{cnt:row} of the system on $\mathbb Z^2$ imply those of all states in $B$, and no
boundary types occur.

\emph{Rotated code.} Here the tests near the top side depend on the heights. Let $h_0=2K+6$. A state whose last point
has height $h<h_0$ carries $h$; it is a \emph{near} state $(s,h)$. A state whose last point has height $h\ge h_0$ is the
translation class $s$ of its walk and gets the potential $H(s)$ of the planar system; the tests of its successors are
those of the planar code, because every point of a window that ends at the new point has height at least
$h_0-1-M=M+3$. The rows to check are therefore: the rows of the near states, whose successors are near states or, at
height $h_0$, far states; the rows of the far states at height exactly $h_0$, whose successors at height $h_0-1$ are
near states; and the rows of the planar system for the far states above $h_0$. Near the bottom side and the rough
sides the walks of $\mathcal R_d$ are among these walks, with the same tests, so these rows suffice for every
$d\ge11$; for small $d$ some modelled heights do not occur.

\emph{Toric code.} Here the tests of windows that straddle the seam depend on the offsets. Let $h_0=K+M+1$. A state
whose last point has offset $o\in[-h_0,h_0-1]$ carries $o$; every other state is the translation class of its walk and
gets the potential of the system on $\mathbb Z^2$ with $\phi(x,y)=x$. Every window of a far state and of its successors
lies on one side of the seam, with offsets at least $h_0-1-M=K$ or at most $-h_0+M=-K-1$, so its tests are those of
the system with $\phi=x$. The rows to check are those of the near states, of the far states at the two interfaces
$o=h_0$ and $o=-h_0-1$, whose successors at offsets $h_0-1$ and $-h_0$ are near states, and of the system with
$\phi=x$. By Lemma~\ref{cnt:lem-seam} the tests, and hence the rows, are the same for all $m\ge L_0$. We also need
$m\ge 2h_0+2M+2$, so that the zone near the seam does not wrap around the torus; this is implied by $m\ge L_0$.

\subsection{The certificates}\label{cnt:cert}
Table~\ref{cnt:tab-cert} lists the certificates. Each is a positive integer potential on the states of the system
described above, and every row \eqref{cnt:row} is checked in exact integer arithmetic. The potentials are at most
$2^{34}$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcccccccc@{}}
\toprule
code & $M$ & $h_0$ & states & transitions & $p_\ast$ & $X$ & $\lambda$ & largest ratio\\
\midrule
planar & $10$ & -- & $3{,}883{,}082$ & $19{,}106{,}700$ & $0.0465$ & $3.091$ & $0.998$ & $0.999306$\\
rotated & $10$ & $24$ & $82{,}148{,}725+2\cdot3{,}883{,}082$ & $438{,}790{,}694$ & $0.0465$ & $3.091$ & $0.998$ & $1-7.8\cdot10^{-10}$\\
toric & $10$ & $20$ & $157{,}107{,}748+3\cdot3{,}930{,}982$ & $832{,}352{,}608$ & $0.046$ & $3.12228$ & $0.997$ & $1-1.4\cdot10^{-9}$\\
toric & $8$ & $16$ & $5{,}084{,}396+3\cdot159{,}004$ & $27{,}561{,}980$ & $0.045$ & $3.1943$ & $0.996$ & $1-1.5\cdot10^{-9}$\\
\bottomrule
\end{tabular}
\caption{The certificates; $p_\ast$, $X$ and $\lambda$ are exact decimals. For the rotated and the toric code the
states are the near states plus one copy of the far system for each interface and one for the rows above it, and
likewise the transitions. The last column is the largest ratio of the two sides of \eqref{cnt:row}, rounded to the
digits shown; the exact check is in integers.}
\label{cnt:tab-cert}
\end{table}

The constants of Theorems~\ref{thm:planar}--\ref{thm:toric} are start sums of these potentials. With
$\omega(s)=\prod\omega$ over the labels of the walk $s$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item planar: $K_0=(\omega_E+\omega_C)^2\sum_s\omega(s)H(s)/\min H\le398.91$;
\item rotated: $K_{\mathrm{rot}}=(\omega_E+\omega_C)^2\max_{h}S(h)/\min H\le366{,}183{,}771.98$, where $S(h)$ is the sum of
  $\omega(s)H$ over the states whose first point has height $h$, each taken with the potential of its near or far copy;
\item toric: $K_{\mathrm{tor}}=(\omega_E+\omega_C)\max_{o}S(o)/\min H$, with $S(o)$ defined in the same way by the
  offset $o$ of the first point; $K_{\mathrm{tor}}\le428{,}572{,}391.6$ for $M=10$ and $K_{\mathrm{tor}}\le383{,}157{,}811$
  for $M=8$.
\end{enumerate}
These values are computed exactly from the certificate data, in the weights at $p=p_\ast$.

\subsection{Proofs}\label{cnt:proofs}
Below, $p_\ast$, $X$ and $\lambda$ are those of Table~\ref{cnt:tab-cert}. For $p<p_\ast$ put
\[
  X_p=X\sqrt{\frac{p_\ast(1-p)}{p(1-p_\ast)}}\ \ge X .
\]
Then $\omega_E$ and $\omega_C$ both scale by $\rho(p_\ast,p)$; the rows are linear in the weights and the tests do not
depend on $p$, so every row holds with $\lambda\rho(p_\ast,p)$ in place of $\lambda$, and the start sums do not
increase. It therefore suffices to prove each bound at $p=p_\ast$, with $\lambda$ replaced by $\lambda\rho(p_\ast,p)$ for
smaller $p$. In each case $\PML\le\PMW$.

\begin{proof}[Proof of Theorem~\ref{thm:planar}]
By Lemma~\ref{cnt:lem-rules} and Section~\ref{cnt:regions}, $\PMW(\mathcal P_{d,w},p)$ is at most the total weight of the
labelled paths from $b_1$ to $b_2$ none of whose windows fails a test. Bound the two half-edges of each path, summed
over their labels, by $\omega_E+\omega_C$ each. The interior starts at one of the $w$ checks $(0,y)$ and has at least
$d-2$ edges, so with the certificate and Section~\ref{cnt:count}
\[
  \PMW(\mathcal P_{d,w},p)\le w\,K_0\sum_{\ell\ge d-2}\lambda^{\ell-K}\le w\cdot398.91\cdot\frac{\lambda^{d-11}}{1-\lambda}
\]
with $K=9$ and $\lambda=0.998\,\rho(0.0465,p)$. The condition $d\ge11$ makes the interior at least $K$ steps long, so that
it begins with a state.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rotated}]
As for the planar code, now with the tests and the near states of $\mathcal R_d$, valid for every $d$ by
Section~\ref{cnt:regions}. The path $\gamma$ starts with one of the $d$ half-edges at $b_1$; its interior starts at the
check $z$ of this half-edge, and the first $K$ steps form a state whose first point has height $h(z)$. The interior has
at least $d-2$ edges and ends at a check with at most two half-edges to $b_2$. Hence
\[
  \PMW(\mathcal R_d,p)\le d\cdot2\cdot K_{\mathrm{rot}}\sum_{\ell\ge d-2}\lambda^{\ell-K}\le 2d\cdot366{,}183{,}771.98\cdot\frac{\lambda^{d-11}}{1-\lambda}
\]
with $K=9$ and $\lambda=0.998\,\rho(0.0465,p)$; as for the planar code, $d\ge11$ makes the interior at least $K$ steps long.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:toric}]
Every point of $\mathcal T_m$ can be the first point of $\gamma$. Fix one, and follow $\gamma$ from it. Its first $\ell-1$
steps, where $\ell\ge m$ is the length of $\gamma$, form a labelled simple path whose windows pass the tests, and the
last step closes the cycle; we bound the closing step, summed over its labels, by $\omega_E+\omega_C$, and we do not
test the windows that contain it. The first $K$ steps form a state whose first point has offset $o$. By
Lemma~\ref{cnt:lem-seam} and Section~\ref{cnt:count}, for $m\ge L_0$,
\[
  \PMW(\mathcal T_m,p)\le m^2K_{\mathrm{tor}}\sum_{\ell\ge m}\lambda^{\ell-1-K}=m^2K_{\mathrm{tor}}\frac{\lambda^{m-1-K}}{1-\lambda}.
\]
For $M=10$ we have $K=9$, $h_0=20$, $L_0=1201$, $\lambda=0.997\,\rho(0.046,p)$ and the bound
$m^2\cdot428{,}572{,}391.6\cdot\lambda^{m-10}/(1-\lambda)$. For $M=8$ we have $K=7$, $h_0=16$, $L_0=769$,
$\lambda'=0.996\,\rho(0.045,p)$ and the bound $m^2\cdot383{,}157{,}811\cdot\lambda'^{\,m-8}/(1-\lambda')$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{lcccccc}
\toprule
$M$ (longest window) & 4 & 6 & 8 & 9 & 10 & 11\\
\midrule
states & 240 & 6{,}258 & 157{,}618 & 779{,}946 & 3{,}883{,}082 & 19{,}106{,}700\\
$p$ at which the Perron root is $1$ & 0.0420 & 0.0445 & 0.0459 & 0.0462 & 0.0468 & 0.0470\\
\bottomrule
\end{tabular}
\caption{Growth of labelled paths in $\mathbb Z^2$ under the tests with $\phi=x+9y$ on windows of at most $M$ edges,
minimized over $X$ (floating-point Perron roots). Only the certificates of Section~\ref{cnt:cert} enter the proofs.}
\label{cnt:tab-growth}
\end{table}

\begin{remark}\label{cnt:remarks}
Without exclusion rules the count above is the argument of Dennis, Kitaev, Landahl and Preskill~\cite{DKLP02}, with the
labels in place of the half-weight condition, and it gives about $0.037$. The rules remove part of the multiplicity of
the union bound: they keep only the crossing and the labels of one canonical minimum-weight correction.
Table~\ref{cnt:tab-growth} shows how slowly the threshold of the method grows with the length of the windows. On the
torus the tie-break has no vertical term, since a function on $\mathbb Z_m^2$ that is linear in both directions would
have two seams; with $\phi=x$ the growth rate reaches $1$ at about $0.0465$ for $M=10$, slightly below the planar
value. The rotated code uses the potential of the planar certificate far from the top side, so the two theorems hold at
the same $p_\ast$.
\end{remark}

\section{Measurement errors}\label{sec:phenom}

In this section we prove Theorem~\ref{thm:phenom}. The decoding graph $G=\mathcal Q_{d,w,T}$ of
Section~\ref{sec:graphs} has the points of the box $B=[0,T]\times[0,w-1]\times[0,d-2]$ as checks, an edge between any
two checks at distance $1$, and half-edges from the checks $(t,x,0)$ to $b_1$ and from the checks $(t,x,d-2)$ to $b_2$.
We write $|u-v|$ for the $\ell^1$ distance of two checks, and a path between checks $u,v$ with $|u-v|$ edges is a
\emph{geodesic}. Every geodesic between two checks of $B$ stays in
$B$, since $B$ is a box.

\subsection{Failure paths and exclusion rules}\label{phen:rules}
Let $\phi(t,x,y)=81t+x+9y$, and for a set $S$ of edges let $\Phi(S)$ be the sum of $\phi(u)+\phi(v)$ over the edges
$\{u,v\}\in S$ between checks. If some correction of least size fails, let $C^\ast$ be one with the least value of $\Phi$ among the failing
corrections of least size.
The set $E\oplus C^\ast$ has even degree at every check and odd degree at $b_1$ and $b_2$, so it contains a simple path
$\gamma$ from $b_1$ to $b_2$. The interior of $\gamma$ (without its two half-edges) meets all $d-1$ rows, so it has at
least $d-2$ edges. Since $C^\ast\oplus\gamma$ is a correction, $|\gamma\cap E|\ge|\gamma\cap C^\ast|$. We label the
edges of $\gamma$ in $E$ by $\mathsf E$ and those in $C^\ast$ by $\mathsf C$; every edge of $\gamma$ gets one label. A
\emph{window} is a sub-path $\sigma$ of $\gamma$ between checks $u\ne v$ that contains no half-edge; $n_E$ and $n_C$
count its labels, and $\sigma_E$, $\sigma_C$ are its labelled edge sets.

\begin{lemma}\label{phen:lem-rules}
Every window $\sigma$ from $u$ to $v$ satisfies:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $n_C-n_E\le|u-v|$;
\item if $n_C-n_E=|u-v|$, then $\Phi(\sigma_C)\le\Phi(\sigma_E)+\Phi(P')$ for every geodesic $P'$ from $u$ to $v$;
\item $n_C\le c(T_\sigma)$, the least total length of a perfect matching of the set $T_\sigma$ of odd-degree checks of
  $\sigma_C$;
\item if $n_C=c(T_\sigma)$, then $\Phi(\sigma_C)\le\sum_k\Phi(P_k)$ for any geodesics $P_k$ joining the pairs of a
  least-length perfect matching of $T_\sigma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For a geodesic $P'$ from $u$ to $v$, $C'=C^\ast\oplus\sigma\oplus P'$ is a correction and
$|C'|\le|C^\ast|-n_C+n_E+|u-v|$. (ii) In the equality case $|C'|=|C^\ast|-2k$, where $k$ is the number of edges of
$P'$ in $(C^\ast\setminus\sigma_C)\cup\sigma_E$; hence $k=0$, and $C'$ has least size. It fails, because
$C'\oplus C^\ast=\sigma\oplus P'$ has no half-edge, and $\Phi(C')=\Phi(C^\ast)-\Phi(\sigma_C)+\Phi(\sigma_E)+\Phi(P')$;
the choice of $C^\ast$ gives the inequality. (iii) and (iv) follow in the same way from $C'=C^\ast\oplus\sigma_C\oplus
P''$, where $P''$ is the set of edges used an odd number of times by the $P_k$; if the $P_k$ overlap, then
$|P''|<c(T_\sigma)$ and $|C'|<|C^\ast|$.
\end{proof}

The least value of $\Phi$ over the geodesics from $u$ to $v$ is attained by the geodesic that takes its unit steps in
increasing order of their $\phi$-increments. By (ii), every run of $\mathsf C$-edges of $\gamma$ is this staircase; in
particular two $\mathsf C$-edges that turn a corner turn from the smaller to the larger $\phi$-increment.

\subsection{Counting}\label{phen:count}
The counting of Section~\ref{cnt:count} carries over, with $\mathbb Z^3$ in place of $\mathbb Z^2$ and
Lemma~\ref{phen:lem-rules} in place of the tests. A fixed labelled path occurs as $\gamma$ with probability at most
$\omega_E^{n_E}\omega_C^{n_C}$, with $\omega_E=pX$, $\omega_C=(1-p)/X$ and any $X\ge1$, since $n_E\ge n_C$ on
$\gamma$. States and successors are defined as there, with windows that satisfy the lemma, and if a positive potential
$H$ on the states satisfies
\begin{equation}\label{phen:row}
  \sum_{s'\ \text{successor of}\ s}\omega(s\to s')\,H(s')\le\lambda\,H(s)\qquad\text{for every state }s,
\end{equation}
then the labelled continuations of $m$ steps of a state $s$ weigh at most $\lambda^mH(s)/\min H$; they include every
labelled simple path whose windows satisfy the lemma.

\begin{lemma}\label{phen:lem-box}
For a state whose points lie in $B$, every successor inside $B$ is a successor in $\mathbb Z^3$ with the same steps
and labels. Hence the rows \eqref{phen:row} of the translation-invariant system on $\mathbb Z^3$ imply the rows of all
states in $B$.
\end{lemma}

\begin{proof}
Every alternative used in Lemma~\ref{phen:lem-rules}, a geodesic between two points of the window or a matching
geodesic, lies in the bounding box of the window's points, hence in $B$. So every window excluded in $\mathbb Z^3$ is
excluded in $B$, and in $B$ a state has no successor that it lacks in $\mathbb Z^3$. Since $H>0$, the rows in $B$
follow.
\end{proof}

So one certificate for the bulk system covers every box; no boundary types occur.

\subsection{The certificate}\label{phen:cert}
The certificate is a positive integer potential for the bulk system with $M=8$: $5{,}263{,}174$ states and
$44{,}599{,}560$ transitions, $p_\ast=2/125$, $X=231/50$, $\lambda=499/500$, potentials at most $2^{32}$. As in Section~\ref{cnt:cert}, every row
\eqref{phen:row} is checked in exact integer arithmetic. The largest ratio of the two sides of \eqref{phen:row} is
$0.997805$ (the Perron root of the system is $0.995809$), and the start sum
$K_0=(\omega_E+\omega_C)^2\sum_s\omega(s)H(s)/\min H$ is at most $1.2827$.

\begin{proof}[Proof of Theorem~\ref{thm:phenom}]
By Lemma~\ref{phen:lem-rules} and the counting above, $\PMW(\mathcal Q_{d,w,T},p)$ is at most the total weight of
the labelled paths from $b_1$ to $b_2$ whose windows satisfy the lemma. As in the proof of Theorem~\ref{thm:planar}, bound the two half-edges of each path, summed
over their labels, by $\omega_E+\omega_C$ each. The interior of the path starts at one of the $w(T+1)$ checks of the
rows $y=0$ and has at least $d-2$ edges. With the certificate, Lemma~\ref{phen:lem-box} gives at $p=p_\ast=2/125$
\[
  \PMW(\mathcal Q_{d,w,T},p)\le w(T+1)K_0\sum_{\ell\ge d-2}\lambda^{\ell-7}\le(T+1)\,w\cdot1.2827\cdot
  \frac{\lambda^{d-9}}{1-\lambda}.
\]
The condition $d\ge9$ makes the interior at least $7$ steps long, so that it begins with a state. For $p<p_\ast$ take $X_p=X\sqrt{p_\ast(1-p)/(p(1-p_\ast))}\ge X$. As in Section~\ref{cnt:proofs}, $\omega_E$ and $\omega_C$ then both scale by
$\rho(p_\ast,p)$; since the rows are linear in the weights and the rules do not depend on $p$, every row holds with
$\lambda\rho(p_\ast,p)$, and $K_0$ does not increase. Finally $\PML\le\PMW$.
\end{proof}

\begin{table}[h]
\centering
\begin{tabular}{lccccc}
\toprule
$M$ (longest window) & 4 & 5 & 6 & 7 & 8\\
\midrule
states & 968 & 8{,}352 & 72{,}294 & 616{,}322 & 5{,}263{,}174\\
$p$ at which the Perron root is $1$ & 0.0150 & 0.0152 & 0.0157 & 0.0159 & 0.0161\\
\bottomrule
\end{tabular}
\caption{Growth of labelled paths in the bulk under the rules of Lemma~\ref{phen:lem-rules} on windows of at most $M$
edges (floating-point Perron roots). The proof uses only the certificate of Section~\ref{phen:cert}.}
\label{phen:tab}
\end{table}

\begin{remark}\label{phen:remarks}
Dennis, Kitaev, Landahl and Preskill~\cite{DKLP02} report $0.0114$ for this noise model; their argument
counts self-avoiding walks on the cubic lattice and uses the numerical value $4.684$ of their connective constant.
Its condition $4\mu^2p(1-p)<1$, which gives the values $0.0373$ and $0.0367$ of the introduction, gives $0.0115$
at $\mu=4.684$ and $0.0112$ at the proven upper bound $\mu\le4.739$~\cite{PT00}.
Numerically the threshold of minimum-weight matching is $0.0293(2)$~\cite{WHP03}. Lemma~\ref{phen:lem-box} uses that
$B$ is a box. We do not treat the rotated or the toric code with measurement errors; there the rules would need the
modifications of Section~\ref{sec:count}.
\end{remark}

\section{The certified threshold}\label{sec:cert}

\subsection{Blocks, windows and the auxiliary decoder}\label{sec:cert-decoder}
Fix a block side $L\ge2$ and a window radius $0\le R<\tfrac32L$, and put $g=\lfloor R/L\rfloor+1$, so that $g=1$ if $R<L$ and $g=2$ if $L\le R<\tfrac32L$. We work on codes made of whole blocks, $\mathcal P_{n_yL+1,\,n_xL}$ with $n_y\ge2g+2$, and with $n_x\ge5$ if $g=1$ and $n_x\ge6$ if $g=2$: the checks are $(x,y)$ with $0\le x<W=n_xL$ and $0\le y<H=n_yL$, the bottom and top sides are rough and the left and right sides smooth. Block $c=(a,b)$, with $0\le a<n_x$ and $0\le b<n_y$, is the set of checks $[aL,aL+L)\times[bL,bL+L)$. An edge between two checks is \emph{owned} by the block of its left or lower endpoint, and a half-edge by the block of its check. Distances between blocks are $\ell_\infty$ distances of their indices, and $N_1(c)$ is the set of blocks at distance at most $1$ from $c$. The \emph{window} $W_c$ is the set of checks at $\ell_\infty$ distance at most $R$ from $c$ (Figure~\ref{fig:blocks}). The \emph{window graph} $G_c$ has every edge with at least one endpoint in $W_c$; an edge with exactly one endpoint in $W_c$ (a \emph{cut edge}) and every half-edge end at a boundary vertex, so nothing outside the window constrains it.

Let $u$ be a fixed table of independent uniform numbers in $[-1,1]$, indexed by a position modulo $L$ and a direction, generated from a seed fixed in the registration. The edge $e$ with left or lower endpoint $(x,y)$ and direction $\delta$ gets $u_e=u_\delta(x\bmod L,\,y\bmod L)$ and the weight $w_e=1+0.02\,u_e\in[0.98,1.02]$; half-edges are indexed in the same way. Since $u_e$ depends on the position only modulo $L$, translates of a window by whole blocks carry identical weights.

\paragraph{Stage 1.} For each block $c$, the first stage computes from the syndrome in $W_c$ alone a correction $X_c$ of $\cD\cap W_c$ on $G_c$ (Section~\ref{sec:cert-marg}) and keeps the edges of $X_c$ owned by $c$. The union of the kept edges is $C_0$. Its \emph{residual} is $\cD'=\cD\oplus\partial C_0$, and block $c$ is \emph{flagged} if $\cD'$ meets it. Stage~1 is the registered program, and it is the only part of the decoder that the experiment measures.

\paragraph{Levels 0 and 1.} Fix integers $a_0,a_1\ge1$. Let $K$ range over the components of the flagged blocks under adjacency at distance at most $a_0$, and let $R_0(K)$ be the set of blocks within distance $\lceil a_0/2\rceil$ of $K$. If $|\cD'\cap K|$ is even, or $R_0(K)$ contains a check of row $0$ or row $H-1$, or $R_0(K)$ is the whole code, then $K$ is \emph{resolved} by a minimum-weight correction $C_K$ of $\cD'\cap K$ that uses only edges inside $R_0(K)$ and half-edges of its checks. Otherwise $K$ is \emph{odd}, and its blocks pass to level~1, which applies the same rule to them with adjacency $a_1$ and regions within distance $\lceil a_1/2\rceil$.

\paragraph{Top.} Let $\Omega$ be the residual $\cD'$ restricted to the blocks of the unresolved level-1 components. $C_{\mathrm{top}}$ is a minimum-weight edge set of the whole code whose odd checks are exactly $\Omega$ (the boundary vertices absorb any parity). The output is $C=C_0\oplus\bigoplus_KC_K\oplus C_{\mathrm{top}}$.

\begin{proposition}\label{prop:cert-valid}
For every syndrome, $C$ is a correction, that is, $\partial C=\cD$.
\end{proposition}

\begin{proof}
Blocks at distance at most $a$ have $\lceil a/2\rceil$-neighbourhoods that share a block, so the region of a component is a connected set of checks. A resolved component has even residual parity or reaches a rough row, so $C_K$ exists. Each flagged block lies in exactly one component at each level until it is resolved or reaches the top, so the odd checks of $\bigoplus_K C_K\oplus C_{\mathrm{top}}$ are exactly $\cD'$, and $\partial C=\partial C_0\oplus\cD'=\cD$.
\end{proof}

The registered program uses $a_0=5$ and $a_1=16$. The analysis below holds for every admissible $a_1$ at once, because the bad events are events of the first stage, which does not depend on $a_1$; the statement of Theorem~\ref{thm:ml} also uses $a_1=16$.

\subsection{The first stage: window marginals}\label{sec:cert-marg}
Stage~1 at block $c$ weights each edge of $G_c$ by the log-odds of its posterior probability given the syndrome in the window, and then matches. It has five steps. Write $\cD_c=\cD\cap W_c$.

\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \emph{Reference chain.} A fixed function of $\cD_c$ gives an edge set $c_0$ of $G_c$ with $\partial c_0=\cD_c$ on $W_c$: each defect is joined by a straight path to the nearest side of the window rectangle along which every check has a cut edge (ties are broken in a fixed order of the sides); if no side has this property, L-shaped paths are used, and in a window without any cut edge the defects are paired in lexicographic order.
\item \emph{Window posterior.} Identify all boundary vertices of $G_c$ with one vertex $o$, and merge the $m$ edges from each check of the window's perimeter to $o$ (cut edges and half-edges; $m\in\{1,2\}$ in the windows that the analysis uses) into one edge that flips with probability $p_m=\tfrac12(1-(1-2p)^m)$. Under independent flips, the posterior law of the error $X$ on this graph given $\cD_c$ is
\[
\Pi(X)\propto\prod_e p_e^{X_e}(1-p_e)^{1-X_e}\qquad\text{over }X\text{ with }\partial X=\cD_c\text{ on }W_c,
\]
with $p_e=p$ for an ordinary edge and $p_e=p_m$ for a merged edge. Let $P_e=\Pi(e\in X)$; for an edge of a merged pair, $P_e=\tfrac12P_b+(1-P_b)\,y^2/(1+y^2)$ with $y=p/(1-p)$ and $P_b$ the marginal of the merged edge.
\item \emph{Weights.} Each edge of $G_c$ gets
\begin{equation}\label{eq:cert-weights}
w'_e=\min\Bigl(30,\max\Bigl(-30,\ \ln\frac{1-P_e}{P_e}\Bigr)\Bigr)+10^{-3}\,u_e .
\end{equation}
\item \emph{Matching.} $X_c$ is a minimum-weight correction of $\cD_c$ on $G_c$ for the weights $w'$. Negative weights are allowed and handled by the standard reduction. It is computed by the sparse-blossom implementation of minimum-weight perfect matching~\cite{Hig22,HG25} (based on~\cite{Edm65}), at a version fixed in the registration, on a canonical ordering of the checks and edges of the window; the term $10^{-3}u_e$ separates ties, and the remaining tie behaviour is part of the fixed program.
\item \emph{Commit.} The edges of $X_c$ owned by $c$ are kept.
\end{enumerate}
The construction is designed for (V6) and (Hcov). The reference chain, the weights and the matching are computed from $\cD_c$ alone, so the output on $c$ should depend on the error only through the syndrome in $W_c$; the canonical choice of $c_0$ is what makes this hold bit for bit, since the posterior itself does not depend on $c_0$ but its floating-point evaluation does. The computation depends on the window only through its shape and the periodic weights $u_e$, which is what (Hcov) needs.

\paragraph{The marginals as an Ising model on the dual.} Write $X=c_0\oplus Z$. The set $Z$ ranges over the edge sets with even degree at every check of $W_c$, that is, over the cycles of the planar graph $G_c^{\circ}$ obtained above, and $\Pi(Z)\propto\prod_{e\in Z}y_e$ with $y_e=p_e/(1-p_e)$ for $e\notin c_0$ and $y_e=(1-p_e)/p_e$ for $e\in c_0$. In the plane, the cycles of $G_c^{\circ}$ are exactly the domain walls of the configurations $\pm\sigma$ of spins on its faces. Hence $\Pi$ is the law of the domain walls of the Ising model on the dual graph of $G_c^{\circ}$ with couplings $K_e=-\tfrac12\ln y_e$, that is, with
\[
t_e=\tanh K_e=\pm(1-2p_e),
\]
with the minus sign on the edges of $c_0$: a random-bond Ising model on the Nishimori line~\cite{Nis81}, with bond signs given by $c_0$. By the Kac--Ward formula~\cite{KW52} (equivalently, the Pfaffian method of~\cite{Kas61,Fis61}), its partition function is a constant times $S=\det(I-\Lambda)^{1/2}$, where $\Lambda$ acts on the directed edges of the dual graph, $\Lambda_{\vec e,\vec e'}=t_{e'}\,e^{i\theta(\vec e,\vec e')/2}$ when $\vec e'$ continues $\vec e$ without backtracking, $\theta$ being the turning angle, and $\Lambda_{\vec e,\vec e'}=0$ otherwise. Differentiating,
\begin{equation}\label{eq:cert-kw}
\langle\sigma\sigma'\rangle_e=t_e+(1-t_e^2)\,\frac{\partial\ln S}{\partial t_e},\qquad
\frac{\partial\ln S}{\partial t_e}=-\tfrac12\operatorname{tr}\Bigl((I-\Lambda)^{-1}\frac{\partial\Lambda}{\partial t_e}\Bigr),
\end{equation}
where $\sigma,\sigma'$ are the spins on the two faces at $e$. Then $\Pi(e\in Z)=\tfrac12(1-\langle\sigma\sigma'\rangle_e)$, and $P_e=\Pi(e\in Z)$ for $e\notin c_0$, $P_e=1-\Pi(e\in Z)$ for $e\in c_0$. The marginals therefore need exactly the entries of $(I-\Lambda)^{-1}$ at the nonzero positions of $\Lambda$.

\paragraph{Computation.} A diagonal unitary similarity, which multiplies the row and the column of each directed edge by a phase determined by its direction, makes $\Lambda$ real with entries $\pm t_{e'}$; it leaves $S$ and the right side of \eqref{eq:cert-kw} unchanged, so all arithmetic is real, in double precision. Multiplying the real matrix $I-\Lambda$ by a diagonal matrix of fixed signs and the permutation that reverses each directed edge on one side, and by the diagonal matrix of the couplings $t_e$ on the other, gives a real skew-symmetric matrix of the form of Kasteleyn~\cite{Kas61}, with the same sparsity up to that permutation, from whose inverse the needed entries of $(I-\Lambda)^{-1}$ follow. This matrix is sparse, with the adjacency of the faces of the window. We order its unknowns by nested dissection~\cite{Geo73}, splitting the rectangle of faces recursively along a line of edges in the middle of its longer side down to pieces of at most $16$ faces, factor it by a multifrontal elimination with dense frontal matrices, of which skew symmetry lets us compute only one triangle, and obtain the needed entries of the inverse by the backward recursion of selected inversion~\cite{LLYCE09,LYMLYE11}. For a window with $N$ edges this takes $O(N^{3/2})$ operations and $O(N\log N)$ memory. The program of the certificate at $p=0.105$ computes some of the products of the selected inversion on their upper triangles only, which changes the order of the floating-point operations, and so the rounding, but no other step (Section~\ref{sec:cert-exp}).

In double precision the computed marginals carry rounding errors, which can be large in some windows. As a diagnostic not used by the analysis, the program records for each window the largest residual $|((I-\Lambda)X)_{\vec e\vec e}-1|$ over the directed edges $\vec e$, where $X$ holds the computed entries of the inverse. Over the windows of the counted samples of the certificate at $p=0.105$ (Section~\ref{sec:cert-exp}), $1.80\times10^{6}$ when a window is counted once for each type that uses it, this residual had median $2.8\times10^{-7}$ and $99$th percentile $2.2\times10^{-4}$, but it exceeded $10^{-4}$ in $1.65\%$ of the windows and reached $47$. In windows with a large residual, the computed marginals can be far from the true ones. Inaccurate marginals affect neither the validity of the decoder, since Proposition~\ref{prop:cert-valid} holds for every first stage, nor the bound of Theorem~\ref{thm:cert}, which does not use that the marginals are accurate or that the matching is optimal. The accuracy of the marginals affects only how often blocks are bad, and the experiment measures that frequency for the program as implemented.

\subsection{Block events and the deterministic analysis}\label{sec:cert-lemma}
Let $F=E\oplus C_0$; its odd checks are $\cD'$.

\begin{definition}\label{def:cert-bad}
Block $c$ is \emph{bad} if it is flagged, or if some path of $F$ inside $N_1(c)$ joins a check of $c$ to a check at $\ell_\infty$ distance at least $L$ from $c$ (the block is \emph{long}).
\end{definition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.27]
\fill[black!12] (7.5,7.5) rectangle (11.5,11.5);
\fill[black!12] (15.5,15.5) rectangle (19.5,19.5);
\foreach \x in {0,...,19} \foreach \y in {0,...,19} \fill[black!45] (\x,\y) circle (0.09);
\foreach \i in {0,...,5} {
  \draw[black!40] (-0.5,4*\i-0.5) -- (19.5,4*\i-0.5);
  \draw[black!40] (4*\i-0.5,-0.5) -- (4*\i-0.5,19.5);
}
\draw[very thick] (3.5,3.5) rectangle (15.5,15.5);
\draw[thick,dashed] (2.5,2.5) rectangle (16.5,16.5);
\draw[very thick,red!70!black] (9,9) -- (15,9) -- (15,10) -- (9,10) -- cycle;
\draw[very thick,red!70!black] (17,18) -- (18,18);
\fill[red!70!black] (17,18) circle (0.32);
\fill[red!70!black] (18,18) circle (0.32);
\node[fill=white,inner sep=1pt] at (8.6,10.5) {$c$};
\node[fill=white,inner sep=1pt,anchor=south west] at (2.6,16.6) {$W_c$};
\node[fill=white,inner sep=1pt,anchor=north west] at (3.6,15.4) {$N_1(c)$};
\draw[<->] (11,6.6) -- (16,6.6);
\node[fill=white,inner sep=1pt] at (13.5,5.9) {$R$};
\draw[<->] (-0.5,-1.1) -- (3.5,-1.1);
\node[anchor=north] at (1.5,-1.2) {$L$};
\end{tikzpicture}
\caption{The auxiliary decoder of Section~\ref{sec:cert-decoder} on a part of a code far from its sides, with block side $L=4$ and window radius $R=5$, given by the formula $R=\tfrac32L-1$ of the registered program of Section~\ref{sec:cert-exp}; dots are checks and thin lines bound the blocks. The window $W_c$ of block $c$ (dashed) consists of the checks within $\ell_\infty$ distance $R$ of $c$; it reaches beyond $N_1(c)$ (thick), the nine blocks at block distance at most~$1$ from $c$. Stage~1 computes a correction for each block from the syndrome in its window and keeps the edges that the block owns; the kept edges form $C_0$. A block is bad if the residual syndrome has a check in it (flagged; filled dots) or if a path of $F=E\oplus C_0$ (red edges) inside $N_1(c)$ joins it to a check at $\ell_\infty$ distance at least $L$ (long; the loop through $c$ reaches distance $L$ from $c$ and makes $c$ long, but it stays within distance $3<L$ of the block to the right of $c$, which is good). Bad blocks are shaded.}
\label{fig:blocks}
\end{figure}

By (V6), whether $c$ is bad depends only on the error on the edges with an endpoint in the union of the windows of $N_1(c)$, and these edges lie within $\ell_\infty$ distance $L+R$ of $c$. For two blocks at distance $n$ these edge sets are disjoint when $(n-3)L>2R$. With
\[
D=4+\lfloor 2R/L\rfloor ,
\]
the bad events of any set of blocks with pairwise distances at least $D$ are therefore independent; $D=5$ for $R=L-1$, and $D=6$ for $L\le R<\tfrac32L$.

\paragraph{Types.} Since $R<gL$, the window of a block in column $a$ meets only the columns $a-g,\dots,a+g$, and it is clipped by the left smooth side exactly when $a<g$, since its left cut edges exist if and only if $aL-R-1\ge0$; the same holds on the right. In block rows $g+1,\dots,n_y-g-2$, a block in one of the columns $g+1,\dots,n_x-g-2$ is of type \emph{bulk}: neither its window nor those of its neighbours are clipped. The blocks of columns $0,\dots,g$ are of the types $L0,\dots,Lg$, and those of columns $n_x-1,\dots,n_x-g-1$ of the types $R0,\dots,Rg$; in each of them the window of the block or of a neighbour in its row is clipped by a smooth side. There are thus $2g+3$ types: five for $R<L$ and seven for $L\le R<\tfrac32L$. The bounds on $n_x$ ensure that no block has neighbours whose windows reach both smooth sides. By (Hcov), all blocks of one type are bad with the same probability, that of the reference block of the type (Section~\ref{sec:cert-exp}). The rough rows $0,\dots,g$ and $n_y-g-1,\dots,n_y-1$ are never sampled: the analysis declares their blocks bad.

\paragraph{Hypothesis $(\mathrm H_\varepsilon)$.} For every set $S$ of blocks in rows $g+1,\dots,n_y-g-2$ with pairwise distances at least $D$, $\Pr(\text{all blocks of }S\text{ are bad})\le\varepsilon^{|S|}$. Under (V6) and (Hcov) this holds with $\varepsilon=\max_t\varepsilon_t$.

\paragraph{Hypothesis $(\mathrm H_{\varepsilon,\kappa_e})$.} For a fixed $\kappa_e\ge1$, put $\varepsilon(c)=\varepsilon$ for a block $c$ in one of the columns $g+1,\dots,n_x-g-2$ and $\varepsilon(c)=\kappa_e\varepsilon$ for a block in one of the columns $0,\dots,g$ and $n_x-g-1,\dots,n_x-1$. For every set $S$ of blocks in rows $g+1,\dots,n_y-g-2$ with pairwise distances at least $D$, $\Pr(\text{all blocks of }S\text{ are bad})\le\prod_{c\in S}\varepsilon(c)$. Under (V6) and (Hcov) this holds when $\varepsilon_{\mathrm{bulk}}\le\varepsilon$ and $\varepsilon_t\le\kappa_e\varepsilon$ for every edge type $t$. With $\kappa_e=1$ it is $(\mathrm H_\varepsilon)$.

\begin{theorem}[failure bound of the auxiliary decoder]\label{thm:cert}
Let $L\ge2$, $0\le R<\tfrac32L$, $D=4+\lfloor 2R/L\rfloor$, $a_0\ge D-1$ and $a_1\ge\max(a_0,2D-2)$ with $a_1$ even, and put $H_0=2a_1+D+2$. Let stage~1 be any program whose output on each block depends only on the syndrome in the block's window, and let the later stages be as in Section~\ref{sec:cert-decoder}, with weights in $[0.98,1.02]$. Assume $(\mathrm H_\varepsilon)$ with $\varepsilon$ below the convergence limits of the two series of Theorem~\ref{s1:thm:main}. Then there are explicit constants $C_1,s_1,C_2,s_2>0$, which depend only on $\varepsilon$, $D$, $a_0$, $a_1$, the weight ratio $\kappa=1.05$ and $L$, and do not increase with $L$, such that for all $n_x$ as in Section~\ref{sec:cert-decoder} and all $n_y>H_0$
\[
\Pr\bigl(\text{the decoder fails on }\mathcal P_{n_yL+1,\,n_xL}\bigr)\le C_1\,n_x\,e^{-s_1(n_y-H_0)}+C_2\,n_x\,e^{-s_2(n_y-H_0)} .
\]
\end{theorem}

The certificates use $(\mathrm H_{\varepsilon,\kappa_e})$, since their edge levels lie above the convergence limits of Theorem~\ref{s1:thm:main} for a single level. With $(\mathrm H_{\varepsilon,\kappa_e})$ in place of $(\mathrm H_\varepsilon)$, the bound of Theorem~\ref{thm:cert} holds with constants that also depend on $\kappa_e$. Appendix~\ref{s1:sec:typed} describes how the proof changes and gives the constants; the complete proof of this case is the Lean development (Section~\ref{sec:lean-ml}). In the instance with $(\varepsilon,\kappa_e,a_0,a_1)=(3.62\times10^{-4},4.8,5,16)$ and $L\le R<\tfrac32L$, so that $g=2$, $D=6$ and $H_0=40$, Lean proves the bound for every $L\ge2$, $n_x\ge6$ and $n_y\ge41$ with
\[
C_1=59,\quad s_1=0.10,\quad C_2=1.34\times10^{5},\quad s_2=0.015,
\]
the constants of \eqref{eq:ml}; the proof is carried out at $\kappa_e=869/181\ge4.8$, which covers $\kappa_e=4.8$ (Section~\ref{sec:lean-ml}). In the instance $(3.29\times10^{-4},3,5,16)$ it proves the bound with $C_1=40$, $s_1=0.10$, $C_2=4.09\times10^{4}$ and $s_2=0.015$, the constants of \eqref{eq:ml104}.

The proof is given in full in Appendix~\ref{app:proof}; its idea is as follows. Call the components of the bad blocks under adjacency at distance at most $a_0$ the \emph{clusters}. A path of $F$ that starts in a good block $c$ ends before it reaches distance $L$ from $c$, since otherwise $c$ would be long. Hence every component of $F$ meets at most one cluster, and the residual defects, which lie in flagged blocks, lie in clusters. Group the clusters into \emph{families} linked by level-1 components. If the decoder fails, then either the part of $E\oplus C$ attached to a single family has odd parity at both boundary vertices, or the top stage joins a chain of families from one rough side to the other. Parity inside interior clusters forces witnesses, flagged blocks far apart within a cluster or a family, and keeps consecutive families of a chain more than $a_1$ apart; an exchange argument bounds the total weight of the top-stage paths of a chain by the distances between the entry and exit defects within its families, since otherwise re-pairing would lower the weight of the top stage. Among the bad blocks of a cluster, a greedy selection keeps blocks at mutual distance at least $D$, which by $(\mathrm H_\varepsilon)$ are all bad with probability at most $\varepsilon$ to the number of blocks. Counting the two alternatives with exponential tilts then gives two geometric series, and hence the two terms of the bound.

\subsection{The certificates at \texorpdfstring{$p=0.104$ and $p=0.105$}{p = 0.104 and p = 0.105}}\label{sec:cert-exp}
In the code of $7\times7$ blocks, $\mathcal P_{7L+1,\,7L}$, the blocks $(a,3)$ with $a=0,\dots,6$ are the \emph{reference blocks} of the types $L0$, $L1$, $L2$, bulk, $R2$, $R1$, $R0$, and $\varepsilon_t$ is the probability that the reference block of type $t$ is bad at the value of $p$ of the certificate. A sample of type $t$ draws independent flips on a \emph{patch}, which consists of the checks within $\ell_\infty$ distance $R+1$ of $N_1(c)$ and all edges between them; for the types other than bulk the patch is clipped at the smooth side. The sample then runs stage~1 on the windows of the blocks of $N_1(c)$, nine of them, or six for the types $L0$ and $R0$, and evaluates Definition~\ref{def:cert-bad}. Every edge that the bad event depends on lies in the patch, so a sample is bad with probability $\varepsilon_t$; this identification is part of (Bin). The certificate at $p=0.104$ draws its samples in this way, one type at a time. The certificate at $p=0.105$ draws \emph{frames}, each of which serves several types. The frames are cut from a code ten blocks wide, in which the types $L0$, $L1$, $L2$ lie in columns $0$, $1$, $2$ and the types $R2$, $R1$, $R0$ in columns $7$, $8$, $9$. A frame at the left smooth side is the union of the patches of the types $L0$, $L1$ and $L2$ and of the bulk block in column~$3$; stage~1 runs once on the windows of all these blocks, and the bad event of each of them is evaluated as in its own patch. A frame at the right smooth side does the same for $R0$, $R1$, $R2$ and the bulk block in column~$6$, and a bulk frame is a single bulk patch. A frame gives one sample of each type that it serves, and it decodes only the windows of the types that are still open. By (V6) and (Hcov), the bad event of each type in a frame is the event of that type's own patch, with the same flips, translated by whole blocks for the bulk blocks of the side frames; the checks of the joint program described below found these events equal to those of single-type samples. Each type keeps its own counts, looks and decisions.

Both experiments are sequential, as described for $p=0.105$ in Section~\ref{sec:conf}, and Table~\ref{tab:cert-design} gives their designs. For each type, with $n$ the size chosen by the design rule below, the looks are at $n_3=160\lceil1.25\,n/160\rceil$, $n_1=n_3/2$ and $n_2=3n_3/4$ samples, and $c_j$ is the largest count whose exact one-sided Clopper--Pearson upper bound at level $10^{-9}/3$, from $n_j$ samples, is at most the level of the type. Samples are drawn in chunks of $40$. The seeds of a chunk are derived from the type (at $p=0.105$, from the kind of frame), from the index of the chunk and from a base drawn from operating-system entropy before the registration. A rule required the base to be drawn again until the resulting seeds were disjoint from every seed used before; one draw sufficed for each certificate, and an audit confirmed the disjointness. A look counts the bad samples among the first $n_j$ samples of the type. A type is accepted at the first look $j$ with at most $c_j$ bad samples, and acceptance is decided only when all $n_j$ samples are complete, so the order in which samples finish cannot affect it; no sample of an accepted type beyond its accepting look is counted. A type fails as soon as more than $c_3$ of its samples are known to be bad, since then no look can accept it, and one failed type ends the experiment without acceptance. At $p=0.104$ every decision waited for complete sets of samples, and a failure would have been read from complete chunks forming an initial segment of the registered counting order. At $p=0.105$ a decision to continue at a look, or the failure of a type, could be posted from the completed samples alone, as described below. A sample whose decoding stalls counts as bad, and a chunk that fails for another reason is run again with the same seeds.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.38\textwidth}ll@{}}
\toprule
 & $p=0.104$ & $p=0.105$ \\
\midrule
block side $L$ and window radius $R$ & $472$ and $707$ & $650$ and $974$ \\
level of the bulk type & $3.29\times10^{-4}$ & $3.62\times10^{-4}$ \\
level of each edge type & $9.87\times10^{-4}$, factor $3$ & $1.7376\times10^{-3}$, factor $4.8$ \\
looks $n_1$, $n_2$, $n_3$, bulk type & $125{,}040$, $187{,}560$, $250{,}080$ & $75{,}040$, $112{,}560$, $150{,}080$ \\
thresholds $c_1$, $c_2$, $c_3$, bulk type & $7$, $19$, $32$ & $1$, $7$, $15$ \\
looks $n_1$, $n_2$, $n_3$, each edge type & $37{,}520$, $56{,}280$, $75{,}040$ & $12{,}560$, $18{,}840$, $25{,}120$ \\
thresholds $c_1$, $c_2$, $c_3$, each edge type & $5$, $15$, $27$ & $0$, $4$, $9$ \\
sum of the three tails, bulk and edge types & $4.78\times10^{-10}$, $4.58\times10^{-10}$ & $4.14\times10^{-10}$, $8.62\times10^{-10}$ \\
least distance of a bound at $c_j$ below its level & $2.68\times10^{-6}$ & $1.57\times10^{-6}$ \\
change of each $\varepsilon_t$ by rounding, less than & $1.5\times10^{-9}$ & $3.1\times10^{-9}$ \\
estimated probability of failing & $0.056$ & $0.0599$ \\
registration frozen & 9 November 2026 & 29 November 2026 \\
\bottomrule
\end{tabular}
\caption{The designs of the two certificates. The sum of the three tails is $\sum_j\Pr(\mathrm{Bin}(n_j,\varepsilon^\ast)\le c_j)$ at the level $\varepsilon^\ast$ of the type; each sum is at most $10^{-9}$. The Clopper--Pearson bounds are at level $10^{-9}/3$. The estimated probability of failing is that of the design rule, from the calibration runs.}
\label{tab:cert-design}
\end{table}

\paragraph{Design at $p=0.104$.} The levels are those of a Lean theorem that existed before the calibration runs: $3.29\times10^{-4}$ for the bulk type, the level of the certificate at $p=0.103$, and three times that for the edge types, at which Lean proves the bound \eqref{eq:ml104} below for every block side $L\ge2$ with $D=6$. Two calibration runs at $p=0.104$ with $R=\tfrac32L-1$, whose seeds are disjoint from those of the experiment, preceded the registration: a pilot at $L=384$, with $80{,}000$ bulk samples and $10{,}000$ samples of each edge type, and a second run with $1.2\times10^{5}$ bulk samples at each of $L=448$ and $480$. They had $7$, $9$ and $3$ flagged bulk samples at $L=384$, $448$ and $480$. A rule, frozen in two steps before the pilot's registration (Section~R.1 gives the time stamps), fits the rate of flagged bulk blocks as a function of $L$, treats long blocks as a separate class, and takes the rate of each edge type as the bulk rate times a factor, taken at the upper end of the factor's $90\%$ posterior interval. Among block sides from $440$ to $520$ in steps of $8$, sizes $n$ of $2\times10^{5}$, $2.5\times10^{5}$ and $3\times10^{5}$ for the bulk type and sizes from $2\times10^{4}$ to $8\times10^{4}$ for the edge types, it selects the design of least cost in the worst case among those whose probability of failing the acceptance rule, estimated under each model of the flag rate that passes its goodness-of-fit test, is at most $0.07$. It selected $L=472$, with $n=2\times10^{5}$ for the bulk type and $n=6\times10^{4}$ for each edge type.

\paragraph{Design at $p=0.105$.} The levels were fixed by a rule whose checksum list was submitted for a time stamp at 09:32 UTC on 26 November 2026 and is first attested in Bitcoin block $977669$, with block time 10:42:05 UTC, before the calibration run was launched at 12:23 UTC. The rule named two sets of levels and a trigger that does not depend on any data: the bulk level $3.62\times10^{-4}$ with edge levels $4.8$ times larger if an audit confirmed the Lean proof of the bound at these levels before a deadline set in the rule, and the bulk level $3.54\times10^{-4}$ with the factor $4.5$ otherwise. The audit came before the deadline, so the first set applies. The calibration run, at $p=0.105$ with $L=594$ and $R=890$, had $1.2\times10^{5}$ bulk samples and $10^{4}$ samples of each edge type; $12$ bulk samples were bad, and $0$, $1$, $1$, $1$, $2$ and $1$ samples of the types $L0$, $L1$, $L2$, $R0$, $R1$ and $R2$. The rule's model puts a Jeffreys prior on the bulk rate at $L=594$ and a prior on the slope of its change with $L$. It takes the rate of each edge type as a ratio to the bulk rate and assumes each ratio to be the same as in the certificate at $p=0.104$, at $L=472$; the edge counts of that certificate enter the estimate of the ratios. Among block sides from $578$ to $754$ in steps of $8$, sizes from $1.2\times10^{5}$ to $4\times10^{5}$ for the bulk type and one size from $10^{4}$ to $1.2\times10^{5}$ for all edge types, it selects the design of least cost in the worst case among those whose estimated probability of failing is at most $0.07$ and whose last thresholds $c_3$ are at least $2$ for every type. It selected $L=650$, with $n=1.2\times10^{5}$ for the bulk type and $n=2\times10^{4}$ for each edge type. The calibration run used the program without the change to the selected inversion described in Section~\ref{sec:cert-marg}; its samples served only the design, and none of them is counted. For both certificates, the choices of the design affect only the cost of the experiment and its chance of failing, not its validity, since every counted sample was drawn after the registration, with fresh seeds.

\paragraph{Registrations.} Each registration was frozen before the first sample was drawn under it. The list of checksums of its files, and those of the run's programs and of the package with which the run was launched, were submitted for time stamps to the calendars of OpenTimestamps. For each list we give the submission time, that is, the time at which the proof file was written, and then the first Bitcoin block that attests the list, with its block time. At $p=0.104$: the programs at 08:03 UTC on 9 November 2026, block $975152$, block time 09:00:20 UTC; the registration and the launch package at 09:46 and 09:52 UTC, block $975162$, block time 10:36:51 UTC. The launch was at 09:54:58 UTC, so for this certificate the Bitcoin attestations show only that the registration's and the launch package's lists existed by 10:36:51 UTC (the programs' list by 09:00:20 UTC, before the launch). The claim that the registration was fixed before the first sample was drawn rests on the run's own records, which readers cannot verify independently: the calendar submission times, and a check made by the gate that released the launch, namely that the time-stamp proof of the registration's list commits to a digest equal to the list's SHA-256. At $p=0.105$: the programs at 22:54 UTC on 28 November 2026, block $977995$, block time 23:03:23 UTC; the registration and the launch package at 02:58 and 03:05 UTC on 29 November, block $978013$, block time 03:11:53 UTC, before the launch at 03:17:41 UTC. All fifteen lists stamped for the two certificates and for their pilot and calibration runs, including those above, are withheld from the deposit. The reason is that each names files by absolute path or holds the checksums of files as originally written, before the normalization described in Code and data, so the attested digests cannot be recomputed from the released files. The deposit contains the time-stamp proofs, each with an upgraded copy, and the deposit's README names every withheld list, with the digest attested by the list's proof and the first block that attests it. Each registration fixes the program, with $a_0=5$ and $a_1=16$; the levels, sizes, looks and thresholds of Table~\ref{tab:cert-design}; the seeds; the order in which the samples of each type are counted; the rules for stopping; the analysis program and its command; the replays after the analysis; and the checks that had to pass before the launch, each with its pass rule. A failed experiment ends its registration, and a new attempt would be a new registration with fresh seeds; at $p=0.105$ a run that is halted and abandoned also counts as a failed attempt. At $p=0.105$ the samples of each edge type are counted in the order of the chunks of its side. The bulk samples come from all three kinds of frames and are counted in the order in which their frames were dealt to the machines. This order is written, frame by frame, to a ledger that is never rewritten, and the analysis rebuilds it from there. The kind of each frame and the types it serves are fixed when it is dealt, from decisions already taken on samples counted before it, and a side frame carries a bulk block only while the bulk samples dealt stay within the bulk type's pending look, so the order inside a batch of frames dealt together cannot change any decision. Each bulk block is a fresh draw from its own seed with the law of the bulk type. By a stopping-time argument, the bulk indicators, taken in the ledger order, are therefore independent and each equal to $1$ with probability $\varepsilon_{\mathrm{bulk}}$; this is (Bin) for the bulk type. To save machine time, a decision to continue at a look was posted before the look was complete, as soon as the count among the completed samples of the look exceeded the look's threshold, since the remaining samples cannot lower that count. A failure would have been posted the same way; none occurred. Acceptance needed all samples of the look. The analysis recomputes every look from complete sets of samples and checks the decisions taken during the run.

\paragraph{Programs.} The program of the certificate at $p=0.104$ computes the same quantities as the program of the certificate at $p=0.103$, which is described in the previous version of this paper and in turn gives the same outputs as the program of the certificate at $p=0.102$. The program at $p=0.104$ computes them at its own values of $p$, $L$ and $R$, in an implementation reorganized to use less memory and time without changing its output. Before the registration, at the registered geometry, the $21$ samples of V1 below gave the same outputs with this implementation as with the program of the certificate at $p=0.102$, and the same outputs with three threads as with one. The program and the run of the certificate at $p=0.105$ differ from those of the certificate at $p=0.104$ in three ways. First, the change to the selected inversion of Section~\ref{sec:cert-marg} changes the rounding of the marginals. On $700$ stored samples of the certificate at $p=0.102$, recomputed with it, no stage-1 output and no block event changed, while the residual of Section~\ref{sec:cert-marg} changed in every sample. On $150$ windows selected because their outputs depend on the rounding, the outputs of the changed program agreed with those of a computation in double-double arithmetic in all $150$, and the stored outputs agreed with it in $148$. Second, a joint program decodes the frames described above. On $2{,}320$ frames at $(L,R)=(16,23)$ and $(24,35)$ and $106$ frames at the registered geometry, with various subsets of open types, the record of each type was identical to that of the single-type program on the same flips. Third, the run used machines of a single type with a single platform record, and each passed a canary test with frozen reference outputs before its first chunk. Before the registration, at the registered geometry, the $21$ samples of V1 gave identical outputs on two such machines, the same as those of the program without the change to the selected inversion, and identical outputs with three threads and with one.

Six validations test each registered program. Each uses its own random inputs, and none reads a certificate sample. V6 compares the stage-1 outputs, matching weights and flags of all nine windows for errors with the same syndrome: $E$; $E\oplus S$, for plaquette boundaries $S$ inside the windows; $E\oplus S\oplus\Gamma$, for a relative cycle $\Gamma$ across them; and the canonical chain of the syndrome. It tests (V6) directly. V2 compares stage-1 outputs, in block coordinates, for errors that are periodic with period $L$. V4 compares the block events of the sampler with the full decoder on planar codes of $8\times8$ blocks, for all seven types. V2 and V4 test (Hcov) and the identification of samples with reference blocks. V1 (two runs of the program on the same samples), V3 (an independent implementation of the marginals and the matching) and V5 (exact transfer-matrix marginals) test the implementation. For both certificates, all six passed on the registered program before the registration was frozen: V1, V2 and V6 at $(L,R)=(8,11)$, $(16,23)$ and $(24,35)$, V3 and V4 at $(24,35)$, and V5 on small windows; at $p=0.105$ V2 to V6 also passed on frames at the smooth sides. V1 and V6 also passed at the registered geometry before the registration, and so did the gates of the run's driver: the equivalence of its records with those of a reference driver and the resumption of an interrupted chunk. The stall gate, which decides which matching implementation may be used, also passed before the registration, on an instance known to be slow: it ran on one of the run's machines, at $p=0.102$ and $(24,35)$, not at the registered geometry. No validation and no gate had a mismatch. At $p=0.104$, the test of the look program was rerun with one test case corrected, and V3 and V4 were rerun on another machine after the scheduler of the first had refused the job. At $p=0.105$, three checks took more than one attempt, for reasons outside the program under test: one job of the first run of the validations was stopped by its own computing-time limit; the first attempt of V4 did not finish, because the matching library did not return on one instance of the reference decoder's later stages, and the rerun used an exact minimum-weight solver for that step of the reference; and the identity check of the joint program at the registered geometry took four attempts, the first three stopped by limits on memory and computing time and the last completing the jobs left unfinished by the third. Sections~R.1 and~R.2 of the records supplement list every attempt.

\paragraph{The run at $p=0.104$.} The run took place on 9 and 10 November 2026, on $20$ machines with $64$ samples in progress on each, and used $489$ machine-hours, $6.77\times10^{4}$ core-hours. An automated step took each look as soon as its samples were complete. The six edge types were accepted at the first look; the bulk type, with $11$ bad samples among its first $125{,}040$, continued and was accepted at the second look, with $14$ bad samples among $187{,}560$ (Table~\ref{tab:cert-counts}). No sample stalled. The program that controlled the run was replaced once, after the first acceptance, because a fault in its progress report paired the accepted types wrongly; a check before the replacement found no wrong action, and the look program and its decisions were not affected. Each of the $26$ bad samples among the counted ones, and one further sample of each type, was decoded again from its seed on a machine that had produced none of them, with records identical apart from the time and memory fields. So the experiment accepted. Together with the Lean theorem at the levels of this certificate (Section~\ref{sec:lean-ml}), this gives the following, with confidence $1-10^{-9}$ under (V6), (Hcov) and (Bin) for the program of this certificate: for every $p\in[0,0.104]$, every $w\ge1$ and every $d\ge41\cdot472+1=19{,}353$, with $n_x=\max(6,\lceil w/472\rceil)$ and $n_y=\lfloor(d-1)/472\rfloor$,
\begin{equation}\label{eq:ml104}
\PML(\mathcal P_{d,w},p)\le 40\,n_x\,e^{-0.1\,(n_y-40)}+4.09\times10^{4}\,n_x\,e^{-0.015\,(n_y-40)} .
\end{equation}
For $p\le0.104$ this is smaller than \eqref{eq:ml}: for $n_x=n_y=n$ it is below $0.1$ from $n=1384$ and below $10^{-3}$ from $n=1705$, that is, from distance $653{,}249$ and $804{,}761$. As in Remark~\ref{rem:sharper}, the observed counts give $\hat\varepsilon_b=3.1042\times10^{-4}$ for the edge factor $3$, with confidence $1-10^{-9}$; at this level the evaluation gives the constants $37$ and $1.98\times10^{4}$ in place of $40$ and $4.09\times10^{4}$, and the bound is below $0.1$ from $n=1333$ and below $10^{-3}$ from $n=1655$. This confidence statement is argued here and this evaluation is numerical; neither is in Lean.

\paragraph{The run at $p=0.105$.} The run was launched on 29 November 2026 at 03:17:41 UTC on $19$ machines. Each machine was limited to $37$ frames at a time, but its memory cap of $2{,}600$\,GiB was stricter, allowing at most $23$ to $31$ frames, depending on their kind. All types were accepted on 1 December, $51.6$ hours after the launch. The run decoded $125{,}120$ frames in $3{,}128$ of its $5{,}008$ registered chunks and used $984$ machine-hours, $7.10\times10^{4}$ core-hours; the calibration run had used $874$ machine-hours, and the checks on the machines before the registration $25$ machine-hours. An automated step took each look and posted its decision with its count. The types $R1$ and $R2$ were accepted at the first look, with no bad sample among $12{,}560$. The bulk type and the types $L0$, $L1$, $L2$ and $R0$ continued at the first look and were accepted at the second (Table~\ref{tab:cert-counts}). No sample stalled and no chunk was run again; after all types had been accepted, one machine was restarted once, for the final pull of its results. Two operational events changed no record and no decision. The run's control loop was once stopped by its own computing-time limit after the main steps of a cycle but before that cycle's closing checks, which the next cycle ran; it was restarted from a new version of its script that differs only in that limit. Near the end, the queues of twelve idle machines were closed; the remaining chunks were already running on other machines. The $11$ counted bad samples lie in $10$ frames; these frames and one frame of each kind were decoded again from their seeds, through the replay entry of the joint program, on a machine that had produced none of them, and all $13$ records were identical apart from the time and memory fields. So the experiment accepted, and by Sections~\ref{sec:conf} and~\ref{sec:reduction} this gives Theorem~\ref{thm:ml}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcrrrc@{\qquad}crrrc@{}}
\toprule
 & \multicolumn{5}{c}{$p=0.104$, $L=472$, $R=707$} & \multicolumn{5}{c}{$p=0.105$, $L=650$, $R=974$} \\
\cmidrule(r){2-6}\cmidrule(l){7-11}
type & look & $n$ & $k_t$ & $c_j$ & bound & look & $n$ & $k_t$ & $c_j$ & bound \\
\midrule
$L0$ & $1$ & $37520$ & $2$ & $5$ & $7.422\times10^{-4}$ & $2$ & $18840$ & $2$ & $4$ & $1.4775\times10^{-3}$ \\
$L1$ & $1$ & $37520$ & $2$ & $5$ & $7.422\times10^{-4}$ & $2$ & $18840$ & $1$ & $4$ & $1.3306\times10^{-3}$ \\
$L2$ & $1$ & $37520$ & $5$ & $5$ & $9.313\times10^{-4}$ & $2$ & $18840$ & $2$ & $4$ & $1.4775\times10^{-3}$ \\
bulk & $2$ & $187560$ & $14$ & $19$ & $2.791\times10^{-4}$ & $2$ & $112560$ & $4$ & $7$ & $2.9067\times10^{-4}$ \\
$R2$ & $1$ & $37520$ & $0$ & $5$ & $5.815\times10^{-4}$ & $1$ & $12560$ & $0$ & $0$ & $1.7360\times10^{-3}$ \\
$R1$ & $1$ & $37520$ & $1$ & $5$ & $6.684\times10^{-4}$ & $1$ & $12560$ & $0$ & $0$ & $1.7360\times10^{-3}$ \\
$R0$ & $1$ & $37520$ & $2$ & $5$ & $7.422\times10^{-4}$ & $2$ & $18840$ & $2$ & $4$ & $1.4775\times10^{-3}$ \\
\bottomrule
\end{tabular}
\caption{The two certificates: for each type, the look that accepted it, the number $n$ of samples counted there, the number $k_t$ of bad samples among them and the threshold $c_j$ of that look. The column ``bound'' is the exact one-sided Clopper--Pearson upper bound for $\varepsilon_t$ at level $10^{-9}/3$, rounded up. At $p=0.104$, the bulk type had $11$ bad samples among the $125{,}040$ of its first look. At $p=0.105$, the first look had $2$ bad samples among $75{,}040$ for the bulk type, and $2$, $1$, $2$ and $1$ among $12{,}560$ for $L0$, $L1$, $L2$ and $R0$.}
\label{tab:cert-counts}
\end{table}

\paragraph{Errata of the registrations.} The registration at $p=0.105$ states that the rounding of the flip probability moves each $\varepsilon_t$ by less than $3.07\times10^{-9}$; the exact bound is $3.0726\times10^{-9}$, which is below the value $3.1\times10^{-9}$ used in Section~\ref{sec:conf}. The registration at $p=0.104$ states $1.48\times10^{-9}$ where the exact bound is $1.4811\times10^{-9}$. Both lie far below the margins of Table~\ref{tab:cert-design}, so neither affects a result.

\paragraph{Registered experiments.} Table~\ref{tab:family} lists every certificate experiment registered for this paper or its earlier versions, each with its outcome. The second registration at $p=0.100$ was conditional: it was to be run only if, when the machines of the first registration became free, the first had not passed all its types. It was never run. Registrations that were replaced before any sample was drawn under them, and so were never run, are not listed; three of them, at $p=0.100$, had been submitted for time stamps. Since the previous version, no registration was conditional, and none was replaced after its time stamp. Other time-stamped registrations of this work are not certificate experiments, since they cannot accept a statement: the calibration runs at $p=0.104$ and $p=0.105$, the rule that selected the design at $p=0.104$, frozen in two steps, the rule that fixed the levels and selected the design at $p=0.105$, and a study at $p=0.103$ of how the rate of bad blocks depends on the window radius. Each listed registration bounds by $10^{-9}$ the probability that it accepts while its statement is false, under the conditions of its own program. Over all $k=7$ of them, whether or not they were run, the probability that at least one accepted a false statement is at most $7\times10^{-9}$ under the conditions of all seven programs; this holds whatever rule selects the statements that are reported and however the experiments depend on each other. Since Theorem~\ref{thm:ml} covers every $p\le0.105$, it implies the threshold statements of all the earlier accepted certificates for bit flips. The registrations and records of the experiments at $p=0.100$, $0.102$ and $0.103$ are in earlier versions of the fourth record listed in Code and data, and version~5 of this paper describes the certificate at $p=0.103$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.14\textwidth}lc>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.13\textwidth}@{}}
\toprule
registered & $p$ & $(L,R)$ & types & acceptance & outcome \\
\midrule
26 Oct 2026 & $0.100$ & $(280,279)$ & $5$ & $k_t\le18$ of $1.2\times10^{5}$; level $5\times10^{-4}$ & accepted \\
26 Oct 2026 & $0.02$, measurement errors & $(35,34)$ & $25$ & $k_t\le14$ of $3\times10^{6}$; level $1.85\times10^{-5}$ & accepted, Theorem~\ref{thm:d1} \\
26 Oct 2026 & $0.100$, conditional & $(304,303)$ & $5$ & $k_t\le18$ of $1.2\times10^{5}$; level $5\times10^{-4}$ & not run \\
30 Oct 2026 & $0.102$ & $(280,419)$ & $7$ & $k_t\le17$ of $2\times10^{5}$; level $3\times10^{-4}$ & accepted \\
7 Nov 2026 & $0.103$ & $(352,527)$ & $7$ & three looks; level $3.29\times10^{-4}$ & accepted \\
9 Nov 2026 & $0.104$ & $(472,707)$ & $7$ & three looks; levels $3.29\times10^{-4}$, edges $9.87\times10^{-4}$ & accepted, \eqref{eq:ml104} \\
29 Nov 2026 & $0.105$ & $(650,974)$ & $7$ & three looks; levels $3.62\times10^{-4}$, edges $1.7376\times10^{-3}$ & accepted, Theorem~\ref{thm:ml} \\
\bottomrule
\end{tabular}
\caption{The certificate experiments registered for this paper or its earlier versions, each designed for confidence $1-10^{-9}$. Pairs $(L,R)$ give the block side and the window radius; the level is the bound on the bad-block probabilities that acceptance certifies, with a larger level for the edge types where one is given. Registrations replaced before any sample was drawn under them are not listed.}
\label{tab:family}
\end{table}

\subsection{The certificate under measurement errors}\label{sec:cert-meas}
Theorem~\ref{thm:d1} uses a certificate of the same kind on the phenomenological graph. The codes are $\mathcal Q_{n_yL+1,\,n_xL,\,n_tL-1}$ with $n_x,n_t,n_y\ge5$, whose checks form the box $[0,n_tL)\times[0,n_xL)\times[0,n_yL)$ in the coordinates $(t,x,y)$. The blocks are cubes of side $L=35$, and the window of a block is the set of checks at $\ell_\infty$ distance at most $R=34$ from it. Distances between blocks are $\ell_\infty$ distances of their indices, so $N_1(c)$ has at most $27$ blocks. Only the sides $y=0$ and $y=n_yL-1$ carry half-edges; the two sides in $x$ and the first and last layers in $t$ behave like smooth sides. Every weight is $1$. For each block, stage~1 computes a minimum-weight correction of the syndrome in the block's window on the graph of the window. In this graph, every check with a neighbour outside the window has one edge to a boundary vertex. Stage~1 uses a matching program at a fixed version with a fixed order of nodes and edges, and it keeps the edges owned by the block. Levels $0$ and $1$, with $a_0=4$ and $a_1=20$, and the top stage are as in Section~\ref{sec:cert-decoder}. A block is bad if it is flagged or long, as in Definition~\ref{def:cert-bad}, and the bad events of blocks at pairwise distances at least $D=5$ are independent. Outside the declared rows $0$, $1$, $n_y-2$, $n_y-1$, a block has one of $25$ types. Its block column gives one of $L0$, $L1$, bulk, $R1$, $R0$, as in Section~\ref{sec:cert-lemma}, and its block layer in time gives one of $B0$, $B1$, bulk, $E1$, $E0$, defined in the same way.

The deterministic lemma and the counting of Theorem~\ref{thm:cert} have three-dimensional analogues, with $D=5$, $a_0=4$, $a_1=20$, $H_0=47$ and $\kappa=1$, since all weights are equal. Lean proves them in full, for the decoder whose later stages use any minimum-weight corrections for these unit weights. If every type is bad with probability at most $\varepsilon^\ast=1.85\times10^{-5}$, the decoder fails on $\mathcal Q_{n_yL+1,\,n_xL,\,n_tL-1}$ with probability at most the right side of \eqref{eq:d1}; the rates $0.1008$ and $0.007$ there are the tilts of the two counts. Lemma~\ref{lem:monoq} and Proposition~\ref{prop:monosize} hold for $\mathcal Q_{d,w,T}$ with the same proofs, where a new layer, together with the time-like edges into it, is added like a new column. As in the proof of Theorem~\ref{thm:ml}, these lemmas and the optimality of ML decoding turn the bound for codes made of whole blocks into \eqref{eq:d1} for all $d\ge5L+1$, $w\ge1$ and $T\ge0$. When $w$ and $T$ grow subexponentially in $d$, so does $n_tn_x$, while the exponentials of \eqref{eq:d1} decay at least like $e^{-(d-1)/5000}$; this gives the last statement of Theorem~\ref{thm:d1}.

As in Section~\ref{sec:cert-exp}, no sample was drawn before the registration was frozen; this registration fixes the program described above, the level $\varepsilon^\ast$ and a joint design. Each of $N=3\times10^{6}$ simulations draws independent flips at $p=0.02$ on a patch of $5\times5\times3$ blocks (in $x$, $t$ and $y$) with their windows and a margin. It runs stage~1 on the $75$ windows and evaluates the bad events of the $25$ blocks of the middle block row, one of each type. The seeds are derived from fresh entropy; every simulation is counted, and there is no stopping rule. The experiment accepts if $k_t\le14$ for every type $t$. Equivalently, for every type the exact one-sided Clopper--Pearson upper bound for $\varepsilon_t$ at level $4\times10^{-11}=10^{-9}/25$ is at most $\varepsilon^\ast$.

Before the registration, V1 ran at the registered geometry. Also before the registration, V2, V3, V4 and V6 of Section~\ref{sec:cert-exp}, adapted to three dimensions, ran at $(L,R)=(9,4)$, not at the registered radius $R=L-1$. V2, V4 and V6 ran at $R=L-1$ only after the analysis, at $(L,R)=(9,8)$ and at the registered $(35,34)$. The outcomes are in Table~\ref{tab:conditions}, with the individual runs in Section~R.3 of the records supplement.

Table~\ref{tab:cert-meas} shows the counts. There were $32$ bad samples, all flagged and none long, and at most $4$ of any type, so the experiment accepted. The largest exact Clopper--Pearson upper bound at level $4\times10^{-11}$, that of the count $4$, is $1.1706\times10^{-5}$, rounded up.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccccc@{}}
\toprule
& $L0$ & $L1$ & bulk & $R1$ & $R0$ \\
\midrule
$B0$ & $0$ & $0$ & $3$ & $3$ & $0$ \\
$B1$ & $2$ & $1$ & $1$ & $1$ & $2$ \\
bulk & $2$ & $1$ & $1$ & $2$ & $0$ \\
$E1$ & $1$ & $0$ & $0$ & $2$ & $2$ \\
$E0$ & $0$ & $4$ & $1$ & $2$ & $1$ \\
\bottomrule
\end{tabular}
\caption{The certificate under measurement errors at $p=0.02$, $L=35$, $R=34$: the number of bad samples among the $3\times10^{6}$ samples of each type, by block layer in time (rows) and block column (columns). Every count is at most $14$.}
\label{tab:cert-meas}
\end{table}

\section{Formal verification in Lean 4}\label{sec:lean}

The theorems of Section~\ref{sec:setting} are also proved in the proof assistant Lean~4, with the Mathlib library;
Table~\ref{tab:results} lists the formal theorems. A proof assistant checks every step of a
proof against the rules of its logic, and the part of Lean that performs this check is its kernel.

\begin{table}[tp]
\centering
\footnotesize
\renewcommand{\arraystretch}{0.92}
\begin{tabular}{@{}p{0.08\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.5\textwidth}l@{}}
\toprule
result & content & Lean theorems & checked by \\
\midrule
Thm.~\ref{thm:planar} & $0.0465$ & \texttt{planar\_A10\_kernel}, \texttt{planar\_A10\_kernel\_ML} & kernel \\
 & same statement & \texttt{planar\_A}, \texttt{planar\_A\_ML} & compiled evaluation \\
Thm.~\ref{thm:rotated} & $0.0465$ & \texttt{rotated\_B\_kernel}, \texttt{rotated\_B\_kernel\_ML} & kernel \\
 & same statement & \texttt{rotated\_B}, \texttt{rotated\_B\_ML} & compiled evaluation \\
Thm.~\ref{thm:toric} & $0.046$ & \texttt{toric\_A'\_10\_kernel}, \texttt{toric\_A'\_10\_kernel\_ML} & kernel \\
 & same statement & \texttt{toric\_A'\_10}, \texttt{toric\_A'\_10\_ML} & compiled evaluation \\
 & $0.045$ & \texttt{toric\_A'\_kernel}, \texttt{toric\_A'\_kernel\_ML} & kernel \\
 & same statement & \texttt{toric\_A'}, \texttt{toric\_A'\_ML} & compiled evaluation \\
Thm.~\ref{thm:phenom} & $0.016$ & \texttt{phenom\_D2M8\_kernel}, \texttt{phenom\_D2M8\_kernel\_ML} & kernel \\
 & same statement & \texttt{phenom\_D2}, \texttt{phenom\_D2\_ML} & compiled evaluation \\
Thm.~\ref{thm:ml} & bound \eqref{eq:ml} and threshold & \texttt{theoremB\_q105\_M3c}, \texttt{threshold\_q105\_M3c}, \texttt{pMLPlanar\_tendsto\_zero\_subexp\_q105\_M3c}, \texttt{pMLPlanar\_exp\_decay\_subexp\_q105\_M3c} & kernel \\
 & confidence statements & \texttt{theoremB\_certified\_q105\_M3c}, \texttt{threshold\_q105\_M3c\_certified}, \texttt{threshold\_q105\_M3c\_width\_certified}, through \texttt{S3Fam.certified\_seqKCol\_iut\_union\_act} & kernel \\
 & design of Table~\ref{tab:cert-design}, counts of Table~\ref{tab:cert-counts} and the rule & \texttt{looksQ105}, \texttt{cutsQ105}, \texttt{union\_q105}, \texttt{cpA\_q105\_}$t$\texttt{\_j}$j$ and \texttt{cpU\_q105\_}$t$\texttt{\_j}$j$ ($t=$ \texttt{bulk}, \texttt{edge}; $j=1,2,3$), \texttt{obs\_accept\_q105}, \texttt{obs\_first\_q105}, \texttt{obs\_cp\_q105}, \texttt{cp\_upper\_q105\_}$t$ and \texttt{cp\_tight\_q105\_}$t$ ($t=$ \texttt{bulk}, \texttt{L0\_L2\_R0}, \texttt{L1}, \texttt{R1\_R2}) & kernel \\
 & confidence statements for the observed counts; the checks of Remark~\ref{rem:sharper} & \texttt{theoremB\_certified\_q105\_M3c\_obs}, \texttt{threshold\_q105\_M3c\_certified\_obs}, \texttt{threshold\_q105\_M3c\_width\_certified\_obs}; \texttt{chat\_q105\_}$t$ and \texttt{chat\_q105\_}$t$\texttt{\_formA} for the same $t$, \texttt{chat\_q105\_least\_formA} & kernel \\
bound \eqref{eq:ml104} & bound, threshold and confidence statements & \texttt{theoremB\_q104\_TE}, \texttt{threshold\_q104\_TE}, \texttt{pMLPlanar\_tendsto\_zero\_subexp\_q104\_TE}, \texttt{pMLPlanar\_exp\_decay\_subexp\_q104\_TE}, \texttt{theoremB\_certified\_q104\_TE}, \texttt{threshold\_q104\_TE\_certified} & kernel \\
 & design, counts, rule and observed levels & \texttt{cp\_accept\_q104\_}$t$\texttt{\_j}$j$, \texttt{cp\_reject\_q104\_}$t$\texttt{\_j}$j$, \texttt{union\_q104}, \texttt{obs\_accept\_q104}, \texttt{obs\_first\_q104}, \texttt{obs\_cp\_q104}, \texttt{theoremB\_certified\_q104\_TE\_obs}, \texttt{threshold\_q104\_TE\_certified\_obs}; \texttt{cp\_upper\_q104\_}$t$ and \texttt{cp\_tight\_q104\_}$t$ ($t=$ \texttt{bulk}, \texttt{L0\_L1\_R0}, \texttt{L2}, \texttt{R1}, \texttt{R2}), \texttt{chat\_}$t$ for the same $t$, \texttt{chat\_bulk\_formA}, \texttt{chat\_L2\_formA}, \texttt{chat\_least\_formA} & kernel \\
Thm.~\ref{thm:cert} & the instances of \eqref{eq:ml} and \eqref{eq:ml104} & \texttt{S3Fam.h2dCol\_ST} with \texttt{STk.allU} and \texttt{S3Geom.famBST\_I}, and \texttt{S3Fam.HstatKCol\_mono\_kappa}; \texttt{S3Fam.h2dCol\_TE} & kernel \\
Prop.~\ref{prop:cert-valid} & validity of the decoder & \texttt{S3Geom.S3dec\_valid} & kernel \\
Thm.~\ref{thm:d1} & bound \eqref{eq:d1} & \texttt{d1B\_num}, through \texttt{fail\_bound\_prog3} & kernel \\
 & threshold & \texttt{pML3\_tendsto\_zero\_subexp}, \texttt{pML3\_exp\_decay\_subexp} & kernel \\
 & confidence statements & \texttt{d1B\_certified}, \texttt{threshold\_d1\_general\_certified} & kernel \\
 & counts of Table~\ref{tab:cert-meas} and the rule & \texttt{d1\_accept}, \texttt{d1\_rule\_tail}, \texttt{d1\_cp\_upper\_k4}, \texttt{d1\_cp\_tight\_k4} & kernel \\
\bottomrule
\end{tabular}
\caption{The main results and their formal proofs. Names ending in \texttt{\_ML} are the statements for $\PML$. \texttt{M3c} names the registered levels at $p=0.105$ ($3.62\times10^{-4}$, edge types $4.8$ times that), \texttt{TE} those at $p=0.104$ ($3.29\times10^{-4}$, edge types three times that). Kernel: every step, every finite computation included, is checked by Lean's kernel; compiled evaluation: the certificate checks run as compiled code inside Lean (Section~\ref{sec:lean-count}).}
\label{tab:results}
\end{table}

\subsection{The sampling-free bounds}\label{sec:lean-count}

The Lean statements of Theorems~\ref{thm:planar}--\ref{thm:phenom} concern the decoding graphs of Section~\ref{sec:graphs}, which are defined in Lean from their checks and edges.
In Lean, $\mathcal P_{d,w}$ is the box $[0,d-1)\times[0,w)$ of checks with half-edges at the two ends of the first coordinate; the Lean statements write $n_x=d-1$ and $n_y=w$, so the exponent $n_x-10$ in Lean is the exponent $d-11$ of Theorem~\ref{thm:planar}.
The phenomenological graph $\mathcal Q_{d,w,T}$ is the box $[0,T+1)\times[0,w)\times[0,d-1)$ with half-edges at the two ends of the last coordinate.
The rotated code is defined by the positions of its $d^2$ qubits and of its $X$ checks, and the logical class of an error is the parity of its flips on the first column; a Lean lemma identifies its failure probability with that of the graph used in the proof.
The toric code $\mathcal T_m$ has the checks $\mathbb Z_m^2$, and a correction fails when $E\oplus C$ crosses one of the two seams of the torus an odd number of times.
In Lean, $\PMW$ is the probability that some correction of least size fails, and $\PML$ is the least failure probability of a map from syndromes to logical classes; a randomized decoder is a mixture of such maps, so it does no better.
Each theorem has a version for $\PMW$ and one for $\PML$; the second follows from the first and $\PML\le\PMW$.
The constants and rates are those of Section~\ref{sec:results}, entered as exact rationals, for example $398.91=39891/100$ and $0.998=499/500$.
The statements have no hypotheses beyond the ranges of $p$ and of the size.

\paragraph{The general argument.}
Each proof consists of a general argument, proved once for each family of graphs, and a finite check of a certificate.
The general argument has four parts: the probability estimates (independence of the edges, the union bound over failure paths, and the change of measure from $p_\ast$ to $p$), a decoder lemma, a counting lemma, and the soundness of the checks.
The decoder lemma states that if some correction of least size fails, then a failing correction of least size with the least value of the tie-breaking potential $\Phi$ exists; $E\oplus C$ then contains a path between the two boundaries (for the toric code, a cycle that is not null-homologous), and no window of this path can be replaced by a witness that passes the check, which covers the exclusion rules of Section~\ref{sec:count} in one statement.
The counting lemma turns the row inequalities of a potential into a bound on the weighted number of legal labelled walks of each length.
The soundness theorems derive the hypotheses of the counting lemma from the Boolean checks of a certificate.
For the rotated code the walk carries its height below the top side while it is near that side, and for the toric code its offset from the seam of $\Phi$ while it is near the seam; a translation lemma shows that the checks of states far from the seam do not depend on the offset, so the far states are checked at a single offset.

\paragraph{Certificates.}
A certificate lists the states of the walk, that is, its last $K$ steps with their labels (for the rotated and the toric code also the height or the offset near the boundary or the seam), gives each state a positive integer potential, and fixes $p_\ast$, $\lambda$ and the constant of the bound.
The check functions verify, for every listed state, that the weighted sum of the potentials of its legal successors is at most $\lambda$ times its own potential and that every successor that is not listed ends in an excluded window; they verify that every legal start of a walk is listed or excluded, and they bound the start sum by the stated constant.
An excluded window counts only if a witness for it passes the witness check. Hence neither the search that finds the witnesses nor the certificate files need to be trusted: a wrong value can only make a check fail.
Tables~\ref{cnt:tab-cert} and~\ref{phen:tab} give the sizes of the certificates.

\paragraph{Compiled evaluation and the kernel.}
A generator turns the certificate files into Lean data modules and writes the sha256 of each input file into the module.
The checks are then evaluated in one of two ways.
With compiled evaluation, the check functions are compiled to machine code and run through \texttt{native\_decide}; each call adds one axiom, which \texttt{\#print axioms} lists, and the compiler and the runtime join the trusted base.
On the kernel route, the certificate is a binary search tree whose nodes hold a state, its potential and the successors that the certificate claims to be excluded; the check functions recurse on this tree, and every check is reduced by the kernel (\texttt{decide +kernel}), which adds no axiom.
The checks are split into pieces of moderate size (ranges of rows or subtrees, and prefixes of the start walks), each piece is a separate theorem, and lemmas proved once combine the pieces.
The planar, the rotated, the phenomenological and the two toric bounds are proved in both ways from the same certificates, with identical statements (Table~\ref{tab:results}).
The Lean sources also contain kernel-checked bounds from two smaller certificates, for the planar code at $p\le0.045$ with $d\ge9$ and for the phenomenological graph at $p\le0.0155$ with $d\ge7$, with $157{,}618$ and $72{,}294$ states.
The data modules can be regenerated from the certificate files, whose sha256 they record; the reproduction manifest lists the input files of each theorem with their hashes.
For the kernel certificates these include the transition or hint files, from which the generator reads the windows that the certificate claims to be excluded.
Section~R.4 of the records supplement gives the cost of the checks behind Table~\ref{tab:results} and lists how many such axioms each compiled-evaluation theorem uses besides the standard ones (Section~\ref{sec:lean-trust}).

\subsection{The certified threshold}\label{sec:lean-ml}
The development defines the planar code $\mathcal P_{d,w}$ of Section~\ref{sec:graphs}, in which every edge, half-edges included, is flipped independently with probability $p$. It defines the class of an error, the parity of its half-edges at $b_1$, and the failure probability $\PML(\mathcal P_{d,w},p)$ of a decoder that maps each syndrome to a class of largest probability; every tie rule gives the same value. The auxiliary decoder of Section~\ref{sec:cert} is defined on every code size, with block side $L$ and window radius $R$; $n_x=\max(6,\lceil w/L\rceil)$ and $n_y=\lfloor (d-1)/L\rfloor$ are as in Theorem~\ref{thm:ml}. The probabilities $\varepsilon_t$ that the reference blocks are bad are defined from the first stage of the decoder on a code of $7\times7$ blocks, as in Section~\ref{sec:cert-exp}.

Let the first stage have block side $L\ge2$ and window radius $L\le R<\tfrac32L$, so that $D=6$, and let it satisfy (V6) and (Hcov). Lean derives the bound \eqref{eq:ml} of Theorem~\ref{thm:ml} from the hypothesis that $\varepsilon_{\mathrm{bulk}}\le3.62\times10^{-4}$ and $\varepsilon_t\le4.8\times3.62\times10^{-4}$ for the six edge types; the names of this statement carry the suffix \texttt{M3c}, the registered name of this set of levels. Inside the proof the edge level is rounded up to $\tfrac{869}{181}\times3.62\times10^{-4}=1.738\times10^{-3}$: the bound is proved under the hypothesis with the factor $869/181$, and a lemma of monotonicity in the edge factor shows that the hypothesis with the factor $4.8$ implies it. From the bound Lean derives the threshold statement for every width $w\ge1$ that grows subexponentially in $d$, in particular for every width bounded by a polynomial in $d$: for every $p\in[0,0.105]$, the optimal failure probability tends to $0$ and is at most $e^{-(d-1)/(200L)}$ for all large $d$, that is, $e^{-(d-1)/130000}$ at $L=650$. In the same way it derives the bound \eqref{eq:ml104} from $\varepsilon_{\mathrm{bulk}}\le3.29\times10^{-4}$ and $\varepsilon_t\le3\times3.29\times10^{-4}$, with the threshold statement for every $p\in[0,0.104]$ and the decay $e^{-(d-1)/94400}$ at $L=472$. The proofs bound $\PML$ by the failure probability of the auxiliary decoder, using Lemma~\ref{lem:monoq} and Proposition~\ref{prop:monosize}, which are also proved in Lean. The per-block hypothesis $(\mathrm H_{\varepsilon,\kappa_e})$ follows from three facts: from (V6), through the independence of blocks at block distance at least~$6$; from (Hcov), through the equality of the bad probabilities of blocks of the same type, for every $n_x\ge6$; and from the bounds on the $\varepsilon_t$. Lean proves Theorem~\ref{thm:cert} under $(\mathrm H_{\varepsilon,\kappa_e})$ in the two instances described after that theorem, for every $L\ge2$ and every first stage, with weights in $[0.98,1.02]$ on the edges and in $[0,1.02]$ on the half-edges in the later stages, and with both terms of the bounds and the constants shown; Theorem~\ref{thm:ml} and \eqref{eq:ml104} use it with unit weights (Section~\ref{sec:reduction}). For these instances the Lean proof is the complete proof (Appendix~\ref{s1:sec:typed}). It bounds the chains of families by a transfer bound that depends on the columns of the families, and it bounds the families that span the code by a grammar of routes, both at the type-dependent levels. The kernel checks all the tables of these bounds in exact integer arithmetic. The deterministic part of the proof is proved for every $g=\lfloor R/L\rfloor+1$, with $a_0\ge\max(2,D-1)$ and $a_1\ge a_0$, and so is the reduction, by (Hcov), to the $2g+3$ reference blocks for every $n_x\ge2g+2$.

The experiment enters through (Bin). Lean proves the confidence statement of Section~\ref{sec:conf} for a sequential design with a level and sample sizes for each type and any finite set of looks: if, for each type, the sum over its looks of $F(c_j;n_j,\varepsilon^\ast_t)$ is at most $\beta$, where $F$ is the binomial lower tail and $\varepsilon^\ast_t$ the level of the type, then under (Bin) either the conclusion holds or the probability that every type is accepted at some look is at most $\beta$. It does not assume a bound on the $\varepsilon_t$. It proves this for the bound and for the threshold statement, with one acceptance event for all widths. For the registered designs of Table~\ref{tab:cert-design}, the kernel checks that these sums are at most $10^{-9}$ and that each threshold satisfies $F(c_j;n_j,\varepsilon^\ast_t)\le10^{-9}/3$; at $p=0.104$ it also checks $10^{-9}/3<F(c_j+1;n_j,\varepsilon^\ast_t)$, so that each $c_j$ is the largest count that this level allows. Lean also checks three facts about the counts of Table~\ref{tab:cert-counts}: (1) each type's count at its accepting look is at most the threshold of that look, and each type accepted at the second look had a count above $c_1$ at the first; (2) each type satisfies $F(k_t;n_j,\varepsilon^\ast_t)\le10^{-9}/3$, where $n_j$ is the size of its accepting look; and (3) the rounded upper bounds of the table are valid and correctly rounded. For the levels $\hat\varepsilon_t$ and $\hat\varepsilon_b$ of Remark~\ref{rem:sharper}, and for those of the certificate at $p=0.104$, the kernel checks the Clopper--Pearson inequalities with the shift for the rounding of the flip probability subtracted, and that $\hat\varepsilon_b$ is the least value on its grid that passes. The kernel carries out all the arithmetic of these checks exactly, with integers. Instantiated with these counts, the confidence statements give Theorem~\ref{thm:ml} and \eqref{eq:ml104}. The hypotheses (V6), (Hcov) and (Bin) concern the registered programs and the experiments, and Lean cannot check them; Table~\ref{tab:conditions} and Section~\ref{sec:cert-exp} give the evidence for them. No theorem of this development uses compiled evaluation. Its $345$ modules, which a root module QECML imports, include the $100$ modules of the development of the previous version unchanged, among them the statements of the certificates at $p=0.100$, $0.102$ and $0.103$ in their original form. The development also contains intermediate statements that support no result of this paper; the README of the release names certain kinds of statements and lists the statements of those kinds. All $346$ modules build with empty logs, and the axiom report has $253$ lines, all within propositional extensionality, the axiom of choice and the soundness of quotients (Section~\ref{sec:lean-trust}); $345$ modules were replayed individually with leanchecker; the root module QECML holds only imports and no constants, so it has nothing of its own to replay. Section~R.4 of the records supplement gives the sizes and the cost of these checks.

\subsection{The certified threshold under measurement errors}\label{sec:lean-d1}

A separate development proves Theorem~\ref{thm:d1} in the same way. It imports only Mathlib. Up to names, it repeats the parts of the development of Section~\ref{sec:lean-ml} that it needs: ML decoding and the Clopper--Pearson arithmetic. Its graph is $\mathcal Q_{d,w,T}$, the box $[0,T+1)\times[0,w)\times[0,d-1)$ of checks
with half-edges at the two ends of the last coordinate, and the class of an error is the parity of its half-edges at
$b_1$ over all layers. The decoder is that of Section~\ref{sec:cert-meas}, with any minimum-weight corrections in its later
stages, and the $25$ probabilities $\varepsilon_t$ are defined on the code of $5\times5\times5$ blocks. Lean derives \eqref{eq:d1} from (V6),
(Hcov) and $\varepsilon_t\le1.85\times10^{-5}$, with no other hypothesis. The derivation goes through the failure bound of the decoder, whose deterministic lemma
and counts Lean proves in full; Lean evaluates the constants of the proof, $803.44$ and about $5.106\times10^{6}$, and
rounds them up. It also derives the threshold statement for all subexponential $w$ and $T$, and the confidence statement of
Section~\ref{sec:conf} for both statements, here too with a single acceptance event, valid for all $w$ and $T$. In exact integer arithmetic, the kernel checks that the counts of Table~\ref{tab:cert-meas} satisfy the rule and that
$F(14;3\times10^{6},1.85\times10^{-5})\le4\times10^{-11}$, and it checks the quoted bound
$1.1706\times10^{-5}$. Its axiom report covers $849$ declarations, among them every theorem of it in Table~\ref{tab:results}, and each
of them depends only on the standard axioms of Section~\ref{sec:lean-trust}.

\subsection{Scope and trusted base}\label{sec:lean-trust}

The formal proofs do not cover the following:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item the identification of the planar, toric and phenomenological codes with their decoding graphs, which is standard; for the rotated code Lean proves it;
\item the symmetry that carries the planar bounds to the other sector of square codes (Section~\ref{sec:graphs});
\item the argument of Section~\ref{sec:conf} that the rounding of the samplers' flip probabilities does not change the confidence;
\item for Theorems~\ref{thm:ml} and~\ref{thm:d1}, the three conditions under which each holds, which enter the Lean proofs as hypotheses.
\end{enumerate}
Proved on paper only are Theorem~\ref{thm:cert} in its general form under $(\mathrm H_\varepsilon)$, whose full proof is given in Appendix~\ref{app:proof}; the confidence statements and the numerical evaluations of Remark~\ref{rem:sharper} and of the observed levels at $p=0.104$ (Section~\ref{sec:cert-exp}); and the single-scale criterion of Section~\ref{sec:disc-stat}, which the criterion supplement proves. Conversely, Theorem~\ref{thm:cert} under the type-dependent hypothesis $(\mathrm H_{\varepsilon,\kappa_e})$, in the two instances behind Theorem~\ref{thm:ml} and \eqref{eq:ml104}, is proved in Lean only; Appendix~\ref{s1:sec:typed} describes the proof but does not give it in full.

Lean reports, for every theorem, the axioms it depends on. The trusted base is Lean's kernel, including its built-in
arithmetic on natural numbers, together with three standard axioms of Lean's foundations: propositional
extensionality, the axiom of choice and the soundness of quotients. The theorems of Sections~\ref{sec:lean-ml} and~\ref{sec:lean-d1} and the
kernel-route theorems of Section~\ref{sec:lean-count} depend on nothing else. The theorems marked ``compiled
evaluation'' in Table~\ref{tab:results} also depend on one axiom for each large certificate check: Lean evaluates the
check, a Boolean test, with compiled code and records its outcome \texttt{true} as an axiom that names the test.
Beyond the kernel, they rely on Lean's compiler and runtime, on the C compiler that
builds the precompiled modules, and on these modules having been built from the checked sources. Programs outside Lean
generate the certificate data, and the searches for exclusion witnesses are Lean functions; neither needs to be trusted
(Section~\ref{sec:lean-count}).

\section{Discussion}\label{sec:discussion}

\subsection{Monotone arguments}\label{sec:disc-mono}
Call an error set \emph{failing} for minimum-weight matching if some minimum-weight correction of it fails. An event is \emph{increasing} if it is preserved when errors are added. The argument of \cite{DKLP02}, the bounds of Sections~\ref{sec:count} and~\ref{sec:phenom}, and every union bound over sets that the error must contain, such as paths or clusters, bound the failure probability by the probability of an increasing event that contains the failing sets. By the argument of \cite[Remark~11.3]{Tom26}, every such event contains the event $U$ that some subset of the error is failing, and $U$ is itself increasing, so no such bound is smaller than $\Pr(U)$. For the planar code at $p=0.093$, Monte Carlo estimates of $\Pr(U)$, with $U$ decided by integer programming, grow from $0.264$ at $d=7$ to at least $0.357$ at $d=19$, while the failure probability of matching itself does not grow. These estimates are not rigorous, and the behaviour for large $d$ is an extrapolation, but they indicate that arguments of this kind cannot prove a threshold for matching above $0.093$, and in particular that the counting bounds cannot be pushed to the numerical threshold $0.1031$ of matching. The certificates of Theorems~\ref{thm:ml} and~\ref{thm:d1} are not of this kind: a block is bad when window solutions leave a defect or a long residual path, and either can disappear when errors are added (Section~\ref{sec:intro-methods}).

Within the counting method, the value of $p$ at which the growth rate of the labelled walks reaches one increases only slowly with the length of the windows that the exclusion rules inspect, from about $0.042$ for windows of four edges to about $0.047$ for windows of eleven edges (Table~\ref{cnt:tab-growth}). We do not know how to go well beyond $0.05$ without sampling. A natural next step would also use the correction away from the crossing, but that is a non-local function of the error.

\subsection{Statistical certification}\label{sec:disc-stat}
Theorem~\ref{thm:ml} is a theorem about unknown numbers, the seven bad-block probabilities, combined with a registered experiment that bounds them. Its confidence statement concerns the sampling only: it bounds the probability that the experiment accepts while the bound is false, under the binomial model, and it does not depend on any prior on the unknown numbers. Anyone can recompute the counts from the archived records, and a new run with fresh seeds would be an independent test of the same statement. The same holds for Theorem~\ref{thm:d1} and its 25 block types. For Theorem~\ref{thm:ml} every validation and gate ran before the registration was frozen (Section~\ref{sec:cert-exp}); for Theorem~\ref{thm:d1} the tests of (V6) and (Hcov) at the registered radius ran only once the analysis was complete (Section~\ref{sec:cert-meas}).

A deterministic proof at $p=0.105$ would need the bad-block probabilities themselves, which are probabilities of events depending on about $3.0\times10^{7}$ independent bits, or a criterion whose inputs can be computed exactly. The criterion supplement (see Code and data) proves such a criterion for optimal decoding, at a single scale. Draw a sample from the posterior law of the errors in a window, given the syndrome in the window. If, for each of four window shapes, in the bulk, at a rough side, at a smooth side and at a corner, the probability that this sample and the true error differ by a long path near the centre of the window, plus twice the square root of a measure of how strongly the errors on the edges that leave the window influence the posterior law near its centre, is less than $1/16$ at $p_\ast$, then the optimal threshold of the planar code is at least $p_\ast$. The inputs need exact posterior samples and partition functions with certified numerics on windows of side near $10^3$. The criterion is not checked in Lean, and we have not certified it at any $p$.

\subsection{Beyond \texorpdfstring{$p=0.105$}{p = 0.105}}
The certified decoder takes its weights from the window posteriors. With matching weights instead, the bad-block probability at $p=0.10$ stayed at several per cent in pilot runs even for blocks of side $256$ and windows of radius $320$, because the residual loops of matching approach the block size near the matching threshold. Posterior weights remove this obstacle, but the window side needed to make bad blocks rare still grows as $p$ approaches the Nishimori point, and the cost of computing the window marginals grows like the cube of the window side. At $p=0.105$ the windows have side $L+2R=2598$, and the experiment took $984$ machine-hours, about $7.1\times10^{4}$ core-hours, after a calibration run of $874$ machine-hours; at $p=0.104$ the windows have side $1886$, and the experiment took $489$ machine-hours, about $6.8\times10^{4}$ core-hours. Larger windows also cost in the deterministic analysis. A window radius $R\ge L$ raises the independence distance $D$, so that bad blocks count as independent only at larger distances, and the series of Theorem~\ref{s1:thm:main} converge only for smaller $\varepsilon$: below about $4\times10^{-4}$ at $D=6$, against about $6\times10^{-4}$ at $D=5$ (Appendix~\ref{s1:sec:numbers}). The type-dependent hypothesis of Section~\ref{sec:cert-lemma} relaxes this limit for the blocks next to the smooth sides, which form only a few columns of blocks, but not for the bulk. The certificates say nothing about $p>0.105$: a certificate at $p=0.106$ would need larger blocks and windows again, and none has been registered.

\subsection{Measurement errors}\label{sec:disc-meas}
Theorem~\ref{thm:d1} carries the method of Theorem~\ref{thm:ml} over to measurement errors; its first stage is plain matching with uniform weights. The value $0.02$ lies below the numerical thresholds for this noise, $0.0293(2)$ for matching \cite{WHP03} and near $0.033$ for optimal decoding \cite{OAIM04}, and above the value $0.016$ that Theorem~\ref{thm:phenom} gives without sampling for every minimum-weight decoder.

\subsection{Open problems}
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item A deterministic proof that the optimal threshold of the surface code exceeds $0.05$, for instance by certifying the single-scale criterion of Section~\ref{sec:disc-stat} with exact arithmetic.
\item A rigorous threshold for minimum-weight matching above $0.0465$. By the discussion above, such a proof cannot rest on an increasing event alone near the numerical threshold of matching.
\item Certified bounds under measurement errors that approach the numerical thresholds, and bounds for circuit-level noise beyond the matching thresholds proved so far.
\end{enumerate}

\section*{Code and data}
The material behind this paper is archived in four parts, each with a file listing the SHA-256 checksums of its files:
\begin{itemize}[leftmargin=2em]
\item the Lean development of Theorem~\ref{thm:ml} and of the bound \eqref{eq:ml104}:\\ record \href{https://doi.org/10.5281/zenodo.24953297}{10.5281/zenodo.24953297}; SHA-256 of its checksum file:\\ \texttt{333ca27d1ef9e71344cf152ed184cd119f559516db0eb10e4a03cefd2fdb126b};
\item the Lean development of Theorem~\ref{thm:d1}:\\ record \href{https://doi.org/10.5281/zenodo.24953297}{10.5281/zenodo.24953297}; SHA-256 of its checksum file:\\ \texttt{834111ee330382643e873ca897c60dc79d887a2316b2e5357c8f2706fa70e133};
\item the Lean development of Theorems~\ref{thm:planar}--\ref{thm:phenom}:\\ record \href{https://doi.org/10.5281/zenodo.24953297}{10.5281/zenodo.24953297}; SHA-256 of its checksum file:\\ \texttt{76f02636f65959e936d2aae8cc75f700ae6b78b809e534bffbb4848278be31cd};
\item the registrations, the programs, the certificate data, the outputs of all checks, the records supplement (records of the experiments and of the formal checks, cited here as Sections~R.1--R.4) and the criterion supplement (the single-scale criterion of Section~\ref{sec:disc-stat} with its proof):\\ record \href{https://doi.org/10.5281/zenodo.24953296}{10.5281/zenodo.24953296}; SHA-256 of its checksum file:\\ \texttt{d50f57d1b19fd010d913d92fa39f00d90a5a5a87ec46a232933b6bbdec5ac322}.
\end{itemize}
The Lean developments use Lean~4 version 4.35.0-rc3 and Mathlib at commit \texttt{c55e6e78}. Details of the computing setup in the archived files were normalized for release: host names, local paths, account and project names, cloud zones and addresses, processor and machine types and other details of the computing setup, and internal working names. Machines appear as host\textit{NN} and node\textit{NN}, the machine slots of each run as machine\textit{NN}, and the other details as fixed markers; the archive lists every replacement by file, kind, line and count, and every normalized file with the SHA-256 of its released copy. A normalized file no longer has the SHA-256 it had when it was written. Wherever an archived file quotes such a checksum or a prefix of it, the quote reads \texttt{REDACTED\_SHA256} or \texttt{REDACTED\_SHA}, and so do the names of the $4$ files whose names held such a prefix; this includes the copies of the registrations. The $28{,}945$ record files of the two certificates and of their pilot and calibration runs are released byte for byte. One program library, the matching library of the runs at $p=0.103$, $0.104$ and $0.105$, is released, as in version~5, without its table of local symbol names, which leaves its code, data and dynamic symbols unchanged; every other binary file is released byte for byte. The fifteen hash lists stamped for the two certificates and their pilot and calibration runs are withheld, as Section~\ref{sec:cert-exp} explains, and their time-stamp proofs are included. The files of the earlier certificates at $p=0.100$, $0.102$ and $0.103$ (Table~\ref{tab:family}) are in earlier versions of the fourth record. The records are released under CC BY 4.0, with the Lean sources and the programs under Apache-2.0.

\appendix

\section{Proof of Theorem~\ref{thm:cert}}\label{app:proof}

This appendix proves Theorem~\ref{thm:cert}, in the explicit form of Theorem~\ref{s1:thm:main}, and records how its constants are evaluated. Section~\ref{s1:sec:typed} describes the changes for the type-dependent hypothesis $(\mathrm H_{\varepsilon,\kappa_e})$ of the certificates, whose complete proof is the Lean development. We use the decoder of Section~\ref{sec:cert-decoder}, with $0\le R<\tfrac32L$ and $g=\lfloor R/L\rfloor+1\in\{1,2\}$, on $\mathcal P_{H+1,W}$ with $W=n_xL$, $H=n_yL$, $n_x$ as there and $n_y\ge2g+2$, and the bad blocks, types, declared rows and hypothesis $(\mathrm H_\eps)$ of Section~\ref{sec:cert-lemma}. For a check $x$, $\beta(x)$ denotes its block; block displacements are measured with the norms $|\cdot|_\infty$ and $|\cdot|_1$ of their indices, $N_k(c)$ is the set of blocks at distance at most $k$ from $c$, and $d(x,y)$ is the least weight of a path between checks $x$ and $y$. Stage~1 is any program as in Theorem~\ref{thm:cert}. Let $F=E\oplus C_0$; its odd checks are $\cD'$.

\subsection{Block events}\label{s1:sec:events}

\begin{lemma}[dependence]\label{s1:lem:dep}
Whether $c$ is bad depends only on the error on the edges that have an endpoint in the union $U(c)$ of the windows of the blocks of $N_1(c)$. With $D=4+\lfloor2R/L\rfloor$, the bad events of any set of blocks with pairwise distances at least $D$ are independent.
\end{lemma}

\begin{proof}
Whether $c$ is flagged depends on $\cD$ and on $C_0$ on the edges at the checks of $c$; whether $c$ is long depends on $F$ on the edges with both endpoints in $N_1(c)$. Each of these edges has its left or lower endpoint in $N_1(c)$, so it is owned by a block of $N_1(c)$, and its value in $C_0$ is a function of the syndrome in that block's window, which is a function of $E$ on the edges with an endpoint in the window. These edges, and the edges at the checks of $N_1(c)$ themselves, have an endpoint in $U(c)$; so $\bad(c)$ depends only on $E$ on the edges with an endpoint in $U(c)$. In block coordinates, if $c$ is in column $a$, the checks of $U(c)$ have first coordinate in $[aL-L-R,\,aL+2L+R-1]$, and similarly for the rows. For blocks $c,c'$ at distance $n$, say in the first coordinate, an edge with an endpoint in $U(c)$ and an endpoint in $U(c')$, or a check in both, exists only if $aL+2L+R\ge(a+n)L-L-R$, that is, if $(n-3)L\le2R$. Hence the two edge sets are disjoint when $(n-3)L>2R$, which holds for $n\ge4+\lfloor2R/L\rfloor$, and disjoint edge sets carry independent errors.
\end{proof}

If every block of type $t$ is bad with probability $\eps_t$, then $(\mathrm H_\eps)$ holds with $\eps=\max_t\eps_t$, by Lemma~\ref{s1:lem:dep}.

\subsection{The deterministic lemma}\label{s1:sec:det}
From now on, $a_0\ge D-1$, $a_1\ge a_0$, $a_1\ge2D-2$, and $a_1$ is even. (The condition $a_1\ge a_0$ is used only in the strip argument below.) The declared rows are $0,\dots,g$ and $n_y-g-1,\dots,n_y-1$. Since $R\ge(g-1)L$, we have $D\ge2g+2$; hence $a_0\ge2g+1$, so that $\lceil a_0/2\rceil\ge g+1$, and $h_s=a_1/2+1\ge D>g$ for the strip depth $h_s$ used below. Besides the declared rows, this is all that the proof uses about $g$. The lemmas of this section carry the letters (A), (B), (C), (W) and (X) of the outline of the proof of Theorem~\ref{thm:cert}.

\paragraph{Clusters.} With the blocks of the declared rows counted as bad, the \emph{clusters} are the components of the bad blocks (declared or not) under adjacency at distance at most $a_0$. Distinct clusters are at distance at least $a_0+1\ge D$. $\Gbot$ and $\Gtop$ are the clusters that contain the declared rows at the bottom and at the top (possibly the same cluster). Every other cluster is \emph{interior}; its blocks lie in the rows $g+1+a_0,\dots,n_y-g-2-a_0$.

\begin{lemma}[A]\label{s1:lem:A}
Take the components of $F$ on the checks (a half-edge belongs to the component of its check; $b_1$ and $b_2$ join nothing). A component of $F$ that meets no bad block has no odd check and lies within distance $L-1$ of each block it meets. Every component of $F$ meets at most one cluster.
\end{lemma}

\begin{proof}
Let $c$ be a good block. Then $c$ is in the rows $g+1,\dots,n_y-g-2$, and no path of $F$ from a check of $c$ reaches $\ell_\infty$ distance $L$ from $c$: every edge changes each coordinate by at most $1$, so the first check of such a path at distance at least $L$ from $c$ is at distance exactly $L$, and the path up to that check lies in $N_1(c)$, which would make $c$ long. (Since $c$ is in rows $g+1,\dots,n_y-g-2$ and $g\ge1$, the blocks of $N_1(c)$ contain no check of row $0$ or $H-1$, so the path meets no half-edge before that check.) The odd checks of $F$ are the residual defects, which lie in flagged, hence bad, blocks; so a component meeting no bad block has none.

Suppose a component meets two clusters $K_1\ne K_2$. A path in it from $K_1$ to $K_2$ leaves $K_1$ into a block $c'$ adjacent to $K_1$, which is good because $a_0\ge1$. The whole component then lies within distance $L-1$ of $c'$, so it meets only blocks within distance $1$ of $c'$; in particular $K_2$ has a block within distance $1$ of $c'$, hence within distance $2\le a_0$ of $K_1$, a contradiction.
\end{proof}

Since flagged blocks are bad and the level-0 adjacency equals the cluster adjacency, every level-0 component lies in one cluster. Two clusters are \emph{linked} if a level-1 component (resolved or not) meets both, and the \emph{families} are the classes of clusters under the equivalence generated by linking. For a family $\cF$ let $Y_\cF$ be the sum of the components of $F$ that meet $\cF$ and of the corrections $C_K$ of the resolved components inside $\cF$.

\begin{lemma}[B, decomposition]\label{s1:lem:B}
$\partial Y_\cF=\Omega\cap\cF$ for every family, and
\[
E\oplus C=\Bigl(\sum_{\text{components of $F$ meeting no bad block}}\Bigr)\oplus\bigoplus_\cF Y_\cF\oplus\Ctop .
\]
The components of $F$ that meet no bad block are closed and do not change the class.
\end{lemma}

\begin{proof}
$E\oplus C=F\oplus\bigoplus_KC_K\oplus\Ctop$, and $F$ is the sum of its components; by Lemma~\ref{s1:lem:A}, each component meeting a bad block meets exactly one cluster, hence one family. The components of $F$ meeting $\cF$ have as odd checks the residual defects in the flagged blocks of $\cF$, and each resolved $C_K$ inside $\cF$ has odd checks $\cD'\cap K$. Every flagged block of $\cF$ is resolved exactly once, or its residual belongs to $\Omega$; this gives $\partial Y_\cF=\Omega\cap\cF$. A component meeting no bad block has no odd check and lies within distance $L-1$ of a good block, so it touches no half-edge and its height is less than $3L\le H$; it is therefore a cycle of checks with no half-edge, which does not change the parity at $b_1$.
\end{proof}

\begin{lemma}[C, failure path]\label{s1:lem:C}
If the decoder fails, then one of the following holds:
\begin{enumerate}[label=(T\arabic*),leftmargin=2.5em]
\item some family $\cF$ has $Y_\cF$ with odd degree at both $b_1$ and $b_2$;
\item there is a sequence $b_1\to\cF_1\to\dots\to\cF_m\to b_2$ of distinct families in which consecutive families are joined by paths of $\Ctop$, and the first (last) link is a path of $\Ctop$ from $b_1$ (to $b_2$) or an odd degree of $Y_{\cF_1}$ at $b_1$ (of $Y_{\cF_m}$ at $b_2$).
\end{enumerate}
\end{lemma}

\begin{proof}
Decompose $\Ctop$ into paths that pair the checks of $\Omega$ with each other or with a boundary vertex, and form the multigraph whose vertices are the families and $b_1,b_2$: it has an edge for each such path (between the families, or the family and boundary vertex, containing its ends) and an edge $\cF b_i$ whenever $Y_\cF$ has odd degree at $b_i$. By the handshake lemma for $Y_\cF$ and Lemma~\ref{s1:lem:B}, every family vertex has even degree. If the decoder fails, $E\oplus C$ has odd degree at $b_1$, and by Lemma~\ref{s1:lem:B} so has $b_1$ in the multigraph; hence $b_1$ and $b_2$ lie in one component of the multigraph, and a simple path joins them. If this path is $b_1\to\cF\to b_2$ and both of its edges are odd degrees of $Y_\cF$, this is case (T1); otherwise the path is as in (T2). (A minimum-weight $\Ctop$ contains no path between two boundary vertices, since weights are positive.)
\end{proof}

\begin{lemma}[W, parity witnesses]\label{s1:lem:W}
\leavevmode
\begin{enumerate}[label=(W\arabic*),leftmargin=2.8em,start=0]
\item An odd level-0 component $K$ in an interior cluster has, in the same cluster, a flagged block at distance at least $a_0+1$ from $K$.
\item Let $K_1$ be an odd level-1 component such that every cluster meeting $K_1$ is interior. Then one of these clusters contains a flagged block of another level-1 component, at distance at least $a_1+1$ from $K_1$.
\end{enumerate}
\begin{enumerate}[label=(R),leftmargin=2.8em]
\item Every check of $\Omega$ lies in a flagged block of an odd level-0 component whose blocks belong to an odd level-1 component. Consequently, a path of $\Ctop$ between two different families of a (T2) chain joins blocks at distance at least $a_1+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The components of $F$ that meet an interior cluster reach no rough side, since the cluster's blocks lie in the rows $g+1+a_0,\dots,n_y-g-2-a_0$ and the components stay within distance $L-1$ of good blocks outside it. Their odd checks are the residual defects in the cluster's flagged blocks, so the number of these defects is even. For (W0): $|\cD'\cap K|$ is odd, so the cluster has residual defects outside $K$, that is, in another level-0 component, which is at distance at least $a_0+1$ from $K$. For (W1), add to the components of $F$ meeting an interior cluster the resolved level-0 corrections inside it; the odd checks of the sum are the residual defects of the cluster's odd level-0 components, again an even number. Summing over the clusters that meet $K_1$, all interior by assumption, the total number of such defects is even, while $K_1$ contains an odd number of them; so some cluster has level-1 residual outside $K_1$, that is, in a flagged block of another level-1 component, at distance at least $a_1+1$ from $K_1$. (R) holds by the construction of $\Omega$. Blocks of distinct level-1 components are more than $a_1$ apart, and the two ends of a path of $\Ctop$ between different families lie in different level-1 components, because a level-1 component lies in a single family.
\end{proof}

\paragraph{Strips and the sub-path of a chain.} Put $h_s=a_1/2+1$. The bottom strip $\Sbot$ is the set of block rows $\le h_s$, the top strip $\Stop$ the set of rows $\ge n_y-1-h_s$. A \emph{bottom (top) strip family} is a family with a block in $\Sbot$ ($\Stop$); a family containing $\Gbot$ is a bottom strip family. A family $\cF$ with $Y_\cF$ of odd degree at $b_1$ is also a bottom strip family: a half-edge of $Y_\cF$ at $b_1$ lies in a component of $F$ meeting block row $0$, whose blocks are declared and belong to $\Gbot$, or in a correction $C_K$ whose region reaches row $0$, so that $K$ has a block within $\max(\lceil a_0/2\rceil,a_1/2)\le h_s$ rows of row $0$. The same holds at the top. On a (T2) chain, let $\cF_0$ be the last bottom strip family ($b_1$ if there is none) and $\cF_{m+1}$ the first top strip family after it ($b_2$ if there is none); the families $\cF_1,\dots,\cF_m$ between them are \emph{intermediate}. If $\cF_0$ is also a top strip family, it has blocks in both strips; this case is counted with (T1) in Section~\ref{s1:sec:bound}, so we assume $\cF_0\ne\cF_{m+1}$ there. An intermediate family contains no block of the strips and hence, since $g<h_s$, no declared block; its level-1 regions $N_{a_1/2}(K)$ stay in the rows $\ge2$ and its clusters are interior, so (W0) and (W1) apply to all of them. Residual defects lie in unresolved components $K$, whose regions $N_{\lceil a_0/2\rceil}(K)$ contain no check of row $0$ or $H-1$; since $\lceil a_0/2\rceil\ge g+1$, the entry and exit defects of every family on the chain lie in the rows $g+2,\dots,n_y-g-3$, never in a declared row.

For $1\le i\le m$ let $u_i$ and $v_i$ be the checks of $\Omega$ at which the chain enters and leaves $\cF_i$, let $v_0$ be the check at which it leaves $\cF_0$ and $u_{m+1}$ the check at which it enters $\cF_{m+1}$, and let $P_i$ be the path of $\Ctop$ from $v_i$ to $u_{i+1}$.

\begin{lemma}[X, exchange]\label{s1:lem:X}
$\displaystyle\sum_{i=0}^m w(P_i)\le\sum_{i=1}^md(u_i,v_i)+d(v_0,b_1)+d(u_{m+1},b_2)$, where $d(x,b_j)$ is the least weight of a path from $x$ to a half-edge at $b_j$, the half-edge included.
\end{lemma}

\begin{proof}
Remove $P_0,\dots,P_m$ from $\Ctop$, join $u_i$ to $v_i$ by a shortest path for $1\le i\le m$, and join $v_0$ to $b_1$ and $u_{m+1}$ to $b_2$ by shortest paths. The result is again an edge set whose odd checks are $\Omega$, and $\Ctop$ has minimum weight among such sets.
\end{proof}

\subsection{The probability bound}\label{s1:sec:bound}
\subsubsection{Metric facts}\label{s1:sec:metric}
Write $|z|_1$ for the $\ell_1$ norm. Since every edge changes $|\cdot|_1$ by at most $1$ and weighs at least $0.98$, every path between checks $x$ and $y$ weighs at least $0.98\,|x-y|_1$. A monotone lattice path inside the rectangle of checks gives $d(x,y)\le1.02\,|x-y|_1$, and a straight path down to row $0$ followed by a half-edge gives $d(x,b_1)\le1.02\,(y_x+1)$ for a check $x$ in row $y_x$, and similarly at the top. For checks $x,y$ in blocks $c,c'$,
\[
L\,(|c'-c|_1-\nu)\le|x-y|_1\le L\,(|c'-c|_1+\nu),\qquad\nu=2,
\]
so the offset between a check and its block costs at most $\nu$ in units of $L$. Put $\kappa=1.05\ge1.02/0.98$.

\subsubsection{Selection trees}\label{s1:sec:select}
For a cluster $\mathcal C$ and a block of it chosen as its \emph{root}, process the blocks of $\mathcal C$ in breadth-first order for the adjacency at distance at most $a_0$, starting from the root, and \emph{select} a block if it is at distance at least $D$ from every block selected before.

\begin{lemma}\label{s1:lem:select}
(i) The selected blocks are pairwise at distance at least $D$. (ii) Every block of $\mathcal C$ is within distance $D-1$ of a selected block. (iii) Every selected block other than the root has a selected block processed before it at a distance in $[D,A_0]$, $A_0=D-1+a_0$; so the selected blocks form a tree $\tau_{\mathcal C}$ whose steps lie in $S_0=\{v\in\mathbb Z^2:D\le|v|_\infty\le A_0\}$. Selected blocks of distinct clusters are at distance at least $a_0+1\ge D$.
\end{lemma}

\begin{proof}
(i) and (ii) hold by construction. For (iii), a block $b$ other than the root is $a_0$-adjacent to a block $b''$ processed before it, and $b''$ is within $D-1$ of a block $b'$ selected before $b$; then $|b-b'|_\infty\le a_0+D-1=A_0$, and $|b-b'|_\infty\ge D$ because $b$ was selected. The last claim holds because distinct clusters are at distance at least $a_0+1$.
\end{proof}

Hence every set of selected blocks, of one or several clusters, that avoids the declared rows satisfies the hypothesis of $(\mathrm H_\eps)$.

\subsubsection{Generating functions}\label{s1:sec:gf}
Put $A_1=D-1+a_1$, $S_1=\{v\in\mathbb Z^2:D\le|v|_\infty\le A_1\}$, $T_0=|S_0|$, $T_1=|S_1|$ and $\sigma_w=a_1+2-D$. For $\lambda>0$ and $s\ge0$ let
\[
t(v)=e^{\lambda\kappa|v|_1+s\,v_y},\qquad \Tt_0=\sum_{v\in S_0}t(v),\qquad \Tt_1=\sum_{v\in S_1}t(v),
\]
where $v_y$ is the signed row component of $v$. Define
\begin{gather*}
U_0=\eps T_0,\quad \Ut=\eps\Tt_0,\quad \tilde Q=\eps T_0+\frac{\Ut}{1-\Ut},\quad \tilde V=\eps\Tt_1\tilde Q,\quad V_0=\eps T_1\Bigl(\eps T_0+\frac{U_0}{1-U_0}\Bigr),\\
W_0=\frac1{1-\Ut},\qquad B_0=\frac1{1-U_0},\qquad Q_m=\bigl((1-\Ut)^{-2}-1\bigr)B_0+\eps T_0+B_0-1 .
\end{gather*}
For $a,c\ge0$ let $M_{a,c}=\sum_{x:\,|x|_\infty\ge\sigma_w}\bigl(w^{*a}*\mathbf 1_{S_0}^{*c}\bigr)(x)$, where $w=\mathbf 1_{S_0}\,t$ and $*$ is convolution on $\mathbb Z^2$: it counts tree paths with $a$ tilted and then $c$ untilted steps in $S_0$ that end at $\ell_\infty$ distance at least $\sigma_w$. Put
\[
\mathrm{Wit}_{\mathrm{on}}=W_0\sum_{a,c\ge0}\eps^{a+c}M_{a,c},\qquad \mathrm{Wit}_{\mathrm{off}}=\sum_{c\ge1}\eps^cM_{0,c}\big|_{\lambda=s=0},
\]
$\mathrm{off}=(1+\kappa)D\nu$, and
\[
\Phi=e^{\lambda\,\mathrm{off}}\,\eps\,\Bigl[\mathrm{Wit}_{\mathrm{on}}+\frac{Q_m\,\eps T_1\,\mathrm{Wit}_{\mathrm{off}}}{1-V_0}\Bigr](1-\tilde V)^{-2},\qquad
J=\sum_{\Delta\in\mathbb Z^2,\,|\Delta|_\infty\ge\sigma_w}e^{-\lambda|\Delta|_1+s\Delta_y},\qquad r=J\,\Phi .
\]
$J$ is finite if and only if $s<\lambda$. For the spanning case let $T_1(s)=\sum_{v\in S_1}e^{sv_y}$, $U_0(s)=\eps\sum_{v\in S_0}e^{sv_y}$ and
\[
V_1(s)=\eps T_1(s)\Bigl(\eps T_0+\frac{U_0(s)}{1-U_0(s)}\Bigr).
\]

\subsubsection{The theorem}
\begin{theorem}\label{s1:thm:main}
Let $L\ge2$, $0\le R<\tfrac32L$, $D=4+\lfloor2R/L\rfloor$, $a_0\ge D-1$, and let $a_1$ be even with $a_1\ge a_0$ and $a_1\ge2D-2$; put $h_s=a_1/2+1$ and $H_0=2h_s+A_1+1=2a_1+D+2$. Assume $(\mathrm H_\eps)$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If $V_1(0)<0.9$, then with $s_1=\sup\{s\ge0:V_1(s)\le0.9,\ U_0(s)\le0.9\}$,
\[
\Pr(\mathrm{T1},\text{ or (T2) with }\cF_0=\cF_{m+1})\le C_1\,n_x\,e^{-s_1(n_y-H_0)},\qquad C_1=\frac{(h_s+1)\,W_1\,(1+\eps T_1(s_1)W_1)}{1-V_1(s_1)},
\]
where $W_1=1/(1-U_0(s_1))$.
\item If at some $0\le s<\lambda$ we have $\Ut<1$, $\tilde V<1$, $V_0<1$ and $r<1$, then
\[
\Pr(\mathrm{T2},\ \cF_0\ne\cF_{m+1})\le C_2\,n_x\,e^{-s(n_y-H_0)},\qquad C_2=\frac{4(h_s+1)\,G_{\mathrm{bot}}\,J\,E_{\mathrm{top}}\,e^{\lambda c_{\mathrm{ends}}}}{1-r},
\]
where $G_{\mathrm{bot}}=W_0/(1-\tilde V)$, $E_{\mathrm{top}}=\eps W_0(1+\eps\Tt_1W_0)/(1-\tilde V)$ and $c_{\mathrm{ends}}=D\nu+\kappa D\nu+\kappa\nu+\kappa(2h_s+A_1)+2.04\,\kappa/L$.
\end{enumerate}
Consequently, the failure probability of the decoder on $\mathcal P_{n_yL+1,n_xL}$ is at most $C_1n_xe^{-s_1(n_y-H_0)}+C_2n_xe^{-s_2(n_y-H_0)}$ with $s_2=s$.
\end{theorem}

This is Theorem~\ref{thm:cert} with explicit constants; the constants depend on $L$ only through the last term of $c_{\mathrm{ends}}$, which decreases in $L$. The rest of this section proves it. Throughout, a \emph{configuration} is an error $E$, and every sum over block tuples counts each tuple once; tuples that cannot arise only add nonnegative terms.

\subsubsection{Routes through a family}\label{s1:sec:routes}
Fix a family $\cF$ of a (T2) chain, with entry check $u$ and exit check $v$ (for $\cF_0$ only an exit, for $\cF_{m+1}$ only an entry). Join two clusters of $\cF$ if some level-1 component has odd level-0 components $o$ in one and $o'$ in the other at distance at most $a_1$. This graph on the clusters of $\cF$ is connected, because each level-1 component is $a_1$-connected and each odd level-0 component lies in one cluster. Take a simple path $c_0=\mathcal C(u),\dots,c_t=\mathcal C(v)$ in it, where $\mathcal C(x)$ is the cluster containing $\beta(x)$, and for each step a pair $(o,o')$ at distance at most $a_1$ with blocks $b_o\in o$ and $b_{o'}\in o'$ at distance at most $a_1$. Root $c_0$ at $\beta(u)$ and $c_{j+1}$ at $b_{o'}$, and select blocks as in Lemma~\ref{s1:lem:select}. The \emph{route} of $\cF$ is the sequence of selected blocks formed by the tree path in $c_j$ from its root to the selected block $s_j$ that covers $b_o$ (in-cluster steps in $S_0$), the \emph{link} $s_j\to\mathrm{root}(c_{j+1})$, and so on, ending in $c_t$ with the tree path from its root to the selected block $\sigma(\cF)$ that covers $\beta(v)$. A link has length at least $a_0+1\ge D$ (the clusters are distinct) and at most $(D-1)+a_1=A_1$, so its step lies in $S_1$.

\emph{Leaves.} Every root is a block of an odd level-0 component: $\beta(u)$ by (R), and $b_{o'}$ because $o'$ belongs to a level-1 component. In an interior cluster, by (W0) and Lemma~\ref{s1:lem:select}(ii) the cluster has at least two selected blocks. For every route cluster whose route part is its root alone, other than the cluster $\mathcal C^*$ below, add one tree neighbour of the root (a \emph{leaf}, with displacement in $S_0$, not on the route).

\emph{Witness.} Let $K_j$ and $K'_j$ be the level-1 components of the links that enter and leave $c_j$, with $K_0=K(u)$ and $K'_t=K(v)$, the level-1 components of $u$ and $v$.
\begin{itemize}[leftmargin=2em]
\item[($\alpha$)] If $K_j\ne K'_j$ for some $j$, put $\mathcal C^*=c_j$ and $e^*=\mathrm{root}(c_j)$, a block of $K_j$. The block $b_o$ of the leaving link (or $\beta(v)$ if $j=t$) belongs to $K'_j$, so it is at distance at least $a_1+1$ from $e^*$, and the selected block $b'$ that covers it satisfies $|b'-e^*|_\infty\ge a_1+1-(D-1)=\sigma_w$.
\item[($\alpha'$)] Otherwise every link belongs to $K=K(u)=K(v)$, which is odd because it carries the residual check $u$, and by (W1) a cluster $\mathcal C^*$ meeting $K$ contains a block of a level-1 component $K'\ne K$. If $\mathcal C^*$ is a route cluster, its root $e^*$ is a block of $K$, and the selected block $b'$ covering the block of $K'$ satisfies $|b'-e^*|_\infty\ge\sigma_w$.
\item[($\beta$)] If $\mathcal C^*$ is not a route cluster, follow a chain of odd level-0 components of $K$ from a route cluster $\mathcal C_x$ to $\mathcal C^*$, shortened so that the clusters after $\mathcal C_x$ are distinct and off the route, and root each of them at the block reached by the link into it (an \emph{excursion}); again $e^*=\mathrm{root}(\mathcal C^*)$ is a block of $K$ and $|b'-e^*|_\infty\ge\sigma_w$.
\end{itemize}
In all cases the tree path $\pi$ in $\mathcal C^*$ from $e^*$ to $b'$ has at least one step, so $\mathcal C^*$ needs no leaf. The \emph{skeleton} of $\cF$ consists of the route, the leaves, $\pi$ and, in case ($\beta$), the excursion: the tree path in $\mathcal C_x$ from a route block to the start of the first excursion link, the excursion links, and the excursion clusters with their own leaves. All skeleton blocks are distinct selected blocks, so by Lemma~\ref{s1:lem:select} and $(\mathrm H_\eps)$ the probability that all of them are bad is at most $\eps$ to the number of them. (The skeleton of an intermediate family contains no declared block.)

\subsubsection{Proof of part (a)}
Let $\cF$ be a family with blocks in both strips; this covers (T1), where some $Y_\cF$ has odd degree at $b_1$ and at $b_2$, and the case $\cF_0=\cF_{m+1}$. Take, as in Section~\ref{s1:sec:routes}, a route through the clusters of $\cF$ from a block in $\Sbot$ or in a declared bottom row to a block in $\Stop$ or in a declared top row, with leaves on the link-entered clusters. If $\cF$ contains $\Gbot$, choose the route to start at a declared block of $\Gbot$; this is possible because the graph on the clusters of $\cF$ is connected, and then the route, a simple path in that graph, never returns to $\Gbot$. Cut it at the last block $b_s$ that lies in $\Sbot$ or in a declared row and at the first later block that lies in $\Stop$ or in a declared row; the counted part runs from $b_s$ to the block $b_e$ before that cut. There are at most $(h_s+1)\,n_x$ choices for $b_s$, which is not counted with a factor $\eps$; every later route block and every leaf is bad, selected and not declared. Every later link enters an interior cluster, which has (W0), except possibly one link into the non-declared part of $\Gtop$, whose target may lack (W0). The block $b_e$ is within $A_1$ rows of a block of $\Stop$ or of a declared row, so the signed row progress from $b_s$ to $b_e$ is at least $(n_y-1-h_s-A_1)-h_s=n_y-H_0$. Multiplying the indicator by $e^{s(\text{progress}-(n_y-H_0))}\ge1$ and distributing $e^{s\,\text{progress}}$ over the steps gives, summed over all counted routes,
\[
(h_s+1)\,n_x\cdot W_1\cdot\sum_{k\ge0}V_1(s)^k\cdot(1+\eps T_1(s)W_1)\cdot e^{-s(n_y-H_0)},
\]
since the in-cluster steps from $b_s$ contribute $\sum_kU_0(s)^k=W_1$, each link into an interior cluster contributes $\eps T_1(s)$ times $\eps T_0$ (root with a leaf, the route staying at the root) plus $U_0(s)/(1-U_0(s))$ (one or more route steps), which is $V_1(s)$, and the one exceptional link contributes at most $1+\eps T_1(s)W_1$. At $s=s_1$ this is $C_1n_xe^{-s_1(n_y-H_0)}$.

\subsubsection{The counting lemma for intermediate families}
\begin{lemma}\label{s1:lem:T2}
Let $\cF_1,\dots,\cF_m$ be the intermediate families of a (T2) chain, $D'_i=\mathrm{root}(\cF_{i+1})-\sigma(\cF_i)$ the jump displacements ($0\le i\le m$, with $\sigma(\cF_0)$ the block of $\cF_0$'s route that covers $\beta(v_0)$) and $R_i=\sigma(\cF_i)-\mathrm{root}(\cF_i)$ the route displacements ($1\le i\le m$). Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $|D'_i|_\infty\ge\sigma_w$ for every jump;
\item $\sum_{i=0}^m|D'_i|_1\le\kappa\sum_{i=1}^m|R_i|_1+m\,\mathrm{off}+c_{\mathrm{ends}}+\kappa\,\rho_{\mathrm{bot}}+\kappa\,\rho_{\mathrm{top}}$, where $\rho_{\mathrm{bot}}$ and $\rho_{\mathrm{top}}$ are the $\ell_1$ lengths, in blocks, of the end routes of Section~\ref{s1:sec:ends};
\item summed over all skeletons of $\cF_1,\dots,\cF_m$ and all landing roots, with the weight $\eps$ per skeleton block, $e^{\lambda\kappa|v|_1+sv_y}$ per route step $v$, and $e^{-\lambda|D'|_1+sD'_y}$ per jump, each intermediate family contributes at most $\Phi$ and each jump at most $J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By (R), $v_i$ and $u_{i+1}$ lie in odd level-0 components of odd level-1 components, in $\cF_i$ and $\cF_{i+1}$; a level-1 component lies in one family, so these level-1 components differ, and blocks of different level-1 components are at distance at least $a_1+1$. Since $|\sigma(\cF_i)-\beta(v_i)|_\infty\le D-1$, we get $|D'_i|_\infty\ge a_1+1-(D-1)=\sigma_w$.

(ii) By Section~\ref{s1:sec:metric}, the path $P_i$ weighs at least $0.98\,L\,(|D'_i|_1-D\nu)$: the root of $\cF_{i+1}$ is $\beta(u_{i+1})$, and $\sigma(\cF_i)$ is within $D-1$ of $\beta(v_i)$, which costs $(D-1)\nu$, plus $\nu$ for the offsets of the checks in their blocks. Likewise $d(u_i,v_i)\le1.02\,L\,(|R_i|_1+D\nu)$. Inserting these and the end bounds of Section~\ref{s1:sec:ends} into Lemma~\ref{s1:lem:X} and dividing by $0.98\,L$ gives (ii), since $1.02/0.98\le\kappa$ and $\mathrm{off}=(1+\kappa)D\nu$.

(iii) For every configuration in (T2) choose one skeleton for each intermediate family as in Section~\ref{s1:sec:routes}. On that configuration (ii) holds for the data of the chosen skeletons, so
\[
1\le\exp\Bigl(\lambda\Bigl(\kappa\sum_i|R_i|_1+m\,\mathrm{off}+c_{\mathrm{ends}}+\kappa\rho_{\mathrm{bot}}+\kappa\rho_{\mathrm{top}}-\sum_i|D'_i|_1\Bigr)\Bigr),
\]
and $|R_i|_1$ is at most the sum of the $\ell_1$ norms of the route steps of $\cF_i$. The signed row progress of the block path from $b_s$ to $b_e$ (Section~\ref{s1:sec:ends}) is the sum of the row components of all route steps and jumps, in-block offsets telescoping, and it is at least $n_y-H_0$; so also $1\le e^{s(\text{progress}-(n_y-H_0))}$. Taking expectations and the union over skeletons, the probability is at most the sum, over all skeleton tuples, of the product of these factors and $\eps$ per skeleton block. The sum factorizes. Per jump, the landing root of $\cF_{i+1}$ ranges over the $\Delta=D'_i$ with $|\Delta|_\infty\ge\sigma_w$: factor $J$. Per family in cases ($\alpha$), ($\alpha'$): the route clusters $c_0,\dots,c_t$, one of which is $\mathcal C^*$. Each link contributes $\eps\Tt_1$ (its target block and its tilted step), and each route cluster other than $\mathcal C^*$ contributes $\tilde Q$: either the root with a leaf ($\eps T_0$, the route staying at the root) or $k\ge1$ tilted route steps ($\Ut^k$). $\mathcal C^*$ contributes $\mathrm{Wit}_{\mathrm{on}}$: its route part from $e^*$ shares an initial segment of $a$ tilted steps with $\pi$, $\pi$ continues with $c$ untilted steps and ends at distance at least $\sigma_w$ from $e^*$ (the count $M_{a,c}$), and the rest of the route part from the branching block contributes $W_0$. The position of $\mathcal C^*$ among the $t+1$ route clusters gives $\sum_t(t+1)\tilde V^t=(1-\tilde V)^{-2}$, and the landing root gives $\eps$. In case ($\beta$), the marked route cluster $\mathcal C_x$ contributes $Q_m$: a route part with $k\ge1$ steps, $k+1$ choices of the branching block and the excursion's in-cluster walk ($B_0$), or the root with a leaf and an empty excursion walk ($\eps T_0$), or a non-empty excursion walk from the root ($B_0-1$); the excursion links are untilted ($\eps T_1$ each), the excursion clusters contribute $\sum_jV_0^j=(1-V_0)^{-1}$, and $\mathcal C^*$ contributes $\mathrm{Wit}_{\mathrm{off}}$ through $\pi$ from its root. Together with $e^{\lambda\,\mathrm{off}}$ per family this gives at most $\Phi$ per intermediate family.
\end{proof}

\subsubsection{The ends, and proof of part (b)}\label{s1:sec:ends}
Assume $\cF_0\ne\cF_{m+1}$, and first that both are strip families.

\emph{Bottom end.} Choose a route in $\cF_0$ that ends at the selected block $\sigma(\cF_0)$ covering $\beta(v_0)$ and that starts in a declared row of $\Gbot$, if $\cF_0$ contains $\Gbot$ (the tree path of $\Gbot$ from a declared block, then links into interior clusters; the route never returns to $\Gbot$), and otherwise at a block of $\Sbot$. Let $b_s$ be the last block of the route that is declared or lies in $\Sbot$. There are at most $(h_s+1)\,n_x$ positions for $b_s$, each with weight at most $1$; every later route block has its factor $\eps$, and every later link enters an interior cluster, which has (W0). The route from $b_s$ therefore contributes at most $G_{\mathrm{bot}}=W_0/(1-\tilde V)$. Its length $\rho_{\mathrm{bot}}=|\sigma(\cF_0)-b_s|_1$ enters (ii) above through
\[
d(v_0,b_1)\le1.02\,L\,\bigl(\rho_{\mathrm{bot}}+D\nu\bigr)+1.02\,\bigl(h_sL+1.02\bigr),
\]
a path from $v_0$ to a check of $b_s$, then straight down at most $h_sL$ rows, then a half-edge of weight at most $1.02$. Divided by $0.98\,L$, with $1.02/0.98\le\kappa$, the last term gives $\kappa h_s+1.02\,\kappa/L$; the two ends together give the term $2.04\,\kappa/L$ of $c_{\mathrm{ends}}$.

\emph{Top end.} The route of $\cF_{m+1}$ starts at the landing root $\beta(u_{m+1})$, which has its factor $\eps$ (it is never declared), and stops before the first block that is declared or lies in $\Stop$; let $b_e$ be its last block. It may enter the non-declared part of $\Gtop$ once by a link whose target lacks (W0), with weight $\eps\Tt_1$ instead of $\tilde V$, and then continues by in-cluster steps; so it contributes at most $E_{\mathrm{top}}=\eps W_0(1+\eps\Tt_1W_0)/(1-\tilde V)$. Both of its ends are selected blocks, and $b_e$ lies within $h_s+A_1$ block rows of the top row, so with $\rho_{\mathrm{top}}=|b_e-\beta(u_{m+1})|_1$,
\[
d(u_{m+1},b_2)\le1.02\,L\,\bigl(\rho_{\mathrm{top}}+\nu\bigr)+1.02\,\bigl((h_s+A_1)L+1.02\bigr).
\]

\emph{Assembly.} The chain from $\cF_0$ to $\cF_{m+1}$ has $m$ intermediate families and $m+1$ jumps; the extra jump adds $D\nu$ in (ii). Adding the two end bounds, divided by $0.98\,L$, gives the constant $c_{\mathrm{ends}}=D\nu+\kappa D\nu+\kappa\nu+\kappa(2h_s+A_1)+2.04\,\kappa/L$ of the theorem. The signed row progress from $b_s$ (row at most $h_s$) to $b_e$ (row at least $n_y-1-h_s-A_1$) is at least $n_y-H_0$. By Lemma~\ref{s1:lem:T2}(iii), the probability of a (T2) chain with strip families at both ends is at most
\[
(h_s+1)\,n_x\cdot G_{\mathrm{bot}}\cdot J\sum_{m\ge0}r^m\cdot E_{\mathrm{top}}\cdot e^{\lambda c_{\mathrm{ends}}}\cdot e^{-s(n_y-H_0)} .
\]
If $\cF_0=b_1$ or $\cF_{m+1}=b_2$, the chain starts or ends with a path of $\Ctop$ to the boundary. The landing sum of such a boundary match over the $n_x$ block columns is dominated by the corresponding strip factor $(h_s+1)\,n_x\,G_{\mathrm{bot}}\,J$, respectively $J\,E_{\mathrm{top}}$, and a factor $4$ covers the four variants. With $\sum_mr^m=(1-r)^{-1}$ this is $C_2\,n_x\,e^{-s(n_y-H_0)}$. This proves part (b), and with part (a) and Lemma~\ref{s1:lem:C} the theorem.

\subsection{Evaluation of the constants}\label{s1:sec:numbers}
\paragraph{Method.} All counts are exact integers: $T_0$, $T_1$ and the sums over $S_0$ and $S_1$ are finite sums. The witness counts $M_{a,c}$ for $a+c\le9$ are computed by discrete Fourier convolution on a grid large enough that no wrap-around occurs, which reproduces the direct convolution up to rounding; the remaining terms with $a+c\ge10$ are bounded by the sum over all walks, $\sum_{n\ge10}\sum_{a=0}^n\Ut^{\,a}U_0^{\,n-a}$. The landing sum has the closed form
\[
J=\frac{1+x}{1-x}\Bigl(1+\frac{y_+}{1-y_+}+\frac{y_-}{1-y_-}\Bigr)-\sum_{|\Delta|_\infty<\sigma_w}e^{-\lambda|\Delta|_1+s\Delta_y},\qquad x=e^{-\lambda},\ y_\pm=e^{-(\lambda\mp s)},
\]
valid for $s<\lambda$. In the numerical evaluation the offset is taken as $\mathrm{off}+\kappa/2$, which only increases $r$. For given $\eps$, the rate $s$ of part (b) is the largest $s$ (by bisection) for which $\min_\lambda r(\lambda,s)\le0.9$ over a geometric grid of $\lambda$, possibly multiplied by a fixed fraction in $\{1,0.9,0.8,0.7,0.6\}$ chosen to minimize the code size at which the bound drops below $0.1$; then $\lambda$ is the minimizer at that $s$. The rate $s_1$ of part (a) is found by bisection. All arithmetic is in double precision. The stated constants are rounded: rates down, prefactors up, so that the stated bound is implied by the computed one.

\paragraph{Convergence limits.} For $D=6$, $a_0=5$, $a_1=16$ and $\kappa=1.05$, one has $T_0=320$, $T_1=1728$, $\sigma_w=12$, $h_s=9$ and $H_0=40$. The spanning term converges ($V_1(0)\le0.9$) for $\eps\le8.301\times10^{-4}$, and the chain term ($\min_\lambda r(\lambda,0)\le0.9$) for $\eps\le3.982\times10^{-4}$. For comparison, with $D=5$, $a_0=4$ and $a_1=12$, which serve window radii $\tfrac12L\le R<L$, the two limits are $1.341\times10^{-3}$ and $6.176\times10^{-4}$.

\paragraph{The levels of the certificates.} The bulk levels of the certificates of Section~\ref{sec:cert-exp}, $3.29\times10^{-4}$ and $3.62\times10^{-4}$, lie below both limits, but their edge levels, $9.87\times10^{-4}$ and $1.7376\times10^{-3}$, lie above them. So Theorem~\ref{s1:thm:main} with $\eps$ the largest level does not apply to them, and they rest on the type-dependent hypothesis of Section~\ref{s1:sec:typed}. Version~5 of this paper evaluated Theorem~\ref{s1:thm:main} at the single level $3.29\times10^{-4}$ of its certificate at $p=0.103$.

\subsection{Type-dependent levels}\label{s1:sec:typed}
The certificates of Section~\ref{sec:cert-exp} assume $(\mathrm H_{\eps,\kappa_e})$ of Section~\ref{sec:cert-lemma}, with $\kappa_e=3$ at $p=0.104$ and $\kappa_e=4.8$ at $p=0.105$: a block in one of the $2g+2$ edge columns $0,\dots,g$ and $n_x-g-1,\dots,n_x-1$ is bad with probability at most $\kappa_e\eps$, and a block in any other column with probability at most $\eps$. This section describes how the proof of Theorem~\ref{s1:thm:main} changes under this hypothesis, and it gives the constants. It is not a complete proof: the complete proof of this case, in the two instances used, is the Lean development (Section~\ref{sec:lean-ml}). A written proof is planned for a later version of this paper.

\paragraph{What is unchanged.} Sections~\ref{s1:sec:events} and~\ref{s1:sec:det} do not involve the levels, and neither do the metric facts and the selection trees of Section~\ref{s1:sec:bound}. The families, the failure paths (T1) and (T2), the witnesses, the routes and skeletons, and the exchange bound of Lemma~\ref{s1:lem:X} are as stated. In Lean every counted block pays the level $\eps(c)$ of its own column, and $(\mathrm H_{\eps,\kappa_e})$ follows from the bounds on the reference blocks by the independence of separated blocks, as in Lemma~\ref{s1:lem:dep}; the probability bounds then hold with the product of the levels of the counted blocks in place of $\eps$ to their number. The levels enter only through the weights described next.

\paragraph{Families.} The sums that bound the witness walks and the families (Section~\ref{s1:sec:gf}) weigh each next block by its own level, so their values depend on the column of the current block. Lean tabulates these values by the \emph{class} of a column, the pair of its block distances to the two smooth sides, each capped at $50$ ($2{,}601$ classes; at $p=0.104$ the cap is $30$), and the kernel checks the one-step inequalities of the tables at every column of every code with $D=6$. The result bounds the families of a given root by a value that depends only on the class of the column of the root.

\paragraph{Chains.} A chain composes jumps with the families at their landing roots. In part (b) of Theorem~\ref{s1:thm:main} the factor of a family and the landing sum of a jump combine into the single number $r=J\Phi$; with type-dependent levels this is replaced by a transfer bound in which the column of the landing root carries the weight $w(x)=\eps(x)\,\varphi(x)$, where $\varphi(x)$ is the family factor of a root of class $x$. The landing sums satisfy, at every exit block of every code, $\sum_eJ(c,e)\,w(x_e)\le J_{\mathrm{bd}}\,\eps\,\varphi_{\mathrm{bulk}}$, the value in the bulk, where $J_{\mathrm{bd}}$ bounds the landing sum and $\varphi_{\mathrm{bulk}}$ is the family factor of the bulk class. Near a side the landing columns carry the larger level $\kappa_e\eps$, but the inequality still closes at the bulk value, because the side of the code cuts off part of the landing mass. The kernel checks this row by row for codes with fewer than $100$ block columns, and for wider codes by inequalities at exit blocks within $60$ columns of a side and a tail bound for exit blocks $61$ or more columns from both sides. With the tilt this gives $Kw\le rw$ for the transfer matrix $K$ indexed by columns, with $r=J_{\mathrm{bd}}\,e^{\lambda\,\mathrm{off}}\,\eps\,\varphi_{\mathrm{bulk}}$: at $p=0.105$, $r=0.9071$, and $r_1=0.9592$ for the exempt first jump of a chain that starts next to the boundary vertex $b_1$, whose landing sum is bounded by a larger constant $J_{\mathrm{Fbd}}$. This is the binding condition for convergence: $r<1$ must hold with the edge columns at the level $\kappa_e\eps$. The factor $\kappa_e$ also enters the tables of the families and of the routes, whose inequalities must close as well. The tails of the chains then weigh at most a number $B$ with $\mathrm{top}+rB\le B$, where $\mathrm{top}$ bounds the end of a chain, the top routes with any ending. The count of part (b) is at most $n_x\,(10\,P_A\,B+\mathrm{top}'+r_1B)\,e^{61.35\lambda}\,e^{-0.015(n_y-40)}$, and the bracket splits by where the chain starts. The term $10\,P_A\,B$ covers the ten rows of the bottom strip, with $P_A$ the largest weight of the bottom routes from a start block there. The term $\mathrm{top}'+r_1B$ covers the chains that start next to $b_1$: $\mathrm{top}'$, the bound $\mathrm{top}$ with $J_{\mathrm{Fbd}}$, covers an exempt first jump that leads directly to the end, and $r_1B$ one that leads to a tail. At $p=0.105$, with $\lambda=0.028$, $P_A=2.5831$ and $B=892.5$, the bracket is $23{,}993.9$ and $e^{61.35\lambda}\le5.5723$, which gives $133{,}701$ and $C_2=1.34\times10^{5}$. At $p=0.104$, with $\lambda=0.03$, $r=0.7697$, $r_1=0.8225$, $P_A=1.9052$ and $B=322.2$, the bracket is $6478.3$ and $e^{61.35\lambda}\le6.2997$, which gives $C_2=4.09\times10^{4}$.

\paragraph{Spanning families.} In part (a), Lean bounds the probability by a count of \emph{routes}, words of a grammar with three states, in place of the series $V_1(s)$ of Theorem~\ref{s1:thm:main}. A route starts in one of the $h_s+1=10$ bottom rows of blocks and climbs to the top, so at most $10\,n_x$ start blocks contribute, and each route pays $e^{-0.1(n_y-40)}$. At a single level the weights $\alpha$, $\beta$, $\gamma$ of the routes from a start block in the three states satisfy
\[
1+u_0\alpha+u_1\beta\le\alpha,\qquad 1+u_0\alpha+l_0\gamma\le\beta,\qquad 1+u_1\beta\le\gamma,
\]
where $u_0=U_0(s)$ and $u_1=\eps T_1(s)$ are the tilted sums over one step inside a cluster and over one link, and $l_0=\eps T_0$ is the sum over a leaf (Section~\ref{s1:sec:gf}); then $C_1=\lceil10\alpha\rceil$. The least solution is $\alpha=W_1(1+\eps T_1(s))/(1-V_1(s))$, whereas part (a) of Theorem~\ref{s1:thm:main} has $C_1=(h_s+1)\,W_1(1+\eps T_1(s_1)W_1)/(1-V_1(s_1))$; the extra factor $W_1$ on the link term is the whole difference. At the single level $3.29\times10^{-4}$ of version~5 and $s_1=0.10$, the count gives $10\alpha=35.27$, so $C_1=36$, where Theorem~\ref{s1:thm:main} gives $38.13$, which version~5 rounded up to $38.2$. With type-dependent levels a step to a block $b$ weighs $\eps(b)\,e^{0.1\,\Delta y}$, where $\Delta y$ is the gain in rows, and $\alpha$, $\beta$, $\gamma$ become tables over the classes of columns, whose one-step inequalities the kernel checks at every class; then $C_1=\lceil10\max\alpha\rceil$. At $p=0.105$ the table of $\alpha$ ranges from $4.207$ in the bulk class, close to the single-level value $4.163$ at $3.62\times10^{-4}$ (a single level would give $C_1=\lceil41.63\rceil=42$), to $5.851$ near the sides, where the first counted blocks carry $\kappa_e\eps$, so $C_1=\lceil58.51\rceil=59$. At $p=0.104$ the largest value is $3.917$, and $C_1=40$.

\paragraph{Ends.} The Lean proof applies the exchange bound of Lemma~\ref{s1:lem:X} in units of blocks, as $\sum_{i=0}^m|D'_i|_1\le\kappa\sum_{i=1}^m|R_i|_1+2D(m+1)+2D\kappa m+\kappa(y_{\mathrm{bot}}+D)+\kappa(n_y-y_{\mathrm{top}})+c_H$, where $y_{\mathrm{bot}}$ is the row at which the route of the bottom end stops, $y_{\mathrm{top}}$ the row of the landing root of the top end, and $c_H$ the cost of the two half-edges of the path in the same units, $c_H\le2\cdot1.02/(0.98\,L)$, since each half-edge weighs at most $1.02$ and every edge at least $0.98$. It moves the terms of each family into the weight of the family, as the factor $e^{\lambda\,\mathrm{off}}$ does in Lemma~\ref{s1:lem:T2}, and the climb of each end into the tilted weights of its own route. What remains is the constant
\[
2D+\kappa(h_s+D)+\kappa(h_s+A_1+1)+1.05 .
\]
Its parts are: the one term $2D$ of $2D(m+1)$ that belongs to no family; at the bottom, $\kappa(b_0+D)\le\kappa(h_s+D)$, where $b_0\le h_s$ is the start row of the bottom route, whose climb from $b_0$ to $y_{\mathrm{bot}}$ is paid by the route's weights; at the top, $\kappa(h_s+A_1+1)$, since $n_y\le y_{\mathrm{end}}+1+h_s+A_1$ for the last row $y_{\mathrm{end}}$ of the top route, whose climb from $y_{\mathrm{top}}$ to $y_{\mathrm{end}}$ is paid by the route's weights; and $1.05$, since $1.05\ge2\cdot1.02/1.96\ge c_H$ for every $L\ge2$. For $D=6$, $a_1=16$ and $\kappa=1.05$ this is $12+15.75+32.55+1.05=61.35$, which enters $C_2$ through the factor $e^{61.35\lambda}$ above. It is smaller than the constant $c_{\mathrm{ends}}$ of Theorem~\ref{s1:thm:main}: measured in blocks, the two end checks cost $\kappa D$ at the bottom and $\kappa$ at the top, whereas $c_{\mathrm{ends}}$ charges $\kappa D\nu$ and $\kappa\nu$ for their offsets within their blocks. The half-edge term is bounded by $1.05$ (its value at $L=2$ is about $1.041$), so that the bound holds for every $L\ge2$; $c_{\mathrm{ends}}$ has $2.04\,\kappa/L$ instead. In all, $c_{\mathrm{ends}}=67.65+2.142/L$, which exceeds $61.35$ for every $L$.

\paragraph{Evaluation.} Table~\ref{s1:tab:typed} gives the constants. In Lean the levels lie on a grid of $10^{-6}$: the edge level at $p=0.105$ is rounded up to $1738\times10^{-6}$, so the bound is proved under the hypothesis with the factor $869/181\ge4.8$, and a lemma of monotonicity in $\kappa_e$ shows that the hypothesis with the factor $4.8$ implies it. Programs outside Lean generate the tables of the bounds, and the kernel checks every inequality in them in exact integer arithmetic, so the programs need not be trusted. The evaluations at the observed levels $\hat\eps_b$ of Remark~\ref{rem:sharper} and Section~\ref{sec:cert-exp} run the same programs at these levels rounded up to the grid, outside Lean; every bound in the chain of the proof is nondecreasing in the levels.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lllrrl@{}}
\toprule
certificate & levels & $\kappa_e$ & $C_1$ & $C_2$ & checked by \\
\midrule
$p=0.104$, registered & $3.29\times10^{-4}$ & $3$ & $40$ & $4.09\times10^{4}$ & Lean \\
$p=0.104$, observed & $\hat\eps_b=3.1042\times10^{-4}$ & $3$ & $37$ & $1.98\times10^{4}$ & numerical \\
$p=0.105$, registered & $3.62\times10^{-4}$ & $4.8$ & $59$ & $1.34\times10^{5}$ & Lean \\
$p=0.105$, observed & $\hat\eps_b=3.6165\times10^{-4}$ & $4.8$ & $59$ & $1.34\times10^{5}$ & numerical \\
\bottomrule
\end{tabular}
\caption{The constants of the bound $C_1n_xe^{-0.1(n_y-40)}+C_2n_xe^{-0.015(n_y-40)}$ under $(\mathrm H_{\eps,\kappa_e})$, with $D=6$, $a_0=5$, $a_1=16$, $n_x\ge6$ and $n_y\ge41$, for every $L\ge2$. The levels are those of the bulk type; the edge types have $\kappa_e$ times more. The rows ``observed'' are the evaluations at the level $\hat\eps_b$ certified by the observed counts. At $p=0.104$ this evaluation recomputes the chain of the proof; with the slightly coarser rounding of some intermediate bounds in the Lean chain, its $C_2$ would be at most $1.99\times10^{4}$.}
\label{s1:tab:typed}
\end{table}

\subsection{Remarks on the proof}\label{s1:sec:remarks}
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item The proof never uses that the window corrections are optimal or that stage~1 uses a particular weight; this is why one certificate of stage-1 events serves every admissible $a_1$.
\item Lemma~\ref{s1:lem:A} uses that every edge changes each coordinate by at most one; this is where the square lattice enters.
\item The later stages enter only through Lemma~\ref{s1:lem:X} and the metric facts of Section~\ref{s1:sec:metric}, that is, through the weight bounds $0.98\le w_e\le1.02$.
\item The declared rows and the strips make the end families explicit: residual defects never lie in a declared row, so no landing sum over declared rows is needed.
\end{enumerate}

\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{AH04}
C.~Amoruso and A.~K. Hartmann, \emph{Domain-wall energies and magnetization of
  the two-dimensional random-bond {I}sing model}, Phys. Rev. B \textbf{70}
  (2004), 134425.

\bibitem{BBW05}
Paul Balister, B{\'e}la Bollob{\'a}s, and Mark Walters, \emph{Continuum
  percolation with steps in the square or the disc}, Random Structures
  Algorithms \textbf{26} (2005), 392--403.

\bibitem{Ber82}
Roger~L. Berger, \emph{Multiparameter hypothesis testing and acceptance
  sampling}, Technometrics \textbf{24} (1982), 295--300.

\bibitem{BH11}
Sergey Bravyi and Jeongwan Haah, \emph{Analytic and numerical demonstration of
  quantum self-correction in the {3D} {C}ubic {C}ode}, 2011, arXiv:1112.3252.

\bibitem{CP34}
C.~J. Clopper and E.~S. Pearson, \emph{The use of confidence or fiducial limits
  illustrated in the case of the binomial}, Biometrika \textbf{26} (1934),
  404--413.

\bibitem{Cou22}
Olivier Couronn{\'e}, \emph{New upper bound for the connective constant for
  square-lattice self-avoiding walks}, J. Stat. Phys. \textbf{192} (2025), 153.

\bibitem{dMU21}
Leonardo de~Moura and Sebastian Ullrich, \emph{The {L}ean 4 theorem prover and
  programming language}, Automated Deduction -- {CADE} 28, Lecture Notes in
  Comput. Sci., Springer, 2021, pp.~625--635.

\bibitem{DKLP02}
Eric Dennis, Alexei Kitaev, Andrew Landahl, and John Preskill,
  \emph{Topological quantum memory}, J. Math. Phys. \textbf{43} (2002),
  4452--4505.

\bibitem{DKP15}
Ilya Dumer, Alexey~A. Kovalev, and Leonid~P. Pryadko, \emph{Thresholds for
  correcting errors, erasures, and faulty syndrome measurements in degenerate
  quantum codes}, Phys. Rev. Lett. \textbf{115} (2015), 050502.

\bibitem{Edm65}
Jack Edmonds, \emph{Paths, trees, and flowers}, Canad. J. Math. \textbf{17}
  (1965), 449--467.

\bibitem{Fis61}
Michael~E. Fisher, \emph{Statistical mechanics of dimers on a plane lattice},
  Phys. Rev. \textbf{124} (1961), 1664--1672.

\bibitem{Fow12}
Austin~G. Fowler, \emph{Proof of finite surface code threshold for matching},
  Phys. Rev. Lett. \textbf{109} (2012), 180502.

\bibitem{GS22}
Christophe Garban and Thomas Spencer, \emph{Continuous symmetry breaking along
  the {N}ishimori line}, J. Math. Phys. \textbf{63} (2022), 093302.

\bibitem{Geo73}
Alan George, \emph{Nested dissection of a regular finite element mesh}, SIAM J.
  Numer. Anal. \textbf{10} (1973), no.~2, 345--363.

\bibitem{Hig22}
Oscar Higgott, \emph{{PyMatching}: a {P}ython package for decoding quantum
  codes with minimum-weight perfect matching}, ACM Trans. Quantum Comput.
  \textbf{3} (2022), no.~3, 1--16.

\bibitem{HG25}
Oscar Higgott and Craig Gidney, \emph{Sparse {B}lossom: correcting a million
  errors per core second with minimum-weight matching}, Quantum \textbf{9}
  (2025), 1600.

\bibitem{HM82}
T.~Horiguchi and T.~Morita, \emph{Existence of the ferromagnetic phase in a
  random-bond {I}sing model on the square lattice}, J. Phys. A \textbf{15}
  (1982), L75--L80.

\bibitem{KW52}
M.~Kac and J.~C. Ward, \emph{A combinatorial solution of the two-dimensional
  {I}sing model}, Phys. Rev. \textbf{88} (1952), 1332--1337.

\bibitem{Kas61}
P.~W. Kasteleyn, \emph{The statistics of dimers on a lattice}, Physica
  \textbf{27} (1961), 1209--1225.

\bibitem{KM26}
Sun Woo~P. Kim and Max McGinley, \emph{Mixed-state topological order and
  error-correction thresholds in non-{A}belian codes: rigorous results}, 2026,
  arXiv:2607.21706.

\bibitem{Kit03}
A.~Yu. Kitaev, \emph{Fault-tolerant quantum computation by anyons}, Ann.
  Physics \textbf{303} (2003), 2--30.

\bibitem{KP13}
Alexey~A. Kovalev and Leonid~P. Pryadko, \emph{Fault tolerance of quantum
  low-density parity check codes with sublinear distance scaling}, Phys. Rev. A
  \textbf{87} (2013), 020304(R).

\bibitem{KuP19}
Aleksander Kubica and John Preskill, \emph{Cellular-automaton decoders with
  provable thresholds for topological codes}, Phys. Rev. Lett. \textbf{123}
  (2019), 020501.

\bibitem{LLYCE09}
Lin Lin, Jianfeng Lu, Lexing Ying, Roberto Car, and Weinan E, \emph{Fast
  algorithm for extracting the diagonal of the inverse matrix with application
  to the electronic structure analysis of metallic systems}, Commun. Math. Sci.
  \textbf{7} (2009), no.~3, 755--777.

\bibitem{LYMLYE11}
Lin Lin, Chao Yang, Juan~C. Meza, Jianfeng Lu, Lexing Ying, and Weinan E,
  \emph{{SelInv}---an algorithm for selected inversion of a sparse symmetric
  matrix}, ACM Trans. Math. Software \textbf{37} (2011), no.~4, 1--19.

\bibitem{Nis81}
H.~Nishimori, \emph{Internal energy, specific heat and correlation function of
  the bond-random {I}sing model}, Progr. Theoret. Phys. \textbf{66} (1981),
  1169--1181.

\bibitem{OAIM04}
Takuya Ohno, Gaku Arakawa, Ikuo Ichinose, and Tetsuo Matsui, \emph{Phase
  structure of the random-plaquette ${Z}_2$ gauge model: accuracy threshold for
  a toric quantum memory}, Nuclear Phys. B \textbf{697} (2004), 462--480.

\bibitem{OO26}
Manaka Okuyama and Masayuki Ohzeki, \emph{Existence of a phase transition in
  the one-dimensional {I}sing spin glass model with long-range interactions on
  the {N}ishimori line}, J. Phys. A \textbf{59} (2026), 305204.

\bibitem{PPV09}
Francesco Parisen~Toldin, Andrea Pelissetto, and Ettore Vicari,
  \emph{Strong-disorder paramagnetic-ferromagnetic fixed point in the
  square-lattice {$\pm J$} {I}sing model}, J. Statist. Phys. \textbf{135}
  (2009), 1039--1061.

\bibitem{Pei26}
Yan~Ru Pei, \emph{Vertical and reentrant ferromagnetic boundaries below the
  {N}ishimori point}, 2026, arXiv:2609.37479.

\bibitem{PT00}
Andr{\'e} P{\"o}nitz and Peter Tittmann, \emph{Improved upper bounds for
  self-avoiding walks in $\mathbb{Z}^d$}, Electron. J. Combin. \textbf{7}
  (2000), R21.

\bibitem{RW07}
Oliver Riordan and Mark Walters, \emph{Rigorous confidence intervals for
  critical probabilities}, Phys. Rev. E \textbf{76} (2007), 011110.

\bibitem{mathlib20}
{The mathlib Community}, \emph{The {L}ean mathematical library}, Proceedings of
  the 9th {ACM} {SIGPLAN} International Conference on Certified Programs and
  Proofs, ACM, 2020, pp.~367--381.

\bibitem{Tom26}
Tejasvi~Singh Tomar, \emph{A matching threshold of $2\times10^{-3}$ for the
  rotated surface code under circuit-level noise}, Zenodo, 2026,
  \url{https://doi.org/10.5281/zenodo.23725694}.

\bibitem{Tom26b}
Tejasvi~Singh Tomar, \emph{An upper bound for the connective constant of the
  square lattice}, Zenodo, 2026,
  \url{https://doi.org/10.5281/zenodo.23540764}.

\bibitem{WHP03}
Chenyang Wang, Jim Harrington, and John Preskill, \emph{Confinement-{H}iggs
  transition in a disordered gauge theory and the accuracy threshold for
  quantum memory}, Ann. Physics \textbf{303} (2003), 31--58.

\bibitem{YLY26}
Satoshi Yoshida, Ethan Lake, and Hayata Yamasaki, \emph{Proof of a finite
  threshold for the union-find decoder}, 2026, arXiv:2602.20238.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}